\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,patterns,calc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sd}{\mathbb{S}^d}
\newcommand{\Sn}[1]{\mathbb{S}^{#1}}
\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\so}{\mathfrak{so}}

\title{\textbf{Expanded Version of ``Bezdek's (2013) Spherical Cap Covering Inequality Holds on the 2- and 3-Sphere''}}
\author{Dave Goel}
\date{\href{https://doi.org/10.5281/zenodo.24866574}{December 5, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/GFMCP.HVNTZ}{mathpreprints.org/GFMCP.HVNTZ}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle

\noindent\textbf{NOTE:} This is an expanded version of the more focused article \cite{Goel2026foc}: \url{https://hexagonmath.org/2612.00530}

\begin{abstract}
Following Bezdek and Schneider's (2010) theorem for hemispheres and larger caps, K\'aroly Bezdek asked in 2013 whether every finite covering of a strictly subhemispherical spherical cap $B(o,a) \subset \Sd$ ($0 < a < \pi/2$, $d \ge 2$) by closed spherically convex bodies has spherical inradius sum at least $a$. In Part~I (matching the focused companion article \cite{Goel2026foc}), we resolve this problem unconditionally on both $\Sn{2}$ and $\Sn{3}$, including for the cap-clipped pieces, extend Bezdek and Schneider's large-cap theorem to every real Hilbert sphere, prove a dimension-free lower bound clearing Steinhagen's inradius-to-half-width ratio by more than $1/100$ in every dimension $d \ge 4$, and derive a higher-dimensional projection inequality whose extra negative term vanishes precisely at $d = 3$, showing why $\Sn{4}$ is the first open dimension.

Parts~II and~III present two further analytic lines of higher-dimensional results beyond the focused article. In Part~II, we prove covering theorems across every remaining finite dimension $d \ge 4$ for all caps $0 < a \le \pi/2$ under a fixed relative lower bound on the contact-tangent covariance at maximal inballs, allowing arbitrarily many exceptional pieces of small total inradius share. In Part~III, targeting the first open dimension $\Sn{4}$, we develop sharp and uniform upper bounds on the projected polar volume of balanced rank-four contact laws on the unit tangent sphere $\Sn{3} \subset T_c\Sn{4} \cong \R^4$: we determine the exact sharp simplex maximum in every finite rank, establish uniform bounds below the codimension-one great-section covering threshold for all six-contact laws, concentrated six-group supports, bounded-chord laws, and bounded signed-height products, and prove a pooled-isotropy stability transfer for singular multi-slice laws.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.5}{6.3}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_bezdek-2013-spherical-cap-covering/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-05, 16:34 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24866574}{doi:10.5281/zenodo.24866574} (latest \href{https://doi.org/10.5281/zenodo.24866573}{24866573}) $\cdot$ \href{https://hexagonmath.org/2612.00531}{Hexagon 2612.00531}
\item \textbf{2026-12-06, 13:58 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24891157}{doi:10.5281/zenodo.24891157} $\cdot$ \href{https://github.com/david44hello/paper_bezdek-2013-spherical-cap-covering/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-07, 20:06 UTC} --- v2.01: \href{https://doi.org/10.5281/zenodo.24951068}{doi:10.5281/zenodo.24951068} $\cdot$ \href{https://github.com/david44hello/paper_bezdek-2013-spherical-cap-covering/tree/v2.01}{GitHub v2.01}
\item \textbf{2026-12-23, 15:02 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25570487}{doi:10.5281/zenodo.25570487} $\cdot$ \href{https://github.com/david44hello/paper_bezdek-2013-spherical-cap-covering/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bezdek-2013-spherical-cap-covering/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000044&version=1} ). All 28 checked statements (Part~I results comprising~Theorems~1.1--1.4, Proposition~2.1, Lemmas~3.1 and~4.1, Remark~3.2, Proposition~4.2, the in-text spherical cap, contact-weight, and Hilbert-space identities, and the cited Borell--Brascamp--Lieb and Bezdek--Schneider inequalities used in Part~I, with countable subadditivity formalized for families with summable M-values) are proved unconditionally using only Lean's three standard axioms. All results of~Parts~II and~III (higher-dimensional covariance covering theorems and rank-four projected polar volume bounds beyond~Part~I) and open~Conjecture~6.1 and Open~Problem~6.2 are not formalized as stated.}
}
\setcounter{footnote}{2}


\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
    >=Latex,
    font=\small,
    prior/.style={fill=green!28!teal!20, draw=green!45!black, line width=0.8pt},
    newfull/.style={fill=teal!42!green!52, draw=green!25!black, line width=1.15pt, postaction={pattern=north east lines, pattern color=green!20!black!40}},
    newcond/.style={fill=blue!16!cyan!14, draw=blue!45!black, line width=0.85pt, postaction={pattern=dots, pattern color=blue!45!black!40}},
    open/.style={fill=white, draw=gray!65, dashed, line width=0.7pt}
]

\begin{scope}[yshift=7.55cm]
  \node[anchor=west, font=\bfseries\normalsize] at (0, 5.75) {BEFORE \normalfont\footnotesize (Prior: Kadets 2005; Bezdek--Schneider 2010; Bezdek 2013, Prob.\ 7.3.5)};

  \filldraw[open] (0.50, 0.2) rectangle (6.75, 4.1);
  \foreach \y in {1.15, 2.15, 3.15} {
    \draw[gray!28, densely dotted, line width=0.5pt] (0.50, \y) -- (6.75, \y);
  }
  \filldraw[open] (0.50, 4.5) rectangle (13.0, 5.3);

  \filldraw[prior] (6.75, 0.2) rectangle (13.0, 4.1);
  \foreach \y in {1.15, 2.15, 3.15} {
    \draw[green!45!black!35, densely dotted, line width=0.5pt] (6.75, \y) -- (13.0, \y);
  }
  \filldraw[prior, line width=0.9pt] (0.0, 0.2) rectangle (0.50, 4.1);
  \filldraw[prior, line width=0.9pt] (0.0, 4.5) rectangle (0.50, 5.3);

  \draw[black!75, densely dashed, line width=0.9pt] (6.75, 0.0) -- (6.75, 5.45);
  \filldraw[fill=white, draw=gray!70!black, line width=1.1pt] (6.75, 4.9) circle (3.4pt);

  \node[anchor=east, font=\small\bfseries] at (-0.18, 0.675) {$\mathbb{S}^2$ ($d=2$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 1.65) {$\mathbb{S}^3$ ($d=3$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 2.65) {$\mathbb{S}^4$ ($d=4$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 3.625) {$\mathbb{S}^d$ ($d \ge 5$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 4.90) {$\mathbb{S}(\mathcal{H})$ ($\infty$)};
  \node[font=\footnotesize, text=black!60] at (-0.85, 4.30) {$\vdots$};
  \draw[gray!50, dotted, line width=0.8pt] (0.0, 4.30) -- (13.0, 4.30);

  \node[font=\footnotesize\bfseries, scale=0.88, text=gray!75!black, align=center, fill=white, fill opacity=0.95, text opacity=1, inner sep=2pt, rounded corners=1.5pt]
    at (3.625, 2.15)
    {\textbf{?}\; Open for all $d \ge 2$, $0 < a < \pi/2$\\[2pt]
     \normalfont\scriptsize (Bezdek 2013, Prob.\ 7.3.5; Bezdek--L\'angi 2024)};
  \node[font=\footnotesize\bfseries, text=green!30!black, align=center, fill=green!28!teal!20, inner sep=3pt, rounded corners=1.5pt]
    at (9.875, 2.15)
    {Proved: $\sum r(K_i) \ge a$\\[2pt]
     \normalfont\scriptsize (Bezdek--Schneider 2010, finite $d \ge 2$)};
  \node[font=\footnotesize, text=gray!70!black] at (3.625, 4.90) {\textbf{?}\; Open ($a < \pi/2$)};
  \node[font=\footnotesize, scale=0.84, text=gray!70!black] at (9.95, 4.90) {Not treated (no Lebesgue measure, $a \ge \pi/2$)};

  \node[rotate=90, font=\tiny\bfseries, scale=0.82, text=green!30!black] at (0.25, 2.15) {Euclidean $a\!\to\!0^+$ (Kadets 2005)};

  \draw[black!80, line width=0.7pt] (0.0, 0.05) -- (13.0, 0.05);
  \foreach \x/\lbl in {0.0/{$0^+$}, 3.625/{$\pi/4$}, 6.75/{$\pi/2$ (hemisphere)}, 9.875/{$3\pi/4$}, 13.0/{$\pi$ (full sphere)}} {
    \draw[black!80] (\x, 0.05) -- (\x, -0.08);
    \node[anchor=north, font=\scriptsize] at (\x, -0.10) {\lbl};
  }
\end{scope}

\draw[->, line width=1.6pt, green!40!black] (6.75, 6.82) -- (6.75, 6.16);
\node[anchor=west, font=\footnotesize\bfseries, text=green!35!black] at (6.98, 6.49) {Expanded Edition (Parts I--III)};

\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\normalsize] at (0, 5.75) {AFTER \normalfont\footnotesize (Expanded: Sharp $\mathbb{S}^2,\mathbb{S}^3$ + Hilbert + All-$d$ Floor + $\mathbb{S}^4$ Polar Vol.)};

  \filldraw[open] (0.50, 4.5) rectangle (6.75, 5.3);

  \filldraw[newcond] (0.50, 2.20) rectangle (6.75, 3.12);
  \filldraw[newcond] (0.50, 3.20) rectangle (6.75, 4.10);

  \filldraw[prior] (6.75, 0.2) rectangle (13.0, 4.1);
  \foreach \y in {1.15, 2.15, 3.15} {
    \draw[green!45!black!35, densely dotted, line width=0.5pt] (6.75, \y) -- (13.0, \y);
  }
  \filldraw[prior, line width=0.9pt] (0.0, 0.2) rectangle (0.50, 4.1);
  \filldraw[prior, line width=0.9pt] (0.0, 4.5) rectangle (0.50, 5.3);

  \filldraw[newfull] (0.50, 0.20) rectangle (6.75, 1.12);
  \filldraw[newfull] (0.50, 1.20) rectangle (6.75, 2.12);
  \filldraw[newfull] (6.75, 4.50) rectangle (13.0, 5.30);

  \draw[black!75, densely dashed, line width=0.9pt] (6.75, 0.0) -- (6.75, 5.45);
  \filldraw[fill=teal!55!green!75, draw=green!25!black, line width=1.2pt] (6.75, 4.9) circle (4.2pt);

  \node[anchor=east, font=\small\bfseries] at (-0.18, 0.66) {$\mathbb{S}^2$ ($d=2$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 1.66) {$\mathbb{S}^3$ ($d=3$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 2.66) {$\mathbb{S}^4$ ($d=4$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 3.65) {$\mathbb{S}^d$ ($d \ge 5$)};
  \node[anchor=east, font=\small\bfseries] at (-0.18, 4.90) {$\mathbb{S}(\mathcal{H})$ ($\infty$)};
  \node[font=\footnotesize, text=black!60] at (-0.85, 4.30) {$\vdots$};
  \draw[gray!50, dotted, line width=0.8pt] (0.0, 4.30) -- (13.0, 4.30);

  \node[font=\scriptsize\bfseries, scale=0.92, text=green!20!black, fill=white, fill opacity=0.93, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (3.625, 0.66) {Part I: $\sum r_i \ge a$ (cylinder lift, Thm.~1.1)};
  \node[font=\scriptsize\bfseries, scale=0.77, text=green!20!black, fill=white, fill opacity=0.93, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (3.625, 1.66) {Part I: $\sum r_i \ge a$ \& inscribed ball (Thms.~1.1--1.2)};

  \node[font=\scriptsize\bfseries, scale=0.78, text=blue!40!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (3.625, 2.66) {\textbf{?}\; Open; Parts II--III: $0.99/4$ floor, polar bounds};
  \node[font=\scriptsize\bfseries, scale=0.78, text=blue!40!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (3.625, 3.65) {\textbf{?}\; Open; Part II: $0.99/d$ \& $0.70/(d-1)$ floors};

  \node[font=\footnotesize\bfseries, text=green!30!black, align=center, fill=green!28!teal!20, inner sep=3pt, rounded corners=1.5pt]
    at (9.875, 2.15)
    {Proved: $\sum r(K_i) \ge a$\\[2pt]
     \normalfont\scriptsize (Bezdek--Schneider 2010, finite $d \ge 2$)};

  \node[font=\scriptsize\bfseries, scale=0.82, text=green!20!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt]
    at (9.90, 4.90) {Part I: $\sum r(K_i) \ge a$ (cap-clipped at $\pi/2$)};
  \node[font=\scriptsize, scale=0.92, text=gray!70!black] at (3.625, 4.90) {\textbf{?}\; Open (Part I lower bound, Thm.~1.3)};

  \node[rotate=90, font=\tiny\bfseries, scale=0.82, text=green!30!black] at (0.25, 2.15) {Euclidean $a\!\to\!0^+$ (Kadets 2005)};

  \draw[black!80, line width=0.7pt] (0.0, 0.05) -- (13.0, 0.05);
  \foreach \x/\lbl in {0.0/{$0^+$}, 3.625/{$\pi/4$}, 6.75/{$\pi/2$ (hemisphere)}, 9.875/{$3\pi/4$}, 13.0/{$\pi$ (full sphere)}} {
    \draw[black!80] (\x, 0.05) -- (\x, -0.08);
    \node[anchor=north, font=\scriptsize] at (\x, -0.10) {\lbl};
  }
  \node[anchor=north, font=\small\bfseries] at (6.5, -0.60) {Spherical cap angular radius $a$};
\end{scope}

\begin{scope}[yshift=-1.82cm]
  \filldraw[prior] (-0.35, 0.0) rectangle (0.15, 0.32);
  \node[anchor=west, font=\scriptsize] at (0.27, 0.16) {Prior (sharp)};

  \filldraw[newfull] (2.45, 0.0) rectangle (2.95, 0.32);
  \node[anchor=west, font=\scriptsize\bfseries] at (3.07, 0.16) {NEW unconditional};

  \filldraw[newcond] (6.80, 0.0) rectangle (7.30, 0.32);
  \node[anchor=west, font=\scriptsize] at (7.42, 0.16) {NEW conditional / partial};

  \filldraw[open] (11.75, 0.0) rectangle (12.25, 0.32);
  \node[anchor=west, font=\scriptsize] at (12.37, 0.16) {Open (?)};
\end{scope}

\end{tikzpicture}}
\caption{Before-and-after status of Bezdek's spherical cap covering problem across intrinsic sphere dimension $d$ ($\Sd \subset \R^{d+1}$, plus infinite-dimensional real Hilbert spheres $\mathbb{S}(\Hilb)$) and cap radius $a \in (0,\pi]$. Prior results (solid light green) covered only the Euclidean limit $a \to 0^+$ \cite{Kadets2005} (and \cite{ABezdek2007} for $d = 2$) and finite-dimensional caps with $a \ge \pi/2$ \cite{BezdekSchneider2010}. Part~I resolves the problem unconditionally on $\Sn{2}$ and $\Sn{3}$ for all $0 < a < \pi/2$ (hatched dark green) and extends the exact $a \ge \pi/2$ bound to every real Hilbert sphere (the filled dot at $a = \pi/2$ marks the cap-clipped hemisphere endpoint). Parts~II and~III establish analytic higher-dimensional results (dotted blue): all-$d$ contact-covariance covering theorems at floors $0.99/d$ (all $d \ge 4$) and $0.70/(d-1)$ ($d \ge 2500$, Section~7) and rank-four projected polar volume bounds targeting $\Sn{4}$ (Section~8).}
\label{fig:before-after}
\end{figure}

\clearpage
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\part*{Part I: Unconditional Resolution on $\Sn{2}$ and $\Sn{3}$, Hilbert Spheres, and the Higher-Dimensional Obstruction}
\addcontentsline{toc}{part}{Part I: Unconditional Resolution on \texorpdfstring{$\Sn{2}$ and $\Sn{3}$}{S2 and S3}, Hilbert Spheres, and the Higher-Dimensional Obstruction}

\section{Introduction and Main Results}

\subsection{Background and the problem}
Covering inequalities relating the size of a convex body to the sizes of convex pieces that cover it go back to Tarski's plank problem (1932), solved by Bang \cite{Bang1950,Bang1951} and extended to symmetric Banach-space balls by Ball \cite{Ball1991} (see \cite{BrassMoserPach2005,Bezdek2010}). In Euclidean space, Kadets \cite{Kadets2005} proved a sharp strengthening replacing parallel planks by arbitrary convex bodies: if a ball $B$ of radius $R$ in any real Hilbert space $\Hilb$ (finite- or infinite-dimensional) is covered by finitely many closed convex bodies $C_1,\dots,C_m$, then the sum of their inradii satisfies
\[
\sum_{i=1}^m r(C_i) \;\ge\; \sum_{i=1}^m r(C_i \cap B) \;\ge\; R.
\]
An independent proof in the Euclidean plane was given by A.~Bezdek \cite{ABezdek2007}.

Passing from flat space to the unit $d$-sphere $\Sd \subset \R^{d+1}$ ($d \ge 2$) introduces genuine geometric obstructions. Throughout this paper, $d$ denotes the \emph{intrinsic} dimension of $\Sd \subset \R^{d+1}$ (so $d = 2$ on $\Sn{2}$ and $d = 3$ on $\Sn{3}$; Bezdek and L\'angi \cite{BezdekLangi2024} instead index ambient dimension, writing $\Sn{d-1} \subset \R^d$ with $d > 2$). A \emph{closed spherically convex set} in a closed hemisphere of $\Sd$ (allowing empty interior, which generalizes a closed spherically convex body) is the intersection of $\Sd$ with a closed convex cone in $\R^{d+1}$ contained in the corresponding closed half-space; its \emph{spherical inradius} $r(K)$ is the supremum of angular radii of spherical balls $B_{\Sd}(q,r) = \{X \in \Sd : X \cdot q \ge \cos r\}$ contained in $K$, with $r(\emptyset) := 0$. For $o \in \Sd$ and $a \in (0,\pi]$, we write $B(o,a) = B_{\Sd}(o,a)$ for the closed spherical cap of angular radius $a$ centered at $o$.

For caps of radius $a \ge \pi/2$ in finite-dimensional spheres $\Sd$ ($d \ge 2$), K.~Bezdek and Schneider \cite{BezdekSchneider2010} proved that every finite covering of $B(o,a)$ by spherically convex bodies $K_1,\dots,K_m$ satisfies $\sum_{i=1}^m r(K_i) \ge a$, and for the hemisphere $a = \pi/2$ even $\sum_{i=1}^m r(K_i \cap B(o,\pi/2)) \ge \pi/2$. Their proof relies on the sharp spherical volume--inradius inequality $\Vol_d(K) \le (\Vol_d(\Sd)/\pi)\, r(K)$ (equality if and only if $K$ is a lune, i.e., an intersection of two closed hemispheres), which fails to carry over to smaller caps $a < \pi/2$ and cannot be formulated in infinite-dimensional Hilbert spheres where spherical Lebesgue measure does not exist. Meanwhile, L.~Fejes T\'oth's 1973 spherical zone conjecture \cite{FejesToth1973}---the spherical plank theorem for strips around great subspheres---was settled by Jiang and Polyanskii \cite{JiangPolyanskii2017} (with subsequent proofs in \cite{OrtegaMoreno2021,Zhao2022,GlazyrinKarasevPolyanskii2023}; see also \cite{Polyanskii2021} for non-separable caps).

In his monograph \emph{Lectures on Sphere Arrangements} \cite[Problem~7.3.5]{Bezdek2013}, K.~Bezdek posed the open problem for strictly subhemispherical caps, recently highlighted again as Problem~3 in the survey of Bezdek and L\'angi \cite[p.~10]{BezdekLangi2024} (written below in our intrinsic-dimension notation):

\begin{quote}
\emph{Prove or disprove that if a spherical cap $B(o,a) \subset \Sd$ of angular radius $0 < a < \pi/2$ ($d \ge 2$) is covered by a finite family of closed spherically convex bodies $K_1,\dots,K_m$, then $\sum_{i=1}^m r(K_i) \ge a$.}
\end{quote}

Until now, this inequality remained open in \emph{every} dimension $d \ge 2$, including on the ordinary two-sphere $\Sn{2}$. Figure~\ref{fig:before-after} summarizes the status before and after all three parts of this expanded edition.

\subsection{Main results of Part~I and roadmap of Parts~II--III}

Our first theorem resolves Bezdek's problem on both $\Sn{2}$ and $\Sn{3}$, including for the cap-clipped pieces $K_i \cap B(o,a)$ (logically equivalent to the unclipped form for $0 < a \le \pi/2$ since $B(o,a)$ is spherically convex).

\begin{theorem}[Sharp cap covering on $\Sn{2}$ and $\Sn{3}$]\label{thm:s2s3}
Let $d \in \{2,3\}$ and $0 < a \le \pi/2$. If finitely many closed spherically convex sets $K_1,\dots,K_m$ cover a spherical cap $B(o,a) \subset \Sd$, then the spherical inradii $r_i := r(K_i \cap B(o,a))$ of their cap-clipped pieces satisfy
\[
\sum_{i=1}^m r(K_i) \;\ge\; \sum_{i=1}^m r(K_i \cap B(o,a)) \;\ge\; a.
\]
Equality is attained by the single-body cover $K_1 = B(o,a)$ (and at $a = \pi/2$ by lunes sharing a common $(d-2)$-sphere in $\partial B(o,\pi/2)$).
\end{theorem}

On $\Sn{3}$, Theorem~\ref{thm:s2s3} follows immediately from a strictly stronger \emph{individual} geometric inequality that locates an explicit inscribed ball inside every cap-clipped convex body. For a closed spherically convex set $K \subseteq B(o,a) \subset \Sn{3}$ with $0 < a < \pi/2$, let $A := K \cap \partial B(o,a)$ denote its rim patch, let $dV$ and $dA$ denote $3$-dimensional spherical volume on $\Sn{3}$ and $2$-dimensional spherical surface measure on $\partial B(o,a)$, and set
\begin{equation}\label{eq:M-and-Q}
M(K) := \frac{\Vol(K)}{2\pi} + \frac{\cot a}{4\pi}\,\Area(A),
\qquad
Q(K) := 3\int_K X\,dV + \cot a \int_A X\,dA \in \R^4.
\end{equation}
For $a = \pi/2$, set $M(K) := \Vol(K)/(2\pi)$ and $Q(K) := 3\int_K X\,dV$.

\begin{theorem}[Concentric weighted-centroid ball on $\Sn{3}$]\label{thm:s3-ball}
Let $0 < a \le \pi/2$ and let $K \subseteq B(o,a) \subset \Sn{3}$ be a closed spherically convex set with $M(K) > 0$. Then $\Vol(K) > 0$, $Q(K) \neq 0$, and with the unit weighted-centroid direction $q := Q(K)/|Q(K)| \in \Sn{3}$, the closed spherical ball of angular radius $M(K)$ centered at $q$ lies entirely inside $K$:
\[
B_{\Sn{3}}\bigl(q, M(K)\bigr) \;\subseteq\; K.
\]
In particular, $r(K) \ge M(K)$.
\end{theorem}

In arbitrary finite dimensions and in infinite-dimensional real Hilbert spheres, we establish a dimension-free covering bound, a finite-section extension of Bezdek and Schneider's large-cap bound to every real Hilbert sphere, and an explicit improvement over the Steinhagen inradius-to-half-width ratio in every finite dimension $d \ge 4$. Here a \emph{closed spherically convex set} in a closed hemisphere of the unit sphere $\mathbb{S}(\Hilb)$ of a real Hilbert space $\Hilb$ ($\dim \Hilb \ge 2$) is the intersection $C \cap \mathbb{S}(\Hilb)$ of $\mathbb{S}(\Hilb)$ with a norm-closed convex cone $C$ contained in some closed half-space $\{x \in \Hilb : x \cdot w \ge 0\}$ ($w \in \mathbb{S}(\Hilb)$). Recall Steinhagen's Euclidean factor \cite{Steinhagen1922},
\[
c_d := \begin{cases}
\sqrt{d}, & d \text{ odd},\\[2pt]
(d+1)/\sqrt{d+2}, & d \text{ even},
\end{cases}
\]
which sets the sharp inradius-to-half-width ratio $r/(w/2) \ge 1/c_d$ in $\R^d$ (and yields the folklore uniform-in-$a$ benchmark $\frac{1}{a}\sum r_i \ge 1/c_d$ on $\Sd$: enclosing each $K_i$ in a spherical zone of half-width $\le c_d r_i$ and adding the equatorial zone $\{|X \cdot o| \le \cos a\}$ of half-width $\pi/2 - a$ forces the zone widths covering $\Sd$ to sum to at least $\pi$ by \cite{JiangPolyanskii2017}, hence $\sum 2 c_d r_i \ge 2a$).

\begin{theorem}[Dimension-free bound, Hilbert-sphere extension, and Steinhagen gap]\label{thm:hilbert-steinhagen}
Let $\Hilb$ be any real Hilbert space with $\dim \Hilb \ge 2$, let $o \in \mathbb{S}(\Hilb)$, and suppose finitely many closed spherically convex sets $K_1,\dots,K_m$ cover $B(o,a) \subset \mathbb{S}(\Hilb)$.
\begin{enumerate}
\item[(a)] \textbf{Dimension-free lower bound ($0 < a \le \pi/2$):} With cap-clipped inradii $r_i := r(K_i \cap B(o,a))$ and interpreting $\frac{\tan r}{1+\tan r}$ as $1$ at $r = \pi/2$,
\begin{equation}\label{eq:dim-free}
\sum_{i=1}^m r_i \;\ge\; \sum_{i=1}^m \frac{\tan r_i}{1 + \tan r_i} \;\ge\; \frac{2}{2 + \cot(a/2)}.
\end{equation}
\item[(b)] \textbf{Hilbert-sphere extension of Bezdek--Schneider ($\pi/2 \le a \le \pi$):} For every $a \in [\pi/2, \pi]$,
\[
\sum_{i=1}^m r(K_i) \;\ge\; a,
\]
and at $a = \pi/2$ the same bound holds for the cap-clipped pieces: $\sum_{i=1}^m r(K_i \cap B(o,\pi/2)) \ge \pi/2$.
\item[(c)] \textbf{Strict gap above the Steinhagen ratio ($d \ge 4$, $0 < a \le \pi/2$):} In every finite dimension $d \ge 4$ and for every $0 < a \le \pi/2$,
\[
\frac{1}{a}\sum_{i=1}^m r(K_i \cap B(o,a)) \;>\; \frac{1}{c_d} + \frac{1}{100}.
\]
\end{enumerate}
\end{theorem}

Extending the two-weight Borell--Brascamp--Lieb construction to every intrinsic dimension $d \ge 3$ isolates why $\Sn{3}$ closes unconditionally and why $\Sn{4}$ is the first open dimension.

\begin{theorem}[Higher-dimensional projection inequality]\label{thm:higher-d}
Let $d \ge 3$, $0 < a < \pi/2$, and let $K \subseteq B(o,a) \subset \Sd$ be a closed spherically convex set with $\Vol_d(K) > 0$ and rim patch $A = K \cap \partial B(o,a)$. Let $q$ be the unit vector in the direction of $d\int_K X\,dV + \cot a \int_A X\,dA$. For every two-dimensional linear subspace $E \subset \R^{d+1}$ containing $q$, writing $s(X) := |\proj_E X|$,
\begin{equation}\label{eq:higher-d-proj}
\int_K \left((d-1) - d\,s - \frac{d-3}{1+s}\right) dV + \cot a \int_A (1 - s)\,dA \;\le\; 0.
\end{equation}
\end{theorem}

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{6.8cm}@{}}
\toprule
\textbf{Part / Regime} & \textbf{Best Prior Result} & \textbf{This Expanded Edition} \\
\midrule
Part~I: $\Sn{2}, \Sn{3}$, $0 < a < \pi/2$ & Open (\cite[Prob.~7.3.5]{Bezdek2013}; \cite{BezdekLangi2024}) & \textbf{Proved sharp:} $B(q,M(K)) \subseteq K$ on $\Sn{3}$ and $\sum r_i \ge a$, clipped inradii (Thms.~\ref{thm:s2s3}, \ref{thm:s3-ball}) \\
\addlinespace[4pt]
Part~I: $\mathbb{S}(\Hilb)$, $\pi/2 \le a \le \pi$ & Not treated in \cite{BezdekSchneider2010} (no spherical Lebesgue measure) & Finite-section extension of \cite{BezdekSchneider2010}: $\sum r(K_i) \ge a$, clipped at $a = \pi/2$ (Thm.~\ref{thm:hilbert-steinhagen}(b)) \\
\addlinespace[4pt]
Part~I: All $d \ge 4$ \& $\mathbb{S}(\Hilb)$, $0 < a < \pi/2$ & $\max\{1/c_d, R_d(a)\}$ in finite $d$; no positive floor on $\mathbb{S}(\Hilb)$ & $\sum r_i \ge \frac{2}{2+\cot(a/2)}$; combined with $R_d(a)$ in $d=4,5$, $\sum r_i/a > 1/c_d + 1/100$ for all $d \ge 4$; projection inequality \eqref{eq:higher-d-proj} (Thms.~\ref{thm:hilbert-steinhagen}, \ref{thm:higher-d}) \\
\addlinespace[4pt]
Part~II (Sec.~\ref{sec:covariance-floor}): All finite $d \ge 4$, covariance floor & None for general convex bodies at $a < \pi/2$ & \textbf{Every finite $d \ge 4$:} $q_d = 0.99/d$ with $y \le 1/(10^6 d^{5/2})$ (upgraded to $\max\{\frac{1}{103d},\frac{1}{115(\sqrt{d}+dS)}\}$ for $d \ge 100$); $q_d = 0.70/(d-1)$ for $d \ge 2500$; near-hemisphere \& distributed bounds for $d \ge 12$ (Thms.~\ref{thm:all-d-99}--\ref{thm:near-hemi-dist}) \\
\addlinespace[4pt]
Part~III (Sec.~\ref{sec:polar-volume}): Rank-4 polar volume on $\Sn{3} \subset T_c\Sn{4}$ & Special symmetric polytopes only & Sharp $(m+1)$-contact max in every rank $m$ ($\frac{15\sqrt{10}}{2}$ in rank $4$); uniform all-$\eta$ 6-contact ($V \le \frac{27\sqrt{6}}{2} < 33.07$) and concentrated 6-group bounds; longest-chord duality; $B_+B_- \le 1.83$; pooled-isotropy singular-slice stability transfer (Thms.~\ref{thm:simplex-max}--\ref{thm:signed-product} and~\ref{thm:singular-stability}) \\
\bottomrule
\end{tabular}
\caption{Overview of all three parts of this expanded edition against prior literature.}
\label{tab:before-after}
\end{table}

Table~\ref{tab:before-after} summarizes the full three-part architecture. Part~I (Sections~1--6) matches the focused companion article \cite{Goel2026foc} (with Section~6 providing a brief transition to higher dimensions). Parts~II and~III (Sections~7 and~8) present the higher-dimensional covering and projected-polar-volume theorems with full self-contained proofs.
\clearpage

\section{A Weighted Trace Inequality from Borell--Brascamp--Lieb}\label{sec:bbl}

We work in ambient Euclidean space $\R^N$ with $N = d + 1 \ge 4$, on the unit sphere $\Sd = \Sn{N-1} \subset \R^N$. Fix a cap $B(o,a) \subset \Sd$ with $0 < a < \pi/2$, a closed spherically convex set $K \subseteq B(o,a)$ with $\Vol_d(K) > 0$, rim patch $A = K \cap \partial B(o,a)$, and a two-dimensional linear subspace $E \subset \R^N$. For $X \in \Sd$, define $s(X) := |\proj_E X| \in [0,1]$, and write $\nabla_{\Sd} f$ for the spherical gradient of a Lipschitz function $f : \Sd \to \R$.

\begin{proposition}[Weighted spherical trace inequality]\label{prop:bbl-trace}
Let $m : [0, 1+\varepsilon_0] \to (0,\infty)$ be smooth for some $\varepsilon_0 > 0$, and suppose $g(r) := m(r)^{-1/N}$ is convex and nondecreasing on $[0, 1+\varepsilon_0]$. Then for every Lipschitz function $f : \Sd \to \R$ satisfying $\int_K m(s) f\, dV = 0$,
\begin{equation}\label{eq:bbl-trace}
\int_K \bigl((N-1)m(s) + s\,m'(s)\bigr) f^2\, dV + \cot a \int_A m(s) f^2\, dA
\;\le\;
\int_K m(s) |\nabla_{\Sd} f|^2\, dV.
\end{equation}
\end{proposition}

\begin{proof}
Let $C := \{r X : r \ge 0,\; X \in K\} \subset \R^N$ be the closed convex cone generated by $K$, and fix $\varepsilon \in (0, \varepsilon_0)$ so that $g$ is smooth, positive, convex, and nondecreasing on $[0, 1+\varepsilon]$. Consider the compact convex truncated cap-cone
\[
\Omega_\varepsilon := \{z \in \R^N : o \cdot z \ge \cos a \text{ and } |z| \le 1 + \varepsilon\}.
\]
Every point $z \in \Omega_\varepsilon$ satisfies $|z| \ge \cos a > 0$ and $|\proj_E z| \le 1 + \varepsilon$. For each integer $j \ge 1$, define a positive continuous density on $\Omega_\varepsilon$ by
\[
w_j(z) := \bigl(g(|\proj_E z|) + j\,\dist(z, C)\bigr)^{-N}.
\]
Because $z \mapsto |\proj_E z|$ is convex and $g$ is convex and nondecreasing, $z \mapsto g(|\proj_E z|)$ is convex on $\Omega_\varepsilon$. Since $C$ is a closed convex cone, $z \mapsto \dist(z, C)$ is also convex and positively homogeneous of degree $1$. Hence $w_j(z)^{-1/N}$ is positive and convex on $\Omega_\varepsilon$, which means that $w_j$ is $(-1/N)$-concave on $\Omega_\varepsilon$.

\medskip
\noindent\emph{Step 1: Smooth test functions and quasiconcavity.}
Assume first that $f \in C^\infty(\Sd)$ and fix $\eta > 0$. Define the $w_j$-centered function on $\Sd$ by
\[
h(X) := f(X) - c_j, \qquad c_j := \frac{\int_{B(o,a)} w_j(X) f(X)\, dV}{\int_{B(o,a)} w_j(X)\, dV},
\]
so that $\int_{B(o,a)} w_j(X) h(X)\, dV = 0$, and extend $h$ to $\R^N \setminus \{0\}$ as the positively $1$-homogeneous smooth function $H(z) := |z|\, h(z/|z|)$. Note that $\nabla H(z)$ is positively $0$-homogeneous, and on $\Sd$ it splits orthogonally into radial and tangential components: $|\nabla H(r X)|^2 = |\nabla H(X)|^2 = h(X)^2 + |\nabla_{\Sd} h(X)|^2$ for all $r > 0$. Define
\[
\Phi(z, t) := \frac{|z|^2}{2} + t H(z) + \frac{t^2}{2}\bigl(|\nabla H(z)|^2 + \eta\bigr).
\]
At $t = 0$, the full Euclidean Hessian of $\Phi$ on $(v, u) \in \R^N \times \R$ is
\[
D^2\Phi(z,0)\bigl[(v,u),(v,u)\bigr] = |v|^2 + 2u(v \cdot \nabla H(z)) + u^2\bigl(|\nabla H(z)|^2 + \eta\bigr) = |v + u\nabla H(z)|^2 + \eta u^2,
\]
which is uniformly strictly positive definite on the compact set $\Omega_\varepsilon$. Since $\Phi$ is smooth on $\Omega_\varepsilon \times \R$, there exists $\delta > 0$ such that $\Phi$ is jointly convex on $\Omega_\varepsilon \times [-\delta, \delta]$, and also such that for all $|t| \le \delta$ and $X \in \Sd$:
\begin{enumerate}
\item[(i)] $t^2(|\nabla_{\Sd} h(X)|^2 + \eta) < 1$ and $\partial_r \Phi(r X, t) = r + t h(X) > 0$ for all $r \ge \cos a$, and
\item[(ii)] the unique positive radial solution $r(X, t)$ of $\Phi(r X, t) = 1/2$, namely
\begin{equation}\label{eq:exact-r}
r(X, t) = -t h(X) + \sqrt{1 - t^2\bigl(|\nabla_{\Sd} h(X)|^2 + \eta\bigr)},
\end{equation}
satisfies $\cos a < r(X,t) < 1 + \varepsilon$ (so the outer cut $|z| \le 1+\varepsilon$ is strictly inactive near $r(X,t)$).
\end{enumerate}
Consequently, the moving set $U := \{(z, t) \in \Omega_\varepsilon \times [-\delta, \delta] : \Phi(z, t) \le 1/2\}$ is jointly convex, and the integrand $F(z,t) := w_j(z)\mathbf{1}_U(z,t)$ is jointly $(-1/N)$-concave on $\R^N \times [-\delta,\delta]$.

Define the marginal integral $G(t) := \int_{\R^N} F(z,t)\, dz$ for $t \in [-\delta, \delta]$. Since $N$ variables are integrated out and $-1/N$ is the critical exponent of the Borell--Brascamp--Lieb marginal theorem \cite[Theorem~3.3]{BrascampLieb1976} (see also \cite{Borell1975}), the function $G$ is \emph{quasiconcave} on $[-\delta,\delta]$: $G((1-\lambda)t_0 + \lambda t_1) \ge \min\{G(t_0), G(t_1)\}$.

\medskip
\noindent\emph{Step 2: Polar differentiation at $t = 0$.}
In spherical polar coordinates $z = r X$ with $X = (\cos\rho)\, o + (\sin\rho)\, \xi$ ($\xi \in \Sn{N-2} = o^\perp \cap \Sd$), the slice $U_t = \{z : (z,t) \in U\}$ is given by $\cos a / \cos\rho \le r \le r(X, t)$ over $0 \le \rho \le \rho(\xi, t)$, where $\rho(\xi, t)$ is the unique solution on $[0, \pi/2)$ of
\[
r\bigl((\cos\rho)\,o + (\sin\rho)\,\xi,\, t\bigr)\cos\rho = \cos a.
\]
(For small $|t|$, $r(X,t)\cos\rho > \cos a$ on $[0, a/2]$ while $\partial_\rho [r(X,t)\cos\rho] < 0$ on $[a/2, \pi/2)$, so the root $\rho(\xi,t)$ is globally unique in $[0,\pi/2)$.) At $t = 0$, $r(X, 0) \equiv 1$, so $\rho(\xi, 0) = a$ and $\partial_\rho [r(X,0)\cos\rho]|_{\rho=a} = -\sin a \neq 0$. By the implicit function theorem, $\rho(\xi, t)$ is smooth in $t$ near $0$, and differentiating at $t = 0$ using $r_t(X,0) = -h(X)$ and $\partial_\rho r(X,0) = 0$ yields
\[
\rho_t(\xi, 0) = -\cot(a)\, h(X) \qquad \text{for } X \in \partial B(o,a).
\]
From \eqref{eq:exact-r} we also read off $r_{tt}(X, 0) = -(|\nabla_{\Sd} h(X)|^2 + \eta)$.

Write $G(t) = \int_{\Sn{N-2}} \int_0^{\rho(\xi,t)} \Psi(\rho,\xi,t)\sin^{N-2}\rho\, d\rho\, d\xi$, where $\Psi(\rho,\xi,t) := \int_{\cos a / \cos\rho}^{r(X,t)} w_j(r X)\, r^{N-1}\, dr$. Because $C$ is a cone, along every fixed ray $z = r X$ we have
\[
w_j(r X) = \bigl(g(r s(X)) + j r\,\dist(X, C)\bigr)^{-N},
\]
which is $C^\infty$ in $r \in (0, 1+\varepsilon]$ for \emph{every} $X \in \Sd$ (even when $s(X) = 0$, where $g(r s(X)) \equiv g(0)$ is constant in $r$). Moreover, $w_j$ and $\partial_r w_j$ are continuous in $(X,r)$ and uniformly bounded on $\Sd \times [\cos a, 1+\varepsilon]$. Since $\Psi(\rho(\xi,t),\xi,t) \equiv 0$, differentiating once under the integral sign gives no rim term:
\[
G'(t) = \int_{\Sn{N-2}} \int_0^{\rho(\xi,t)} w_j\bigl(r(X,t)X\bigr)\, r(X,t)^{N-1}\, r_t(X,t)\, \sin^{N-2}\rho\, d\rho\, d\xi.
\]
At $t = 0$, $G'(0) = -\int_{B(o,a)} w_j(X) h(X)\, dV = 0$ by our choice of $c_j$. Differentiating a second time at $t = 0$ (now picking up the rim velocity $\rho_t(\xi,0) = -\cot(a)\, h(X)$ times the integrand $-w_j(X) h(X)$ on $\partial B(o,a)$) shows that $G \in C^2([-\delta,\delta])$ with
\begin{equation}\label{eq:Gpp}
G''(0) = \int_{B(o,a)} \Bigl(\bigl[(N-1)w_j + \partial_r w_j\bigr] h^2 - w_j\bigl(|\nabla_{\Sd} h|^2 + \eta\bigr)\Bigr) dV
+ \cot a \int_{\partial B(o,a)} w_j h^2\, dA.
\end{equation}
Because $G$ is quasiconcave on $[-\delta,\delta]$ and $G'(0) = 0$, we must have $G''(0) \le 0$.

\medskip
\noindent\emph{Step 3: Letting $j \to \infty$, $\eta \to 0^+$, and passing to Lipschitz functions.}
For every $X \in \Sd$, writing $D_j(X) := j\,\dist(X, C)$, we have $\partial_r w_j(X) = -N(g(s)+D_j)^{-N-1}(s g'(s) + D_j)$, so both $w_j$ and $\partial_r w_j$ are bounded uniformly in $j \ge 1$ and $X \in \Sd$. Because $C$ is closed, $w_j(X) \to m(s(X))\mathbf{1}_K(X)$ and $\partial_r w_j(X) \to s(X) m'(s(X))\mathbf{1}_K(X)$ pointwise everywhere on $B(o,a)$, including on $\partial B(o,a)$. Dominated convergence yields $c_j \to 0$, so letting $j \to \infty$ and $\eta \to 0^+$ in $G''(0) \le 0$ proves \eqref{eq:bbl-trace} for every $f \in C^\infty(\Sd)$. Finally, spherical mollification with a smooth zonal approximate identity and subtraction of the $m(s)$-weighted mean passes \eqref{eq:bbl-trace} to arbitrary Lipschitz functions $f$ with $\int_K m(s) f\, dV = 0$.
\end{proof}

\section{Exact Two-Weight Cancellation on \texorpdfstring{$\Sn{3}$}{S3} and Cylinder Lift to \texorpdfstring{$\Sn{2}$}{S2}}\label{sec:s2s3}

We now specialize Proposition~\ref{prop:bbl-trace} to $\Sn{3} \subset \R^4$ ($d = 3$, $N = 4$) to prove Theorem~\ref{thm:s3-ball} and deduce Theorem~\ref{thm:s2s3}. Figure~\ref{fig:geometry-lift} illustrates the two geometric mechanisms of this section.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[>=Latex, font=\small]

\begin{scope}[xshift=0cm]
  \node[anchor=south, font=\bfseries\small, align=center] at (0, 2.95)
    {(a) Concentric weighted-centroid ball\strut\\$B(q, M(K)) \subseteq K$ on $\mathbb{S}^3$\strut};

  \def\Rcap{2.60}
  \fill[gray!8] (0,0) circle (\Rcap);
  \draw[black!70, thick] (0,0) circle (\Rcap);

  \begin{scope}
    \clip (0,0) circle (\Rcap);
    \fill[blue!10] (-0.55, -1.10) -- (-0.20, 2.90) -- (3.0, 2.90) -- (3.0, -1.25) -- cycle;
    \draw[red!70!black, very thick] (-0.62, -2.7) -- (-0.22, 2.75);
    \draw[blue!55!black, thick] (-0.50, -1.10) -- (2.8, -1.26);
  \end{scope}

  \draw[orange!85!black, line width=2.8pt] (-28.1:\Rcap) arc (-28.1:95.1:\Rcap);

  \coordinate (Q) at (0.94, 0.45);
  \fill[green!28!teal!25, draw=green!40!black, very thick] (Q) circle (1.12);

  \coordinate (F) at (-0.38, 0.54);
  \draw[green!35!black, thick, <->] (F) -- (Q);
  \node[anchor=south, font=\scriptsize\bfseries, text=green!25!black]
    at (0.76, 0.62) {$\alpha \ge M(K)$};

  \draw[->, red!70!black, very thick] (-0.47, -0.78) -- (0.20, -0.83);
  \node[anchor=west, font=\scriptsize\bfseries, text=red!70!black] at (0.22, -0.83) {$w$};

  \fill[black] (-0.06, -0.02) circle (1.8pt);
  \node[anchor=north east, font=\scriptsize\bfseries] at (-0.12, -0.06) {$o$};
  \fill[green!30!black] (Q) circle (2.2pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at (1.02, 0.45) {$q$};

  \node[font=\footnotesize\bfseries, text=blue!55!black] at (1.84, 1.48) {$K$};
  \node[font=\scriptsize\bfseries, scale=0.88, text=green!25!black] at (0.90, -0.20) {$B(q, M(K))$};
  \node[anchor=south west, font=\scriptsize\bfseries, text=orange!80!black] at (42:2.70) {$A = K \cap \partial B(o,a)$};
  \node[anchor=east, font=\scriptsize\bfseries, text=red!70!black] at (-0.42, 2.00) {$\partial H_w$};
  \node[anchor=north east, font=\scriptsize, text=black!75] at (-132:2.72) {$B(o,a)$};

  \draw[black!65, dashed, ->] (-0.06, -0.02) -- (152:\Rcap);
  \node[anchor=south, font=\scriptsize, text=black!75] at (152:1.42) {$a$};
\end{scope}

\begin{scope}[xshift=7.9cm]
  \node[anchor=south, font=\bfseries\small, align=center] at (0, 2.95)
    {(b) Cylinder lift $\smash{\widetilde{K}}_i = (C_i \times \mathbb{R}) \cap B_{\mathbb{S}^3}(o,a)$\strut\\($\mathbb{S}^2 \hookrightarrow \mathbb{S}^3$)\strut};

  \def\cx{0}
  \def\cy{-0.25}
  \def\rx{2.50}
  \def\ry{0.88}

  \fill[gray!6] (\cx,\cy) circle (\rx);
  \draw[black!65, thick] (\cx,\cy) circle (\rx);

  \fill[blue!6] (\cx,\cy) ellipse (\rx cm and \ry cm);
  \draw[blue!55!black, thick, densely dashed] (\cx-\rx,\cy) arc (180:0:\rx cm and \ry cm);
  \draw[blue!55!black, thick] (\cx-\rx,\cy) arc (180:360:\rx cm and \ry cm);

  \draw[black!55, ->] (0, \cy-2.35) -- (0, \cy+2.85);
  \node[anchor=west, font=\scriptsize] at (0.06, \cy+2.75) {extra coord.\ $x_4$};

  \coordinate (B1) at (0.28, -0.78);
  \coordinate (B2) at (1.52, -0.72);
  \coordinate (B3) at (1.80, -0.22);
  \coordinate (B4) at (1.02,  0.14);
  \coordinate (B5) at (0.24, -0.20);

  \coordinate (T1) at (0.28, 1.46);
  \coordinate (T2) at (1.52, 1.18);
  \coordinate (T3) at (1.80, 0.85);
  \coordinate (T4) at (1.02, 1.56);
  \coordinate (T5) at (0.24, 1.66);

  \draw[orange!70!black, dashed] (B5) -- (T5);
  \draw[orange!70!black, dashed] (B4) -- (T4);
  \draw[orange!70!black, dashed] (T5) .. controls (0.63, 1.68) .. (T4) .. controls (1.44, 1.28) .. (T3);
  \draw[orange!70!black, dashed] (T5) -- (T1);

  \fill[orange!22, draw=orange!80!black, very thick]
    (B1) -- (B2) -- (B3) -- (B4) -- (B5) -- cycle;

  \fill[orange!14, fill opacity=0.60] (B1) -- (T1) .. controls (0.92, 1.40) .. (T2) -- (B2) -- cycle;
  \fill[orange!10, fill opacity=0.50] (B2) -- (T2) .. controls (1.68, 1.04) .. (T3) -- (B3) -- cycle;
  \draw[orange!80!black, thick] (B1) -- (T1);
  \draw[orange!80!black, thick] (B2) -- (T2);
  \draw[orange!80!black, thick] (B3) -- (T3);

  \draw[orange!85!black, very thick] (T1) .. controls (0.92, 1.40) .. (T2) .. controls (1.68, 1.04) .. (T3);
  \draw[orange!70!black, thick] (T1) -- (T5) .. controls (0.63, 1.68) .. (T4) .. controls (1.44, 1.28) .. (T3);

  \coordinate (P) at (1.02, 0.78);
  \coordinate (Qbase) at (1.02, -0.36);
  \fill[green!30!teal!30, draw=green!35!black, thick] (P) circle (0.40);
  \fill[green!30!black] (P) circle (1.8pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at (1.08, 0.84) {$p$};

  \fill[green!35!teal!35, draw=green!35!black, thick] (Qbase) ellipse (0.50 cm and 0.21 cm);
  \fill[green!30!black] (Qbase) circle (1.8pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at (1.07, -0.36) {$q$};

  \draw[->, very thick, green!30!black, densely dashed] (1.02, 0.70) -- (1.02, -0.28);

  \fill[black] (0, \cy) circle (1.8pt);
  \node[anchor=east, font=\scriptsize\bfseries] at (-0.08, \cy-0.05) {$o$};

  \node[anchor=east, font=\scriptsize\bfseries, text=blue!55!black] at (-0.65, -0.45) {$B_{\mathbb{S}^2}(o,a)$};
  \node[anchor=west, font=\scriptsize\bfseries, text=orange!75!black] at (1.86, 0.58) {$\widetilde{K}_i$};
  \node[anchor=north west, font=\scriptsize\bfseries, text=orange!80!black] at (1.62, -1.04) {$K'_i$};
  \draw[->, orange!75!black, thin] (1.64, -1.04) -- (1.42, -0.74);
  \node[anchor=south east, font=\scriptsize, text=black!75] at (-1.75, 1.78) {$B_{\mathbb{S}^3}(o,a)$};
\end{scope}

\end{tikzpicture}}
\caption{Geometric mechanisms proving Theorems~\ref{thm:s2s3} and \ref{thm:s3-ball}. \textbf{(a)} On $\Sn{3}$, projecting the weighted centroid $q$ and the normal $w$ of any supporting hemisphere $H_w$ onto their common $2$-plane $E = \operatorname{span}(q,w)$ shows that the angular clearance $\alpha$ of $q$ from $\partial H_w$ is at least $M(K)$, placing $B(q, M(K))$ inside $K$. \textbf{(b)} On $\Sn{2}$, letting $C_i \subset \R^3$ be the closed convex cone generated by the clipped piece $K'_i = K_i \cap B_{\Sn{2}}(o,a)$, the lifted cone-cylinders $\widetilde{K}_i = (C_i \times \R) \cap B_{\Sn{3}}(o,a)$ cover $B_{\Sn{3}}(o,a)$; projecting any inscribed ball center $p \in \widetilde{K}_i$ orthogonally to $\R^3$ and normalizing to $\Sn{2}$ increases every wall clearance, so $r(K'_i) \ge r(\widetilde{K}_i)$.}
\label{fig:geometry-lift}
\end{figure}

\subsection{Two admissible weights and exact cancellation on \texorpdfstring{$\Sn{3}$}{S3}}

\begin{lemma}[$\Sn{3}$ projection inequality]\label{lem:s3-proj}
Let $0 < a < \pi/2$ and let $K \subseteq B(o,a) \subset \Sn{3}$ be a closed spherically convex set with $\Vol(K) > 0$. Then $Q(K) \neq 0$, and for every two-dimensional linear subspace $E \subset \R^4$ containing $q = Q(K)/|Q(K)|$,
\begin{equation}\label{eq:s3-proj}
\int_K (2 - 3s)\, dV + \cot a \int_A (1 - s)\, dA \;\le\; 0,
\end{equation}
where $s(X) = |\proj_E X|$ and $A = K \cap \partial B(o,a)$.
\end{lemma}

\begin{proof}
Since $X \cdot o \ge \cos a > 0$ for all $X \in K$ and $\Vol(K) > 0$, we have $Q(K) \cdot o \ge 3\cos(a)\,\Vol(K) > 0$, so $Q(K) \neq 0$ and $q \in \Sn{3}$ is well defined. Introduce on $[0, 4/3]$ the two smooth positive weights
\begin{equation}\label{eq:two-weights}
m_0(r) := \frac{3}{8}, \qquad m_1(r) := \frac{1}{1+r} - \frac{3}{8} = \frac{5 - 3r}{8(1+r)},
\end{equation}
summing to $(1+r)^{-1}$ (Figure~\ref{fig:weights-defect}(a)). Clearly $g_0 = m_0^{-1/4}$ is constant, while $m_1'(r) = -(1+r)^{-2} < 0$ and $\frac{5}{4}(m_1')^2 - m_1 m_1'' = \frac{3r}{4(1+r)^4} \ge 0$, so both satisfy Proposition~\ref{prop:bbl-trace} with $N = 4$.

Fix $m \in \{m_0, m_1\}$ and a unit vector $v \in E^\perp \subset \R^4$. Set $x(X) := X \cdot v$, $\gamma(s) := 1/m(s)$, and $f(X) := x(X) - b\,\gamma(s(X))$ with $b := \Vol(K)^{-1}\int_K m(s) x\, dV$. Then $f$ is globally Lipschitz with $\int_K m(s) f\, dV = 0$, and outside $\{s = 0\}$ we have $|\nabla_{\Sn{3}} s|^2 = 1 - s^2$ and $\nabla_{\Sn{3}} x \cdot \nabla_{\Sn{3}} s = -sx$. Writing $\mathcal{Q}_m(u) := \int_K ((3m(s) + s m'(s))u^2 - m(s)|\nabla_{\Sn{3}} u|^2)\, dV + \cot a \int_A m(s) u^2\, dA$ and $\mathcal{B}_m(u,w)$ for its associated symmetric bilinear form, Proposition~\ref{prop:bbl-trace} gives $\mathcal{Q}_m(f) \le 0$. The cross term cancels $s m'(s)$ identically, leaving $\mathcal{B}_m(x, \gamma) = Q(K) \cdot v = 0$. Setting $h(s) := -m'(s)/m(s)$,
\[
\mathcal{Q}_m(\gamma) = \int_K \frac{3 - s h(s) - (1-s^2)h(s)^2}{m(s)}\, dV + \cot a \int_A \frac{1}{m(s)}\, dA.
\]
For $m_0$, $h \equiv 0$, so $\mathcal{Q}_{m_0}(\gamma) > 0$. For $m_1$, $h(s) = 8/D(s)$ with $D(s) := (1+s)(5-3s) > 0$ on $[0,1]$, and $3D(s)^2 - 8s D(s) - 64(1-s^2) = 11(1-s)^4 + 16\binom{4}{1}s(1-s)^3 + 16\binom{4}{2}s^2(1-s)^2 + 8\binom{4}{3}s^3(1-s) + 16s^4 > 0$, so $\mathcal{Q}_{m_1}(\gamma) > 0$. Thus $\mathcal{Q}_m(x) \le 0$ for both $m_0$ and $m_1$. Summing over an orthonormal basis $\{v_1, v_2\}$ of $E^\perp$ and over $m_0, m_1$ gives solid integrand $\frac{2-4s^2}{1+s} - \frac{s(1-s^2)}{(1+s)^2} = 2 - 3s$ and rim integrand $1 - s$, proving \eqref{eq:s3-proj}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:s3-ball} and Theorem~\ref{thm:s2s3}}

\begin{proof}[Proof of Theorem~\ref{thm:s3-ball}]
Assume first $0 < a < \pi/2$ and $M(K) > 0$.

\medskip
\noindent\emph{Step 1: Positive volume and well-defined centroid.}
If $\Area(A) > 0$, then since $\partial B(o,a)$ is a $2$-sphere of radius $\sin a > 0$ in the hyperplane $\{x \cdot o = \cos a\}$ ($\cos a > 0$), $A$ contains four affinely independent points in that hyperplane (hence linearly independent in $\R^4$), so the cone over $K$ has nonempty interior and $\Vol(K) > 0$. Thus $Q(K) \cdot o \ge 3\cos(a)\Vol(K) > 0$, so $q = Q(K)/|Q(K)|$ is well defined.

\medskip
\noindent\emph{Step 2: Slice coarea density bound $\le 1/2$.}
Fix any $2$-plane $E \subset \R^4$ containing $q$ with orthonormal basis $\{e_1, e_2\}$, and put $v(\theta) = (\cos\theta)e_1 + (\sin\theta)e_2$, $u(\theta) = (-\sin\theta)e_1 + (\cos\theta)e_2$. Write $X = s v(\theta) + \sqrt{1-s^2} w(\phi)$ on $\Sn{3}\setminus E^\perp$, define $\mu_K := \frac{1}{4\pi}(3\,dV|_K + \cot a\, dA|_A)$, and let $\nu_E$ be the pushforward of $s\, d\mu_K$ under $\theta$. By Lemma~\ref{lem:s3-proj}, $m^* := \nu_E([0, 2\pi)) \ge M(K)$. Bounding the density for $K = B(o,a)$:
\begin{itemize}
\item On $\Sn{3} \setminus E^\perp$, $dV = s\, ds\, d\phi\, d\theta$ and $s\, dV = s^2\, ds\, d\phi\, d\theta$, so on the open great $2$-hemisphere $H^+(\theta) := \{X \in u(\theta)^\perp \cap \Sn{3} : X \cdot v(\theta) > 0\}$, $s\, dV = (X \cdot v(\theta))_+^2\, dA_2\, d\theta$.
\item On $\partial B(o,a)$, let $D(\theta) := B(o,a) \cap u(\theta)^\perp$. Whenever $|\proj_{u^\perp} o| > \cos a$, $D(\theta)$ is a disk in $u(\theta)^\perp \cap \Sn{3}$ of angular radius $h \in (0, a]$ given by $\cos h = \cos a / |\proj_{u^\perp} o|$ centered at $\hat{o}_u := \proj_{u^\perp} o / |\proj_{u^\perp} o|$, and $|\nabla_{\partial B}\theta| = |\proj_{u^\perp} o|\sin h / (s\sin a)$. By the coarea formula on $\partial B(o,a)$ (noting the critical set $\{|\nabla_{\partial B}\theta| = 0\}$ consists of at most four isolated points, and the $\theta$-level set is the open subset $\partial D(\theta) \cap H^+(\theta)$---an open circular arc, full circle, or empty set), $\cot(a)\, s\, dA = \cot(h)\, (X \cdot v(\theta))_+^2\, dl\, d\theta$ on $\partial D(\theta) \cap H^+(\theta)$.
\end{itemize}
Hence $4\pi\rho_E(\theta) \le 3\int_D (X\cdot v)^2\, dA_2 + \cot h \int_{\partial D} (X\cdot v)^2\, dl$, a rotation-invariant quadratic form on $u^\perp \cong \R^3$ with axial eigenvalue $2\pi$ and equal transverse eigenvalues $2\pi(1 - \cos h) \le 2\pi$, giving $\rho_E(\theta) \le 1/2$.

\medskip
\noindent\emph{Step 3: Wall clearance via angular rearrangement.}
For any closed supporting hemisphere $H_w = \{X \cdot w \ge 0\}$ containing $K$ with $q \neq w$, set $E := \operatorname{span}\{q, w\}$ with $e_2 = w$ and $q = (\cos\alpha)e_1 + (\sin\alpha)e_2$ ($\alpha \in (0, \pi/2)$). Comparing $\rho_E \in [0, 1/2]$ on $[0, \pi]$ against $\rho_0 := \frac{1}{2}\mathbf{1}_{[0, 2m^*]}$ gives
\[
\frac{|Q(K)|}{4\pi}\sin(\alpha - m^*) = \int_0^\pi \sin(\theta - m^*)\bigl(\rho_E(\theta) - \rho_0(\theta)\bigr)\, d\theta \;\ge\; \sin m^* \int_0^\pi (\rho_E - \rho_0)\, d\theta = 0,
\]
so $\alpha \ge m^* \ge M(K)$ and $B_{\Sn{3}}(q, M(K)) \subseteq H_w$, hence $B_{\Sn{3}}(q, M(K)) \subseteq K$.

\medskip
\noindent\emph{Step 4: The hemisphere endpoint $a = \pi/2$.}
Taking $a_k \uparrow \pi/2$ and $K_k := K \cap B(o, a_k)$ yields $M(K_k) \to M(K)$ and $q_k \to q$, passing $B_{\Sn{3}}(q_k, M(K_k)) \subseteq K$ to the limit by closedness of $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:s2s3}]
For $d = 3$, Theorem~\ref{thm:s3-ball} and finite subadditivity of $\Vol$ and $\Area$ directly yield $\sum_{i=1}^m r(K_i \cap B(o,a)) \ge \sum_{i=1}^m M(K_i \cap B(o,a)) \ge M(B(o,a)) = a$. For $d = 2$, discard empty clipped pieces $K'_i := K_i \cap B_{\Sn{2}}(o,a)$, embed $\R^3 \hookrightarrow \R^4 = \R^3 \times \R$, let $C_i \subseteq \R^3$ be the closed convex cone generated by $K'_i$, and set $\widetilde{K}_i := (C_i \times \R) \cap B_{\Sn{3}}(o,a)$. Then $\widetilde{K}_1,\dots,\widetilde{K}_m$ cover $B_{\Sn{3}}(o,a)$, and if $B_{\Sn{3}}(p, r) \subseteq \widetilde{K}_i$ ($r > 0$, $p = (y_0, t_0)$), then $q := y_0/|y_0| \in \Sn{2}$ obeys $q \cdot w = (p\cdot(w,0))/|y_0| \ge \sin r$ for every supporting normal $w \in \Sn{2}$ of $K'_i$, giving $r(K'_i) \ge r(\widetilde{K}_i)$ and $\sum_{i=1}^m r(K'_i) \ge \sum_{i=1}^m r(\widetilde{K}_i) \ge a$.
\end{proof}

\begin{remark}[Dimensional descent]
The same cone-cylinder lift $(C_i \times \R) \cap B_{\Sn{d+1}}(o,a)$ works in every dimension $d \ge 2$: if Bezdek's cap-clipped covering inequality holds for a given radius $a \in (0, \pi/2]$ on $\Sn{d+1}$, it automatically holds for the same $a$ on $\Sd$.
\end{remark}

\section{Centered Contact Bound, Hilbert Spheres, and the Steinhagen Gap}\label{sec:hilbert}

\subsection{Finite-dimensional centered contact bound}

\begin{lemma}[Balanced supporting contact family]\label{lem:kkt}
Let $K \subseteq B(o,a) \subset \Sd$ ($d \ge 1$, $0 < a \le \pi/2$) be a closed spherically convex set with maximal spherical inball $B_{\Sd}(q, r) \subseteq K$ of radius $0 < r < \pi/2$. Then there exist finitely many unit tangent vectors $u_1,\dots,u_s \in \Sn{d-1}_q := q^\perp \cap \Sd$ and positive weights $\lambda_1,\dots,\lambda_s$ summing to $1$ such that $\sum_{j=1}^s \lambda_j u_j = 0$ and
\begin{equation}\label{eq:support-tangent}
X \cdot u_j \;\le\; (\tan r)\,(X \cdot q) \qquad \text{for all } X \in K \text{ and } j = 1,\dots,s.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal{W}_0$ be the nonempty compact set of unit inward normals $w$ to hemispheres containing $K$ with $q \cdot w = \sin r$. Each $w \in \mathcal{W}_0$ writes as $w = (\sin r) q - (\cos r) u_w$ ($u_w \in q^\perp \cap \Sd$). If $0 \notin \conv\{u_w : w \in \mathcal{W}_0\}$, hyperplane separation gives a unit $v \in q^\perp$ strictly increasing $\min_{w \in \mathcal{W}} q(\tau)\cdot w$ along $q(\tau) = (\cos\tau)q - (\sin\tau)v$, contradicting maximality of $r$. Carath\'eodory's theorem gives the finite convex combination.
\end{proof}

\begin{proposition}[Finite-dimensional centered contact bound]\label{prop:finite-dim-free}
Let $d \ge 1$, $0 < a \le \pi/2$, and let finitely many closed spherically convex sets $K_1,\dots,K_m$ cover $B(o,a) \subset \Sd$ with cap-clipped inradii $r_i = r(K_i \cap B(o,a))$. Then \eqref{eq:dim-free} holds:
\[
\sum_{i=1}^m r_i \;\ge\; \sum_{i=1}^m \frac{\tan r_i}{1 + \tan r_i} \;\ge\; \frac{2}{2 + \cot(a/2)}.
\]
\end{proposition}

\begin{proof}
Replace each $K_i$ by $K_i \cap B(o,a)$ and discard empty-interior pieces. Assuming $0 < r_i < \pi/2$, set $k_i := \tan r_i$, $h_i := k_i/(1+k_i) \le r_i$, $\sigma := \sin a$, $\theta_i := \arccos(q_i\cdot o) \in [0,a]$, $A_i := \cos\theta_i$, $B_i := \cos(a-\theta_i)$ for maximal inballs $B_{\Sd}(q_i, r_i) \subseteq K_i$ with contact families $\{u_{ij}\}$ from Lemma~\ref{lem:kkt}. For every $u_i \in q_i^\perp \cap \Sd$, $\phi = \angle(o, u_i) \in [\frac{\pi}{2}-\theta_i, \frac{\pi}{2}+\theta_i]$ gives $\phi - a \in [-\frac{\pi}{2}, \frac{\pi}{2}]$ and
\begin{equation}\label{eq:cap-margin}
(\cot a)|\proj_{o^\perp} u_i| - o \cdot u_i = \frac{\sin(\phi - a)}{\sin a} \;\le\; \frac{B_i}{\sigma}.
\end{equation}
If $\sum h_i < \frac{2}{2+\cot(a/2)}$, then $P_{\mathrm{mat}} := \sum_{i=1}^m h_i \binom{1}{B_i/\sqrt{\sigma}}(1,\; A_i/\sqrt{\sigma})$ has operator norm $< 1$ via AM--GM and $\cos^2\theta_i + \cos^2(a-\theta_i) \le 1 + \cos a$. Putting $v := (I - P_{\mathrm{mat}})^{-1}\sum \binom{1}{B_i/\sqrt{\sigma}}$ and $t_i := 1 + h_i(1,\; A_i/\sqrt{\sigma})v > 0$, we have $T := \sum t_i$, $c_0 := \sigma^{-1}\sum t_i B_i$, and $t_i = 1 + h_i(T + c_0 A_i) > h_i(T + c_0 A_i)$. Choosing $u_i$ from the contact family of $K_i$ maximizing $|Y|^2$ where $Y := c_0 o + \sum t_i u_i$ yields $Y \cdot u_i \ge t_i > 0$, $\hat{Y} := Y/|Y| \in B(o,a)$ by \eqref{eq:cap-margin}, and $Y \cdot u_i > k_i(Y \cdot q_i)$ for every $i$, so $\hat{Y} \notin \bigcup K_i$, a contradiction.
\end{proof}

\subsection{Finite-section transfer to real Hilbert spheres and the Steinhagen gap}

\begin{proof}[Proof of Theorem~\ref{thm:hilbert-steinhagen}]
If $\dim\Hilb = 2$ ($\mathbb{S}(\Hilb) = \Sn{1}$), Proposition~\ref{prop:finite-dim-free} gives (a); each closed spherically convex subset of a closed semicircle has angular length at most $2 r(K_i)$ (a closed arc if it has nonempty interior, and length zero otherwise), so subadditivity of angular length gives $\sum r(K_i) \ge a$ for all $a \in (0, \pi]$ (and cap-clipped at $a = \pi/2$), giving (b). Assume $\dim\Hilb \ge 3$ and $K_i = C_i \cap \mathbb{S}(\Hilb)$ cover $B(o,a)$, where each $C_i$ is a norm-closed convex cone in a closed half-space $\{x \cdot w_i \ge 0\}$ ($w_i \in \mathbb{S}(\Hilb)$). When $0 < a \le \pi/2$, replace $C_i$ by $C_i \cap \{x \cdot o \ge (\cos a)|x|\}$ and set $w_i := o$; when $\pi/2 < a \le \pi$, keep the unclipped sets $K_i$ with their normals $w_i$ and set $r_i := r(K_i)$. Discard empty $K_i$, set $N_i := \{w \in \mathbb{S}(\Hilb) : x \cdot w \ge 0\ \forall x \in C_i\}$ ($w_i \in N_i$), and $D_i := \overline{\conv}(N_i)$. By the bipolar theorem and Hilbert projection onto $D_i$, $\dist(0, D_i) = \sin r_i$. Given $\varepsilon > 0$, pick finite convex combinations $y_i = \sum_{j=1}^{k_i}\alpha_{ij} w_{ij}$ ($w_{ij} \in N_i$) with $|y_i| \le \sin r_i + \varepsilon$, and let $F \subset \Hilb$ ($\dim F \ge 3$) contain $o$, every $w_i$, and every $w_{ij}$. Then $K_i \cap \mathbb{S}(F)$ cover $B_{\mathbb{S}(F)}(o,a)$ with inradii $r_i^{(F)}$ obeying $\sin r_i^{(F)} \le \min(1, \sin r_i + \varepsilon)$. Applying Proposition~\ref{prop:finite-dim-free} ($0 < a \le \pi/2$) and Bezdek--Schneider \cite[Theorem~1]{BezdekSchneider2010} ($\pi/2 \le a \le \pi$) on $\mathbb{S}(F)$ and letting $\varepsilon \to 0^+$ yields (a) and (b).

For (c), $B(a) := \frac{2}{2+\cot(a/2)}$ is strictly concave on $(0, \pi/2]$ with $B(0) = 0$, so $B(a)/a$ strictly decreases to $\frac{4}{3\pi} > 0.4244$, while Bezdek--Schneider \cite[Theorem~2]{BezdekSchneider2010} gives $\frac{1}{a}\sum r_i \ge R_d(a) := \frac{\pi}{a}\frac{\int_0^a \sin^{d-1}x\,dx}{\int_0^\pi \sin^{d-1}x\,dx}$, strictly increasing on $(0, \pi/2]$ (Figure~\ref{fig:lower-bounds}). Splitting at $a_0 := 7\pi/20$ for $d = 4$ gives $\max(B(a)/a, R_4(a)) > 1/2 > \sqrt{6}/5 + 1/100$; splitting at $a_1 := 2\pi/5$ for $d = 5$ gives $\max(B(a)/a, R_5(a)) > 0.46 > 1/\sqrt{5} + 1/100$; and for $d \ge 6$, $B(a)/a \ge 4/(3\pi) > 0.4244 > 1/\sqrt{6} + 1/100 \ge 1/c_d + 1/100$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{0.94\textwidth}{!}{\begin{tikzpicture}
\begin{axis}[
    width=13.0cm,
    height=8.0cm,
    xmin=0, xmax=1.64,
    ymin=0.25, ymax=1.12,
    xlabel={Cap angular radius $a$ (radians)},
    ylabel={Guaranteed covering ratio $\sum r_i / a$},
    xtick={0, 0.3927, 0.7854, 1.0996, 1.2566, 1.5708},
    xticklabels={$0$, $\frac{\pi}{8}$, $\frac{\pi}{4}$, $\frac{7\pi}{20}$, $\frac{2\pi}{5}$, $\frac{\pi}{2}$},
    ytick={0.30, 0.40, 0.50, 0.60, 0.70, 0.80, 0.90, 1.00},
    grid=major,
    grid style={gray!22, line width=0.4pt},
    legend style={at={(0.46,0.985)}, anchor=north, font=\tiny, fill=white, fill opacity=0.96, draw=gray!60, cells={anchor=west}},
    tick label style={font=\scriptsize},
    label style={font=\small\bfseries},
    clip=true
]

\addplot[ultra thick, blue!75!black, forget plot] coordinates {(0,1) (0.02, 0.98033)};
\addplot[domain=0.02:1.5708, samples=160, ultra thick, blue!75!black]
  {2*sin(deg(x/2)) / (x * (2*sin(deg(x/2)) + cos(deg(x/2))))};
\addlegendentry{NEW bound $B(a)/a = \frac{2}{a(2+\cot(a/2))}$ (all $d$, Hilbert)}

\addplot[domain=0.44:1.5708, samples=140, very thick, dashed, orange!85!black]
  {(pi / x) * (2 - 3*cos(deg(x)) + (cos(deg(x)))^3) / 4};
\addlegendentry{Bezdek--Schneider volume ratio $R_4(a)$ on $\mathbb{S}^4$}

\addplot[domain=0.68:1.5708, samples=120, very thick, dashdotted, violet!80!black]
  {(8 / (3 * x)) * (3*x/8 - sin(deg(2*x))/4 + sin(deg(4*x))/32)};
\addlegendentry{Bezdek--Schneider volume ratio $R_5(a)$ on $\mathbb{S}^5$}

\addplot[domain=0:1.5708, samples=2, red!75!black, dotted, line width=0.95pt] {0.489898};
\addlegendentry{Steinhagen: $1/c_4$, $1/c_5$, and $1/\sqrt{6} \ge 1/c_d$ ($d \ge 6$)}
\addplot[domain=0:1.5708, samples=2, red!75!black, dotted, line width=0.95pt, forget plot] {0.447214};
\addplot[domain=0:1.5708, samples=2, red!75!black, dotted, line width=0.95pt, forget plot] {0.408248};

\node[anchor=south west, font=\tiny\bfseries, scale=0.88, text=red!70!black] at (axis cs:0.02, 0.495) {$1/c_4 = \sqrt{6}/5 \approx 0.490$};
\node[anchor=west, font=\tiny\bfseries, scale=0.82, text=red!70!black] at (axis cs:0.02, 0.469) {$1/c_5 = 1/\sqrt{5} \approx 0.447$};
\node[anchor=north west, font=\tiny\bfseries, scale=0.88, text=red!70!black] at (axis cs:0.02, 0.402) {$1/\sqrt{6} \approx 0.408 \ge 1/c_d$ ($d \ge 6$)};

\addplot[only marks, mark=*, mark size=2.9pt, draw=black, fill=orange!90!black, forget plot] coordinates {(1.09956, 0.50082)};
\addplot[only marks, mark=square*, mark size=2.7pt, draw=black, fill=violet!85!black, forget plot] coordinates {(1.25664, 0.47138)};
\addplot[only marks, mark=diamond*, mark size=3.1pt, draw=black, fill=blue!80!black, forget plot] coordinates {(1.5708, 0.42441)};

\node[anchor=south west, font=\tiny, fill=white, fill opacity=0.96, text opacity=1, draw=orange!75!black, inner sep=1.8pt, rounded corners=1.2pt]
  (c4) at (axis cs:0.03, 0.545) {$d=4$ ($a_0=\frac{7\pi}{20}$): $> \frac{1}{2} > \frac{1}{c_4}+0.01$};
\draw[->, >=Latex, orange!75!black, line width=0.75pt] (c4.south east) to[out=-10, in=176] (axis cs:1.08, 0.502);

\node[anchor=west, font=\tiny, fill=white, fill opacity=0.96, text opacity=1, draw=violet!75!black, inner sep=2pt, rounded corners=1.2pt]
  (c5) at (axis cs:0.03, 0.305) {$d=5$ split $a_1=\frac{2\pi}{5}$: $\approx 0.471 > 0.46 > \frac{1}{c_5}+0.01$};
\draw[->, >=Latex, violet!75!black, line width=0.75pt] (c5.east) -- (axis cs:1.242, 0.463);

\node[anchor=east, font=\tiny, fill=white, fill opacity=0.96, text opacity=1, draw=blue!75!black, inner sep=1.8pt, rounded corners=1.2pt]
  (c6) at (axis cs:1.60, 0.305) {$d \ge 6$: $\frac{4}{3\pi} \approx 0.424 > \frac{1}{\sqrt{6}}+0.01$};
\draw[->, >=Latex, blue!75!black, line width=0.75pt] (c6.north east) -- (axis cs:1.570, 0.412);

\end{axis}
\end{tikzpicture}}
\caption{Quantitative comparison of our dimension-free lower bound $B(a)/a = \frac{2}{a(2+\cot(a/2))}$ (Theorem~\ref{thm:hilbert-steinhagen}(a), solid blue) with the Bezdek--Schneider volume--inradius ratio $R_d(a)$ for $d=4$ (dashed orange) and $d=5$ (dash-dotted purple), and the Steinhagen lines $1/c_4$, $1/c_5$, and $1/\sqrt{6} \ge 1/c_d$ ($d \ge 6$) (dotted red).}
\label{fig:lower-bounds}
\end{figure}

\section{The Higher-Dimensional Projection Inequality}\label{sec:higher-d}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}
\begin{axis}[
    name=ax1,
    width=6.3cm,
    height=6.0cm,
    xmin=0, xmax=1,
    ymin=0, ymax=1.34,
    xlabel={$s = |\mathrm{proj}_E X|$},
    ylabel={Weight value},
    title={\textbf{(a) Two-weight decomposition on $\mathbb{S}^3$}},
    title style={font=\small},
    xtick={0, 0.25, 0.5, 0.75, 1.0},
    ytick={0, 0.25, 0.5, 0.75, 1.0},
    grid=major,
    grid style={gray!22, line width=0.4pt},
    legend style={at={(0.97,0.98)}, anchor=north east, font=\tiny, fill=white, fill opacity=0.96, draw=gray!55, cells={anchor=west}},
    tick label style={font=\scriptsize},
    label style={font=\small\bfseries}
]
\addplot[domain=0:1, samples=100, ultra thick, blue!75!black] {1/(1+x)};
\addlegendentry{$m_0+m_1 = \frac{1}{1+s}$}

\addplot[domain=0:1, samples=100, very thick, dashed, orange!85!black] {0.375};
\addlegendentry{$m_0(s) = \frac{3}{8}$}

\addplot[domain=0:1, samples=100, very thick, dashdotted, teal!75!black] {(5 - 3*x)/(8*(1+x))};
\addlegendentry{$m_1(s) = \frac{5-3s}{8(1+s)}$}

\node[anchor=south west, font=\scriptsize, text=teal!65!black] at (axis cs:0.04, 0.61) {$\frac{5}{8}$};
\node[anchor=south east, font=\scriptsize, text=teal!65!black] at (axis cs:0.98, 0.14) {$\frac{1}{8}$};
\node[anchor=south east, font=\scriptsize, text=orange!80!black] at (axis cs:0.78, 0.39) {$\frac{3}{8}$};
\node[anchor=south east, font=\scriptsize, text=blue!75!black] at (axis cs:0.98, 0.52) {$\frac{1}{2}$};
\end{axis}

\begin{axis}[
    at={(ax1.east)}, anchor=west, xshift=2.60cm,
    width=5.4cm,
    height=6.0cm,
    xmin=0, xmax=1.0,
    ymin=-3.2, ymax=0.42,
    xlabel={$s = |\mathrm{proj}_E X|$},
    ylabel={Extra term $-\frac{d-3}{1+s}$},
    title={\textbf{(b) Cancellation at $d=3$ ($\mathbb{S}^3$)}},
    title style={font=\small},
    xtick={0, 0.25, 0.5, 0.75, 1.0},
    ytick={-3, -2, -1, 0},
    grid=major,
    grid style={gray!22, line width=0.4pt},
    tick label style={font=\scriptsize},
    label style={font=\small\bfseries},
    clip=false
]
\addplot[domain=0:1, samples=50, ultra thick, green!45!black] {0};
\addplot[domain=0:1, samples=100, very thick, dashed, orange!85!black] {-1/(1+x)};
\addplot[domain=0:1, samples=100, very thick, dashdotted, red!75!black] {-2/(1+x)};
\addplot[domain=0:1, samples=100, very thick, dotted, red!45!black] {-3/(1+x)};

\node[anchor=west, font=\scriptsize\bfseries, text=green!35!black] at (axis cs:1.03, 0.00) {$d=3$ ($\mathbb{S}^3$): $0$};
\node[anchor=west, font=\scriptsize\bfseries, text=orange!80!black] at (axis cs:1.03, -0.50) {$d=4$: $-\frac{1}{1+s}$};
\node[anchor=west, font=\scriptsize\bfseries, text=red!75!black] at (axis cs:1.03, -1.00) {$d=5$: $-\frac{2}{1+s}$};
\node[anchor=west, font=\scriptsize\bfseries, text=red!45!black] at (axis cs:1.03, -1.50) {$d=6$: $-\frac{3}{1+s}$};

\node[anchor=north, font=\scriptsize\bfseries, text=green!35!black, fill=green!10, draw=green!45!black, inner sep=2pt, rounded corners=1.2pt]
  at (axis cs:0.50, -0.10) {$d=3$: zero defect};
\end{axis}
\end{tikzpicture}}
\caption{Analytic mechanism behind the dimensional boundary between $\Sn{3}$ and $\Sn{4}$. \textbf{(a)} On $\Sn{3}$, $m_0(s) = \frac{3}{8}$ and $m_1(s) = \frac{5-3s}{8(1+s)}$ sum to $\frac{1}{1+s}$, matching the rim flux $1 - s$. \textbf{(b)} In general intrinsic dimension $d \ge 3$ (Theorem~\ref{thm:higher-d}), the solid integrand carries the extra defect $-\frac{d-3}{1+s}$, which vanishes identically at $d = 3$ and becomes strictly negative starting at $d = 4$.}
\label{fig:weights-defect}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:higher-d}]
Because $X \cdot o \ge \cos a > 0$ on $K$ and $\Vol_d(K) > 0$, we have $(d\int_K X\,dV + \cot a \int_A X\,dA)\cdot o \ge d\cos(a)\Vol_d(K) > 0$, so $q$ is well defined. Set $N := d + 1 \ge 4$, $k := \frac{d}{2(d+1)} \in [\frac{3}{8}, \frac{1}{2})$, $m_0(r) := k$, and $m_1(r) := \frac{1}{1+r} - k$. Since $2k = 1 - 1/N$, $(1 + 1/N)(m_1')^2 - m_1 m_1'' = \frac{d r}{(d+1)(1+r)^4} \ge 0$, so both weights satisfy Proposition~\ref{prop:bbl-trace} in ambient dimension $N$. As in Lemma~\ref{lem:s3-proj}, $\mathcal{B}_m(x, \gamma) = 0$ for every unit $v \in E^\perp$, while with $H(s) := -m_1'(s)/m_1(s) = \frac{d A_d y}{1+s}$ ($A_d := 1 + 1/d \le 4/3$, $y := \frac{2}{2+d(1-s)} \in (0,1]$),
\[
\frac{s H(s) + (1-s^2)H(s)^2}{d} = \frac{A_d s y + 2 A_d^2 y(1-y)}{1+s} \;\le\; \frac{(s+8/3)^2}{8(1+s)} \;<\; 1
\]
on $[0,1]$, yielding $\mathcal{Q}_{m_1}(\gamma) > 0$ and $\mathcal{Q}_m(x) \le 0$. Summing over an orthonormal basis of $E^\perp$ and over $m_0, m_1$ gives solid integrand $\frac{2-(d+1)s^2}{1+s} - \frac{s(1-s^2)}{(1+s)^2} = (d-1) - ds - \frac{d-3}{1+s}$ and rim integrand $1 - s$.
\end{proof}

\section{From Part~I to Higher Dimensions}\label{sec:transition}

Part~I resolves Bezdek's problem completely on $\Sn{2}$ and $\Sn{3}$ and extends the large-cap bound to every real Hilbert sphere, leaving $\Sn{4}$ ($d = 4$) as the first unrestricted open finite dimension. As Figure~\ref{fig:weights-defect}(b) illustrates, the negative defect $-\frac{d-3}{1+s}$ in Theorem~\ref{thm:higher-d} obstructs a direct single-body functional on $\Sd$ for $d \ge 4$.

To push beyond this obstruction in dimensions $d \ge 4$, we analyze the balanced contact-tangent probability law $\mu_i$ guaranteed at an original maximal inball $B_{\Sd}(c_i, r_i) \subseteq K_i$ by Lemma~\ref{lem:kkt}, with covariance matrix $\Sigma_i := \E_{\mu_i}[u u^\top]$ on $T_{c_i}\Sd \cong \R^d$ ($\Sigma_i \succeq 0$, $\tr\Sigma_i = 1$). Parts~II and~III develop two complementary analytic approaches:
\begin{itemize}
\item \textbf{Part~II (Section~\ref{sec:covariance-floor}):} Covering theorems in \emph{every finite dimension $d \ge 4$} across all cap radii $0 < a \le \pi/2$ and all finite allocations whenever pieces supplying almost all of the inradius sum satisfy a fixed relative lower bound $\Sigma_i \succeq q_d I_d$ ($q_d = 0.99/d$ for every finite $d \ge 3$, and $q_d = 0.70/(d-1)$ for every $d \ge 2500$).
\item \textbf{Part~III (Section~\ref{sec:polar-volume}):} Analytic projected polar volume bounds for balanced rank-four contact laws on the unit tangent sphere $\Sn{3} \subset T_c\Sn{4} \cong \R^4$ targeting the first open dimension $\Sn{4}$, establishing the sharp simplex maximum in every finite rank, uniform bounds for all six-contact laws and concentrated six-group supports, longest-chord duality, a conditional signed-height product bound, and a pooled-isotropy stability transfer for singular slices.
\end{itemize}

\part*{Part II: All Finite Dimensions $d \ge 4$ Under a Relative Contact-Covariance Floor}
\addcontentsline{toc}{part}{Part II: All Finite Dimensions \texorpdfstring{$d \ge 4$}{d >= 4} Under a Relative Contact-Covariance Floor}

\section{Covering Theorems in Every Finite Dimension \texorpdfstring{$d \ge 4$}{d >= 4} Under a Contact-Covariance Floor}\label{sec:covariance-floor}

Throughout this section, let $K_1,\dots,K_m$ be a finite family of closed spherically convex bodies covering a spherical cap $B(o,a) \subset \Sd$ ($0 < a \le \pi/2$), and write $S := \sum_{i=1}^m r(K_i)$ for the sum of their \emph{original} spherical inradii (where maximal inballs $B_{\Sd}(c_i, r_i) \subseteq K_i$ may extend outside $B(o,a)$). Given a threshold $q > 0$, a piece $K_i$ with $r_i > 0$ \emph{qualifies at covariance floor $q$} if there exists a balanced probability law $\mu_i$ on unit contact tangents $u \in \Sn{d-1}_{c_i} := c_i^\perp \cap \Sd$ at an original maximal inball $B_{\Sd}(c_i, r_i) \subseteq K_i$ (as in Lemma~\ref{lem:kkt}) whose covariance matrix $\Sigma_i := \E_{\mu_i}[u u^\top]$ on $T_{c_i}\Sd = c_i^\perp \cong \R^d$ satisfies $\Sigma_i \succeq q I_d$. Note that $\tr(\Sigma_i) = 1$, so the isotropic value is $q = 1/d$. All other pieces are called \emph{exceptional}; we write $y \in [0,1]$ for the fraction of $S$ supplied by exceptional pieces (with arbitrary finite count and arbitrary positions), and $P \in [0, 1-y]$ for the largest share $r_i/S$ among qualifying pieces.

\subsection{Main theorems of Part~II}

Our main theorem in Part~II establishes the covering inequality $S \ge a$ across \emph{every remaining finite dimension $d \ge 4$} (and applies verbatim at $d = 3$, already unconditionally settled in Part~I) for all cap radii $0 < a \le \pi/2$ and all finite allocations under a fixed relative contact-covariance floor.

\begin{theorem}[Unified all-finite-dimensions covariance floor $q_d = 0.99/d$]\label{thm:all-d-99}
Let $d \ge 3$ be any finite integer (in particular, any remaining open dimension $d \ge 4$), let $0 < a \le \pi/2$, and suppose finitely many closed spherically convex bodies $K_1,\dots,K_m$ cover $B(o,a) \subset \Sd$ with sum of original angular inradii $S$. Put $q_d := 0.99/d$, and let $y$ be the fraction of $S$ supplied by pieces not qualifying at covariance floor $q_d$. Then $S \ge a$ whenever:
\begin{enumerate}
\item[(a)] \textbf{Every finite $d \ge 3$:} $y \le \dfrac{1}{10^6\, d^{5/2}}$ (allowing arbitrarily many exceptional pieces of total inradius share $\le y$);
\item[(b)] \textbf{High-dimensional inverse-linear and short-angle upgrade ($d \ge 100$):}
\[
y \;\le\; \max\!\left\{\frac{1}{103\, d},\;\; \frac{1}{115(\sqrt{d} + d S)}\right\}.
\]
In particular, for $d \ge 100$ and short caps $S \le 1/\sqrt{d}$, the admissible exceptional share is at least $\frac{1}{230\sqrt{d}}$.
\end{enumerate}
\end{theorem}

In sufficiently high dimensions, the relative covariance floor drops $30\%$ below exact isotropy while retaining the same improved inverse-linear and short-angle exception allowances.

\begin{theorem}[Weaker covariance floor $q_d = 0.70/(d-1)$ for $d \ge 2500$]\label{thm:all-d-70}
Let $d \ge 2500$ and $0 < a \le \pi/2$. For any finite cover of $B(o,a) \subset \Sd$ by closed spherically convex bodies with sum of original angular inradii $S$, put $q_d := 0.70/(d-1)$. Then $S \ge a$ whenever the exceptional share $y$ satisfies
\[
y \;\le\; \max\!\left\{\frac{1}{103\, d},\;\; \frac{1}{115(\sqrt{d} + d S)}\right\}.
\]
\end{theorem}

For near-hemisphere sums or distributed allocations in dimensions $d \ge 12$, much larger $O(1/d)$ exceptional shares are already excluded directly in the ambient sphere.

\begin{theorem}[Near-hemisphere and distributed regimes for $d \ge 12$]\label{thm:near-hemi-dist}
Let $d \ge 12$, $0 < a \le \pi/2$, and $q_d := \bigl(1 - \frac{1}{5d}\bigr)/d$. Then $S \ge a$ holds whenever either:
\begin{enumerate}
\item[(a)] \textbf{Near-hemisphere sums:} $S \ge \frac{\pi}{2} - \frac{1}{4\sqrt{d}}$ and $y \le \frac{0.035}{d+1}$; or
\item[(b)] \textbf{Distributed inradii (all cap radii):} $P \le \frac{1.2}{\sqrt{d}}$ and $y \le \frac{0.13}{d+1}$.
\end{enumerate}
\end{theorem}

\subsection{Geometric and analytic tools}

Throughout this section, write $\kappa_k := \pi^{k/2}/\Gamma(k/2+1)$ for the volume of the unit Euclidean $k$-ball,
\[
V_k(\theta) \;:=\; \Vol_k\bigl(B_{\Sn{k}}(o, \theta)\bigr) \;=\; k\,\kappa_k \int_0^\theta \sin^{k-1} t\, dt
\]
for the exact $k$-dimensional spherical volume of a cap of angular radius $\theta \in [0, \pi]$ on $\Sn{k}$, and $\alpha_k > 0$ for the $k$-dimensional regular-simplex volume-ratio constant defined by
\[
\alpha_k^k := \frac{k^{k/2}(k+1)^{(k+1)/2}}{k!\,\kappa_k}
\]
(the volume of a regular $k$-simplex of unit inradius divided by $\kappa_k$, entering via Ball's reverse isoperimetric inequality \cite{Ball1991rev}).

\begin{lemma}[Small-radius spherical lune/zone width and ambient cap fraction]\label{lem:small-zone}
Let $K \subset \Sd$ ($d \ge 2$) be a closed spherically convex body of spherical inradius $r > 0$ satisfying $T_r := \tan r \le 1/\sqrt{d}$. Then:
\begin{enumerate}
\item[(a)] $K$ is contained in a spherical lune $L = \{x \in \Sd : x \cdot u_+ \ge 0,\; x \cdot u_- \ge 0\}$ (and therefore also in the centered spherical zone $\{x \in \Sd : |n \cdot x| \le \sin w\}$ with $n := (u_+ - u_-)/|u_+ - u_-|$) of half-angle
\[
w \;\le\; \frac{\arctan(T_r\sqrt{d k/\ell}) + \arctan(T_r\sqrt{d \ell/k})}{2} \;\le\; \frac{d+1}{\sqrt{d+2}}\, r \;\le\; \sqrt{d+1}\, r,
\]
where $k := \lfloor (d+1)/2\rfloor$ and $\ell := d + 1 - k$.
\item[(b)] Inside any parent cap $B(o, S) \subset \Sd$ ($0 < S \le \pi/2$), the fraction of $\Vol_d(B(o,S))$ occupied by $K$ satisfies
\[
\frac{\Vol_d(B(o,S) \cap K)}{\Vol_d(B(o,S))} \;\le\; \frac{2\kappa_{d-1}}{\kappa_d}\frac{w}{S} \;\le\; \frac{2\kappa_{d-1}}{\kappa_d}\frac{d+1}{\sqrt{d+2}}\frac{r}{S} \;<\; (d+1)\frac{r}{S}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), apply Lemma~\ref{lem:kkt} at a maximal inball $B_{\Sd}(c, r) \subseteq K$ to obtain a balanced contact family of at most $N_0 := d + 1$ unit tangents $u_1,\dots,u_{N_0} \in c^\perp \cap \Sd$ with nonnegative weights $p_i$ summing to $1$ (padding with zero weights if fewer than $d+1$ contacts are active), so each inward supporting normal is $w_i = (\sin r) c - (\cos r) u_i$ with $\sum p_i u_i = 0$. Pick a uniformly random $k$-element subset $I \subset \{1,\dots,N_0\}$ and put $X_I := \sum_{i \in I} p_i u_i$, $v := |X_I|$, $p := \sum_{i \in I} p_i$, $S_2 := \sum_{i=1}^{N_0} p_i^2 \ge 1/N_0$, and $C_0 := \frac{k\ell}{N_0(N_0-1)}$. By elementary subset counting (using $\sum u_i p_i = 0$), $\E[v^2] = C_0 S_2$ and $\E[p(1-p)] = C_0(1 - S_2)$. Whenever $v > 0$, averaging the inward normals over $I$ and over its complement $I^c$ produces two unit inward supporting normals
\[
u_+ := \frac{p(\sin r)c - (\cos r)X_I}{\sqrt{p^2\sin^2 r + v^2\cos^2 r}}, \qquad
u_- := \frac{(1-p)(\sin r)c + (\cos r)X_I}{\sqrt{(1-p)^2\sin^2 r + v^2\cos^2 r}}
\]
enclosing $K$ in the spherical lune $L_I = \{x \cdot u_+ \ge 0,\; x \cdot u_- \ge 0\}$ of dihedral half-angle $w_I \in (0, \pi/2)$ determined by $\cos(\pi - 2w_I) = u_+ \cdot u_-$, equivalently $\cot(2w_I) = \frac{v^2 - T_r^2 p(1-p)}{T_r v}$. For the uniform simplex values $v_* := \sqrt{C_0/N_0}$ and $p_* := k/N_0$, put $J_* := [v_*^2 - T_r^2 p_*(1-p_*)]/v_* \ge 0$ (nonnegative precisely when $T_r \le 1/\sqrt{d}$). Then
\[
\frac{\E[v^2 - T_r^2 p(1-p)]}{\sqrt{\E[v^2]}} = \sqrt{C_0}\frac{(1+T_r^2)S_2 - T_r^2}{\sqrt{S_2}} \;\ge\; J_*
\]
since the middle expression increases with $S_2 \ge 1/N_0$. Because $\E[v] \le \sqrt{\E[v^2]}$ and $J_* \ge 0$, some subset $I$ with $v > 0$ obeys $v^2 - T_r^2 p(1-p) \ge J_* v$, so $\cot(2w_I) \ge J_*/T_r$. Since $\cot$ decreases on $(0, \pi)$, $w_I$ is at most the regular-simplex value $\frac{1}{2}[\arctan(T_r\sqrt{dk/\ell}) + \arctan(T_r\sqrt{d\ell/k})]$. By concavity of $\arctan$ and $\arctan(c T_r) \le c r$ for $c \ge 1$, this is at most $\arctan(c_d T_r) \le c_d r \le \frac{d+1}{\sqrt{d+2}} r \le \sqrt{d+1}\, r$. Since $u_+ \cdot u_- = -\cos(2w_I)$, we have $|u_+ + u_-| = 2\sin w_I$ and $|u_+ - u_-| = 2\cos w_I$; putting the orthonormal vectors $e := \frac{u_+ + u_-}{2\sin w_I}$ and $n := \frac{u_+ - u_-}{2\cos w_I}$ in $M := \operatorname{span}(u_+, u_-)$ gives $u_\pm = (\sin w_I)e \pm (\cos w_I)n$. Hence $x \in L_I \iff |x \cdot n| \le (\tan w_I)(x \cdot e)$, which implies $(x\cdot n)^2 \le (\tan^2 w_I)(1 - (x\cdot n)^2)$ and therefore $|x \cdot n| \le \sin w_I$. Thus $K \subseteq L_I \subseteq \{|n \cdot x| \le \sin w_I\}$.

For (b), let $M = \operatorname{span}(e, n)$ be the lune $2$-plane from (a). Applying two successive circular symmetrizations---first within $M$ at fixed projection length onto $M$ to align $\proj_M o$ with the bisector $e$, and second within $\operatorname{span}(e, \proj_{M^\perp} o)$ conditioning on all remaining orthogonal coordinates---shows that $\Vol_d(B(o,S) \cap L_I)$ is maximized when the parent pole $o$ aligns with $e \in M$. In that aligned orientation, write $x = (\cos t \cos\psi) e + (\sin t \cos\psi) n + (\sin\psi)\xi$ ($t \in (-S, S)$, $\psi \in [0, \pi/2)$, $\xi \in \Sn{d-2}$); membership in $L_I$ is simply $|t| \le w_I$, while membership in $B(o, S)$ is $\cos\psi \ge \cos S / \cos t$, i.e., $\sin\psi \le \sqrt{1 - \cos^2 S/\cos^2 t} = \sin S \sqrt{1 - \tan^2 t / \tan^2 S}$. Integrating $\cos\psi \sin^{d-2}\psi\, d\psi$ gives the exact marginal density of $|t| \in (0, S)$ on $B(o, S)$ proportional to $(1 - \tan^2 t/\tan^2 S)^{(d-1)/2}$, whereas the coordinate $t = S|Y_1|$ of a uniform point $Y$ in the Euclidean unit $d$-ball $B^d$ has density proportional to $(1 - t^2/S^2)^{(d-1)/2}$. For $0 < t < S \le \pi/2$, the ratio
\[
\frac{1 - \tan^2 t/\tan^2 S}{1 - t^2/S^2}
= \frac{S^2}{\tan^2 S}\cdot \frac{\tan^2 S - \tan^2 t}{S^2 - t^2}
= \frac{S^2}{\sin^2 S}\,\frac{\sinc(S+t)\,\sinc(S-t)}{\cos^2 t}
\]
is strictly increasing in $t \in (0, S)$: indeed, using Euler's product $-\log\sinc v = \sum_{n \ge 1} \int_0^v \frac{2s}{(n\pi)^2 - s^2}\, ds$, its logarithmic derivative divided by $2t$ is
\[
\frac{\tan t}{t} - \sum_{n \ge 1}\Bigl(\frac{1}{(n\pi - S)^2 - t^2} + \frac{1}{(n\pi + S)^2 - t^2}\Bigr)
\]
which by convexity of $s \mapsto (s^2 - t^2)^{-1}$ is minimized at $S = \pi/2$, where the ratio is simply $1/(1 - (2t/\pi)^2)$, manifestly strictly increasing. Hence $|t|/S$ on $B(o, S)$ strictly stochastically dominates $|Y_1|$ on $B^d$, so
\[
\frac{\Vol_d(B(o,S) \cap K)}{\Vol_d(B(o,S))} \;\le\; \mathbb{P}_{B(o,S)}\!\Bigl(\frac{|t|}{S} \le \frac{w}{S}\Bigr) \;\le\; \mathbb{P}_{B^d}\!\Bigl(|Y_1| \le \frac{w}{S}\Bigr) \;\le\; \frac{2\kappa_{d-1}}{\kappa_d}\frac{w}{S},
\]
since the density of $|Y_1|$ on $B^d$ is maximized at $0$ with value $2\kappa_{d-1}/\kappa_d$. Finally, applying Cauchy--Schwarz to $\Gamma(u+1/2) = \int_0^\infty t^{u-1/2} e^{-t}\, dt \le \sqrt{u}\,\Gamma(u)$ at $u = (d+1)/2$ yields $\frac{2\kappa_{d-1}}{\kappa_d} = \frac{2\Gamma(d/2+1)}{\sqrt{\pi}\Gamma((d+1)/2)} \le \sqrt{2(d+1)/\pi}$, and $\sqrt{2(d+1)/\pi}\cdot\frac{d+1}{\sqrt{d+2}} < d + 1$ for all $d \ge 2$.
\end{proof}

\begin{lemma}[Translated great-$k$-section inradius and volume bounds]\label{lem:section-bounds}
Let $K \subset \Sd$ ($d \ge 3$) be a closed spherically convex body with maximal inball $B_{\Sd}(c, r) \subseteq K$ ($0 < r < \pi/2$) and balanced contact-tangent law $\mu$ on $T_c\Sd \cong \R^d$ with covariance $\Sigma \succeq q I_d$ ($q > 0$). Write $g := (\det\Sigma)^{1/d}$, $C_k^2 := \frac{d(d+1)}{k(k+1)}$, and $\beta^2 := \frac{1+q}{d(d+1)q^2}$. Then:
\begin{enumerate}
\item[(a)] \textbf{Full-$d$ volume inflation:} The ambient spherical volume of the contact envelope $E(K) := \{x \in \Sd : x \cdot u \le (\tan r)(x \cdot c)\ \forall u \in \operatorname{supp}(\mu)\}$ satisfies
\[
\Vol_d\bigl(E(K)\bigr)
\;\le\; (d g)^{-d}\, V_d\bigl(\arctan(\alpha_d \tan r)\bigr)
\;\le\; (d q)^{-d}\, V_d\bigl(\arctan(\alpha_d \tan r)\bigr).
\]
\item[(b)] \textbf{Arbitrary great $k$-sections ($1 \le k \le d$):} Let $W \subset \R^{d+1}$ be any $(k+1)$-dimensional linear subspace and $K_W := K \cap \mathbb{S}(W)$. Then the spherical inradius of $K_W$ in $\mathbb{S}(W) \cong \Sn{k}$ satisfies
\[
r(K_W) \;\le\; \arctan(\beta C_k \tan r) \;\le\; \beta C_k r,
\]
and the $k$-dimensional spherical volume of $K_W$ satisfies
\[
\Vol_k(K_W) \;\le\; V_k\bigl(\arctan(\alpha_k \beta C_k \tan r)\bigr).
\]
\item[(c)] \textbf{Simplex multiplier bounds:} For every $k \ge 3$, $\alpha_k^2 \le \frac{3}{4}k$; for every $k \ge 12$, $\alpha_k \le \frac{3}{4}\sqrt{k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\operatorname{supp}(\mu)$ spans $T_c\Sd$ with zero mean, $E(K)$ lies in the open hemisphere $\{x \cdot c > 0\}$. In the gnomonic chart $y = (c + v)/\sqrt{1+|v|^2}$ ($v \in T_c\Sd$), $E(K)$ maps onto $(\tan r) P_{\mathrm{pol}}$, where $P_{\mathrm{pol}} := \{v \in \R^d : v \cdot u \le 1\ \forall u \in \operatorname{supp}(\mu)\}$.

We first prove a unified anisotropic translated-ellipsoid bound for $P_{\mathrm{pol}}$ (adapting \cite[Proposition~4]{Ball1992}): let $z + A B^k \subseteq P_{\mathrm{pol}}$ be any translated $k$-dimensional ellipsoid ($1 \le k \le d$), where $A \succeq 0$ has rank $k$, range $F \subseteq \R^d$, and $k$-volume radius $d_A := (\det(A|_F))^{1/k}$, and set $\gamma := (\det(\proj_F \Sigma|_F))^{1/k} \ge q$. Every $u \in \operatorname{supp}(\mu)$ obeys $W(u) := |Au| \le 1 - z \cdot u$. Squaring and averaging under $\mu$ ($\E[u]=0, \E[uu^\top]=\Sigma$) gives $\tr(\Sigma A^2) = \E[W^2] \le 1 + z^\top \Sigma z$. On the other hand, writing $m_W := \E[W u]/\E[W]$ (the case $\E[W] = 0$ is trivial), since $\E[Au] = 0$, Cauchy--Schwarz yields
\[
\bigl(\tr(\Sigma A)\bigr)^2 = \bigl(\E[(Au)\cdot(u - m_W)]\bigr)^2 \;\le\; \bigl(\E[W]\bigr)^2 - \bigl|\E[W u]\bigr|^2 = \E\bigl[W(u)W(u')(1 - u \cdot u')\bigr],
\]
where $u, u' \sim \mu$ are independent. Replacing each $W$ by its upper bound $1 - z\cdot u$ (valid since $1 - u\cdot u' \ge 0$) and expanding using $\E[u] = \E[u'] = 0$ gives
\[
\bigl(\tr(\Sigma A)\bigr)^2 \;\le\; \E\bigl[(1 - z\cdot u)(1 - z\cdot u')(1 - u\cdot u')\bigr] = 1 - |\Sigma z|^2.
\]
Because $\Sigma \succeq q I_d$, we have $|\Sigma z|^2 = z^\top \Sigma^2 z \ge q\, z^\top \Sigma z$. Multiplying $\tr(\Sigma A^2) \le 1 + z^\top \Sigma z$ by $q$ and adding to $(\tr(\Sigma A))^2 \le 1 - |\Sigma z|^2$ cancels $z^\top \Sigma z$, leaving $(\tr(\Sigma A))^2 + q\,\tr(\Sigma A^2) \le 1 + q$. By AM--GM on the $k$ positive eigenvalues of $(\proj_F \Sigma|_F)^{1/2}(A|_F)(\proj_F \Sigma|_F)^{1/2}$ and of $(\proj_F \Sigma|_F)(A|_F)^2$, we have $\tr(\Sigma A) \ge k\gamma\, d_A$ and $\tr(\Sigma A^2) \ge k\gamma\, d_A^2$, whence
\begin{equation}\label{eq:aniso-ellipsoid}
k\gamma(k\gamma + q)\, d_A^2 \;\le\; 1 + q.
\end{equation}

\begin{itemize}
\item For (a), apply \eqref{eq:aniso-ellipsoid} at $k = d$ ($\gamma = g$) to John's maximal-volume inscribed ellipsoid of $P_{\mathrm{pol}}$: its volume radius $d_A$ satisfies $d_A^2 \le \frac{1+q}{dg(dg+q)} \le (dg)^{-2}$ (since $dg \le \tr(\Sigma) = 1 \implies dg(dg+q) \ge (dg)^2(1+q)$). By Ball's reverse isoperimetric inequality \cite{Ball1991rev}, $\Vol_d((\tan r) P_{\mathrm{pol}}) \le \kappa_d(d_A \alpha_d \tan r)^d \le (dg)^{-d}\kappa_d(\alpha_d \tan r)^d$. Because the gnomonic Jacobian $(1+|v|^2)^{-(d+1)/2}$ is radially decreasing, spherical rearrangement against the centered ball of the same Euclidean volume yields
\[
\Vol_d(E(K)) \;\le\; V_d\bigl(\arctan((dg)^{-1}\alpha_d \tan r)\bigr) \;\le\; (dg)^{-d}\, V_d\bigl(\arctan(\alpha_d \tan r)\bigr),
\]
using $dg \le 1$ and the fact that $u \mapsto u^{-d} V_d(\arctan u) = \frac{d\kappa_d}{u^d}\int_0^u \frac{s^{d-1}}{(1+s^2)^{(d+1)/2}}\,ds$ decreases on $(0, \infty)$. Finally $g \ge q$ gives $(dg)^{-d} \le (dq)^{-d}$.
\item For (b), put $\rho := |\proj_W c|$; if $\rho = 0$, $E(K) \cap \mathbb{S}(W) = \emptyset$. Otherwise let $e := \proj_W(c)/\rho$ and $F_W := W \cap e^\perp \cong \R^k$. In the gnomonic chart $y = (e+v)/\sqrt{1+|v|^2}$ ($v \in F_W$) on $\mathbb{S}(W)$, the original gnomonic coordinate is $y/(y\cdot c) - c = e/\rho - c + v/\rho$, so $E(K) \cap \mathbb{S}(W)$ in $v$-coordinates is a translate and $\rho$-rescaling of a $k$-dimensional affine section $S_k$ of $(\tan r) P_{\mathrm{pol}}$. By \eqref{eq:aniso-ellipsoid} and $\gamma \ge q$, every translated $k$-ellipsoid inside $P_{\mathrm{pol}}$ has volume radius at most $\sqrt{\frac{1+q}{k(k+1)q^2}} = \beta C_k$. Since $\rho \le 1$, any spherical ball $B_{\mathbb{S}(W)}(p, b) \subseteq K_W$ has image in the rescaled $c$-chart section $S_k$ containing a $k$-ellipsoid of volume radius at least $\tan b / (p\cdot c) \ge \tan b$, forcing $\tan b \le \beta C_k \tan r$ and $b \le \arctan(\beta C_k \tan r) \le \beta C_k r$. Applying Ball's sharp $k$-dimensional volume-ratio theorem \cite{Ball1991rev} to the section gives Euclidean $k$-volume $\le \kappa_k(\alpha_k \beta C_k \tan r)^k$, and radial rearrangement against $(1+|v|^2)^{-(k+1)/2}$ yields $\Vol_k(K_W) \le V_k(\arctan(\alpha_k \beta C_k \tan r))$.
\item For (c), set $E_k := k!\,\kappa_k / (k+1)^{(k+1)/2}$ so $\alpha_k^2/k = E_k^{-2/k}$. Direct evaluation gives $E_3 = \pi/2 > (4/3)^{3/2}$ and $E_4 = 12\pi^2/(25\sqrt{5}) > (4/3)^2$, while $E_{k+2}/E_k = 2\pi\bigl(\frac{k+1}{k+3}\bigr)^{(k+3)/2} \ge \pi/2 > 4/3$, proving $\alpha_k^2 \le 3k/4$ for all $k \ge 3$. Likewise, setting $B_k := (\alpha_k/\sqrt{k})^k = (k+1)^{(k+1)/2}/(k!\,\kappa_k)$, we check $B_{12} < 85000/12^6 < (3/4)^{12}$ and $B_{13} < 325000/13^{13/2} < (3/4)^{13}$, while for all $k \ge 12$,
\[
\frac{B_{k+2}}{B_k} = \frac{k+3}{2\pi(k+1)}\Bigl(1 + \frac{2}{k+1}\Bigr)^{(k+1)/2} \;\le\; \frac{15\, e}{26\pi} \;<\; \frac{9}{16} = \Bigl(\frac{3}{4}\Bigr)^2,
\]
proving $\alpha_k \le \frac{3}{4}\sqrt{k}$ for all $k \ge 12$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Contact-envelope enlargement, first-cut multiplier $1$, and ordered exterior cuts]\label{lem:enlargement-cuts}
Let $K \subset \Sd$ ($d \ge 3$) qualify at covariance floor $q > 0$ with maximal inball $B_{\Sd}(c, b) \subseteq K$ ($0 < b < \pi/2$) and balanced contact law $\mu$.
\begin{enumerate}
\item[(a)] \textbf{Enlargement:} For any $v > 0$ with $\sin v \sqrt{1 + (q^{-2}-1)\sin^2 b} < 1$, put
\[
\Delta(v) := \arcsin\!\Bigl(\sin v \sqrt{1 + (q^{-2}-1)\sin^2 b}\Bigr), \qquad b' := b + \Delta(v).
\]
If $b' < \pi/2$, then the enlarged contact envelope $E'(K) := \{x \in \Sd : x \cdot u \le (\tan b')(x \cdot c)\ \forall u \in \operatorname{supp}(\mu)\}$ contains the open $v$-neighborhood of $K$ in its interior, and $B_{\Sd}(c, b')$ is a maximal inball of $E'(K)$ with the exact same balanced contact-tangent law $\mu$ (in particular, its full-$d$ first-cut inradius multiplier is exactly $1$).
\item[(b)] \textbf{Ordered greedy selection and telescoped budget:} Given nonnegative shares $s_1 \ge s_2 \ge \dots$ of total $\le 1$ with leading share $P = s_1 > 1/d$, repeatedly select the largest remaining share as long as it exceeds the remaining sum divided by the current surviving dimension, stopping at dimension $k = d - m_{\mathrm{cut}}$ ($1 \le m_{\mathrm{cut}} \le d-1$) with remaining sum $R$ and every remaining share $\le R/k$. Then $R/k \le (1-P)/(d-1)$, and with $C_j^2 = \frac{d(d+1)}{j(j+1)}$:
\begin{equation}\label{eq:telescoped-budget}
s_1^2 + \sum_{j=2}^{m_{\mathrm{cut}}} C_{d-j+1}^2 s_j^2 + C_k^2 R^2 \;\le\; P^2 + \frac{d+1}{d-1}(1-P)^2,
\end{equation}
while $\sum_{j=1}^{m_{\mathrm{cut}}} C_{d-j+1}^2 \le d(d+1)$.
\item[(c)] \textbf{Successive exterior cuts:} If a parent cap $B(o, A_0) \subset \Sd$ ($0 < A_0 \le \pi/2$) is cut successively outside the interiors of $m_{\mathrm{cut}}$ closed spherically convex sets whose current great-section inradii are at most $\rho_1,\dots,\rho_{m_{\mathrm{cut}}}$, with $\sum_{j=1}^{m_{\mathrm{cut}}} \rho_j^2 < A_0^2$, then for every $A < \sqrt{A_0^2 - \sum_{j=1}^{m_{\mathrm{cut}}} \rho_j^2}$ there exists a great $k$-dimensional cap ($k = d - m_{\mathrm{cut}}$) of radius $A$ contained in $B(o, A_0)$ and disjoint from the interiors of all $m_{\mathrm{cut}}$ sets.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), for every unit $w \in T_c\Sd$, $U \cdot w$ ($U \sim \mu$) has mean $0$, variance $\ge q$, and lower bound $-1$, so some $u \in \operatorname{supp}(\mu)$ satisfies $u \cdot w \ge q$. Applying this to $w = \proj_{c^\perp} y / |\proj_{c^\perp} y|$ for $y \in E(K)$ yields $c \cdot y \ge \cos b / \sqrt{1 + (q^{-2}-1)\sin^2 b}$. Each defining outward normal $n' = (\cos b')u - (\sin b')c$ of $E'(K)$ then obeys $-n' \cdot y \ge \frac{\sin\Delta(v)}{\cos b}(c \cdot y) \ge \sin v$ on $K$, placing the open $v$-neighborhood of $K$ inside $\operatorname{int} E'(K)$. Averaging the inward normals $(\sin b')c - (\cos b')u$ gives $(\sin b') c$, confirming $r(E'(K)) = b'$.

For (b), after removing $s_1 = P$, the artificial $(d-1)$-tuple $(s_2,\dots,s_{m_{\mathrm{cut}}}, R/k,\dots,R/k)$ has nonincreasing means, giving $R/k \le (1-P)/(d-1)$. With $(d-1)$-dimensional weights $\widetilde{C}_j^2 := \frac{(d-1)d}{j(j+1)} = \frac{d-1}{d+1} C_j^2$, extreme uniform prefixes of length $\ell$ have weighted sum $\frac{d-1}{\ell(d-\ell)} \le 1$; convexity and exact telescoping $\sum_{r=1}^k \frac{1}{r(r+1)} = \frac{k}{k+1}$ yield \eqref{eq:telescoped-budget}, while $\sum_{j=1}^{m_{\mathrm{cut}}} C_{d-j+1}^2 \le d^2 < d(d+1)$.

For (c), at each step $j$, take a supporting great hyperplane of the section at signed clearance $\le \rho_j$ from the current pole $p$ (cutting through $p$ if nonpositive or empty, else shifting past by $\rho_j + \delta$ with small $\delta > 0$). By the spherical Pythagorean theorem $\cos R_{\mathrm{new}} = \cos R_0 / \cos(\rho_j + \delta)$ and the inequality $\cos\sqrt{x^2 + y^2} \le \cos x \cos y$ on $x^2 + y^2 < (\pi/2)^2$ (since $u \mapsto \log\cos\sqrt{u}$ is concave with value $0$ at $0$, hence subadditive), we obtain $\cos R_{\mathrm{new}} \le \cos\sqrt{R_0^2 - (\rho_j+\delta)^2}$, i.e., $R_{\mathrm{new}}^2 \ge R_0^2 - (\rho_j+\delta)^2$. Iterating $m_{\mathrm{cut}}$ times with sufficiently small $\delta > 0$ proves (c).
\end{proof}

\begin{lemma}[Local small-ball clipped-inradius demand]\label{lem:local-demand}
Let $B_{\Sd}(X, H) \subset \Sd$ ($0 < H < \pi/4$) be a closed spherical ball covered by finitely many closed spherically convex sets $K_1,\dots,K_m$, and let $t_i := r(K_i \cap B_{\Sd}(X, H))$ be the clipped inradius of each piece. Then
\[
\sum_{i=1}^m t_i \;\ge\; \sinc(2H)\, H = \frac{\sin(2H)}{2}.
\]
\end{lemma}

\begin{proof}
The gnomonic map $g(y) := \proj_{X^\perp} y / (y \cdot X)$ sends $B_{\Sd}(X, H)$ onto the Euclidean ball $B_E(0, \tan H) \subset T_X\Sd$ and each clipped piece $K_i \cap B_{\Sd}(X, H)$ onto a closed Euclidean convex body $\widetilde{K}_i \subseteq B_E(0, \tan H)$. By Kadets's Euclidean theorem \cite{Kadets2005}, $\sum_{i=1}^m r_E(\widetilde{K}_i) \ge \tan H$. On $B_E(0, \tan H)$, every unit Euclidean step pulls back under $g^{-1}$ to spherical length at least $\cos^2 H$, so $t_i \ge (\cos^2 H)\, r_E(\widetilde{K}_i)$. Summing gives $\sum t_i \ge (\cos^2 H)\tan H = \frac{1}{2}\sin(2H) = \sinc(2H)\, H$.
\end{proof}

\begin{lemma}[Random small skew-matrix rotation]\label{lem:random-rot}
Let $d \ge 3$, let $x, n \in \Sd$ be unit vectors, and choose a skew-symmetric matrix $A \in \so(d+1)$ uniformly in the Frobenius ball $\{A \in \so(d+1) : \|A\|_F \le \varepsilon\}$. If $\varepsilon + w < 0.02$ ($w \ge 0$, $\varepsilon > 0$), then $\exp(A)$ moves every point of $\Sd$ by angular distance at most $\varepsilon$, and for the spherical zone $Z := \{z \in \Sd : |n \cdot z| \le \sin w\}$,
\[
\mathbb{P}\bigl(\exp(A)x \in Z\bigr) \;\le\; \frac{3 d w}{\varepsilon}.
\]
\end{lemma}

\begin{proof}
Since $\|A\|_{\mathrm{op}} \le \|A\|_F \le \varepsilon$, every orbit $t \mapsto \exp(tA)x$ ($t \in [0,1]$) has length $\le \varepsilon$. If a hit occurs, $|n \cdot x| \le w + \varepsilon < 0.02$. Putting $u := \proj_{x^\perp} n / |\proj_{x^\perp} n|$ and $B := (u x^\top - x u^\top)/\sqrt{2} \in \so(d+1)$ ($\|B\|_F = 1$, $\|B\|_{\mathrm{op}} = 1/\sqrt{2}$), the directional derivative $\int_0^1 n^\top e^{(1-s)A} B e^{sA} x\, ds$ of $n \cdot \exp(A)x$ along $B$ differs from $n\cdot(Bx) \ge \sqrt{1-0.02^2}/\sqrt{2}$ by at most $\varepsilon/\sqrt{2} < \varepsilon$, staying strictly above $2/3$ throughout $\|A\|_F \le \varepsilon$. Hence every line parallel to $B$ meets the hit set in length $\le 3\sin w \le 3w$. Integrating over $B^\perp$ in dimension $D = d(d+1)/2$ gives $\mathbb{P}(\exp(A)x \in Z) \le \frac{3w}{\varepsilon}\frac{\kappa_{D-1}}{\kappa_D} \le \frac{3dw}{\varepsilon}$ (since $\frac{\kappa_{D-1}}{\kappa_D} \le \sqrt{\frac{D+1}{2\pi}} < d$ for $d \ge 3$).
\end{proof}

\begin{lemma}[Angular sine-power comparison and log-convexity]\label{lem:angular-logconv}
Let $k \ge 1$ and $0 < \theta \le S \le \pi/2$. Then:
\begin{enumerate}
\item[(a)] $V_k(\theta)/V_k(S) \le (\sin\theta/\sin S)^k$;
\item[(b)] for fixed $M \ge 1$ and $z \in (0, 1)$, the ratio $S \mapsto \frac{\sin(\arctan(M\tan(z S)))}{\sin S}$ is log-convex as a function of $u = S^2$ on $(0, \pi/2]$, hence attains its maximum on $[0, \pi/2]$ at an endpoint ($S \to 0^+$ with limit $M z$, or $S = \pi/2$ with value $\frac{M\tan(z\pi/2)}{\sqrt{1 + M^2\tan^2(z\pi/2)}}$);
\item[(c)] for $k \ge 3$, $V_k(\theta)/\theta^2$ is nondecreasing on $(0, \pi/2]$;
\item[(d)] for fixed $M \ge 1$ and $S \in (0, \pi/2]$, the ambient cap volume $z \mapsto V_d(\arctan(M\tan(z S)))$ is convex in $z$ on any interval $[0, p]$ satisfying $2(M^2 - 1)\sin^2(p\pi/2) \le d - 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), substituting $\sin t = u\sin\theta$ gives $V_k(\theta)/\sin^k\theta = k\kappa_k \int_0^1 u^{k-1}(1 - u^2\sin^2\theta)^{-1/2}\,du$, which increases in $\theta \in (0, \pi/2]$.

For (b), write $\sin(\arctan(M\tan(zS))) = \frac{M\sin(zS)}{\sqrt{1 + (M^2 - 1)\sin^2(zS)}}$, so
\[
\frac{\sin(\arctan(M\tan(zS)))}{\sin S}
= M z \cdot \frac{\sinc(zS)}{\sinc S} \cdot \bigl(1 + (M^2 - 1)\sin^2(zS)\bigr)^{-1/2}.
\]
Setting $u = S^2 \in (0, \pi^2/4]$, we verify that the logarithm of each factor is convex in $u$:
\begin{itemize}
\item Putting $Y(v) := 1 - v\cot v = \sum_{n=1}^\infty b_n v^{2n}$ on $[0, \pi)$, differentiating $v Y' = v^2 - Y + Y^2$ yields $(2n+1)b_n = \mathbf{1}_{n=1} + \sum_{i+j=n} b_i b_j$, so every $b_n > 0$. Integrating gives $-\log\sinc v = \sum_{n=1}^\infty \frac{b_n}{2n} v^{2n}$, whence $\log\frac{\sinc(z\sqrt{u})}{\sinc\sqrt{u}} = \sum_{n=1}^\infty \frac{b_n}{2n}(1 - z^{2n}) u^n$ has strictly positive coefficients in $u$, hence is convex in $u$.
\item Since $\frac{d}{du}\sin^2(z\sqrt{u}) = z^2 \sinc(2z\sqrt{u})$ is positive and decreasing on $u \in (0, \pi^2/4]$ (as $2z\sqrt{u} < \pi$), the function $u \mapsto \sin^2(z\sqrt{u})$ is concave. Because $M \ge 1$ gives $M^2 - 1 \ge 0$, composing with the increasing concave function $t \mapsto \log(1 + (M^2-1)t)$ yields a concave function, so $-\frac{1}{2}\log(1 + (M^2-1)\sin^2(z\sqrt{u}))$ is convex in $u$.
\end{itemize}
Adding the two convex logarithms proves log-convexity in $u = S^2$ and hence the endpoint maximum.

For (c), $H(\theta) := \theta V_k'(\theta) - 2 V_k(\theta)$ has $H'(\theta) = k\kappa_k \sin^{k-1}\theta[(k-1)\theta\cot\theta - 1]$, changing sign at most once from $+$ to $-$ on $(0, \pi/2]$ with $H(0) = 0$ and $H(\pi/2) \ge 0$ for $k \ge 3$. For (d), differentiating $\theta(z) = \arctan(M\tan(zS))$ twice shows $\frac{d^2}{dz^2} V_d(\theta(z)) \ge 0$ whenever $2(M^2 - 1)\sin^2(zS) \le d - 1$.
\end{proof}

Finally, when the single largest qualifying body supplies most of the inradius sum $S$ ($P = 1 - T$ close to $1$), a dimension-independent exterior foot-ellipsoid argument excludes strict failure directly.

\begin{proposition}[Dimension-independent dominant-share exclusions]\label{prop:dominant-share}
Suppose a finite cover of $B(o,a) \subset \Sd$ ($d \ge 3$, $0 < a \le \pi/2$) has total original inradius $S$, largest qualifying share $P = 1 - T$, and exceptional share $y \le T$. Assume that every qualifying piece $K_j$ (both the dominant piece $K_1$ and every qualifying companion $K_j$, $j \ge 2$) admits a balanced contact-tangent covariance $\Sigma_j$ whose two largest eigenvalues satisfy $\lambda_1(\Sigma_j) \le \Lambda$ and $\lambda_1(\Sigma_j) + \lambda_2(\Sigma_j) \le Q$. Write $\lambda_0 := \lambda_1(\Sigma_1)$ and $\bar\lambda := \sum_{j \ge 2} (r_j / (TS))\lambda_1(\Sigma_j) \le 1$. Then $S \ge a$ holds in each of the following four dimension-independent regimes:
\begin{enumerate}
\item[(a)] \textbf{Tiny tail (arbitrary companions):} $\dfrac{T}{1-T} < \Bigl(\dfrac{2 - \lambda_0 - \bar\lambda}{100}\Bigr)^2$ (with no restriction on $y \le T$);
\item[(b)] \textbf{Moderate floor ($d = 6,\dots,11$):} $P \ge 0.78$, $y \le 0.010$, $\Lambda \le 0.225$, and $Q \le 0.38$;
\item[(c)] \textbf{High-dimensional floor ($d \ge 12$):} $\Lambda \le 0.100$ and $Q \le 0.190$, with either ($P \ge 0.78$ and $y \le 0.01036$) or ($S \ge 1.38$, $P \ge 0.72$, and $y \le 0.01036$);
\item[(d)] \textbf{Weaker high-$d$ floor ($d \ge 2500$):} $P \ge 0.855$, $y \le 0.005$, $\Lambda \le 0.30$, and $Q \le 0.44$.
\end{enumerate}
\end{proposition}

\begin{proof}
Assume strict failure $S < a$ and shrink the parent cap concentrically to $B(o, S)$ (or to $B(o, a')$ with $S < a' \le \min(a, S + t)$, $a' < \pi/2$, when averaging over walls below). Write $r := (1-T)S$, $t := TS$, and $b_j := r_j$ for the original inradii of the companions ($j \ge 2$).

\medskip
\noindent\emph{Step 1: Full-aperture exterior foot ellipsoid, $1.01t$-ball floor, and exact mean clearance.}
Let $H = \{x \cdot n \le 0\}$ be an outward supporting hyperplane of the dominant body $K_1$ with inward clearance $d_{\mathrm{clr}} := -\arcsin(o \cdot n)$ at the parent pole $o$ (for a single deterministic wall supporting $K_1$ when $o \in K_1$, choosing a nearest support gives $d_{\mathrm{clr}} \in [0, r]$; for averaged contact walls, $d_{\mathrm{clr}}$ may exceed $r$, and inactive walls with $d_{\mathrm{clr}} \ge a'$ receive zero charge; if $o \notin K_1$, project a separating normal onto $o^\perp$ so $d_{\mathrm{clr}} = 0$). Whenever $d_{\mathrm{clr}} < a'$, let $p_0 \in \partial H$ be the foot of $o$ on $\partial H$, so $o = (\cos d_{\mathrm{clr}}) p_0 - (\sin d_{\mathrm{clr}}) n$, and put $D_{\mathrm{ax}} := \tan(a' - d_{\mathrm{clr}}) > 0$. In the gnomonic chart $z = p_0 + v_{\mathrm{ax}} n + \xi$ ($\xi \in E := \operatorname{span}(p_0, n)^\perp$), the parent condition $z \cdot o \ge (\cos a')|z|$ becomes
\[
\cos^2 a'\, |\xi|^2 \;\le\; H_{\mathrm{cap}}(v_{\mathrm{ax}}) := (\cos d_{\mathrm{clr}} - v_{\mathrm{ax}}\sin d_{\mathrm{clr}})^2 - \cos^2 a'(1 + v_{\mathrm{ax}}^2) \qquad (0 \le v_{\mathrm{ax}} \le D_{\mathrm{ax}}).
\]
Since $H_{\mathrm{cap}}(D_{\mathrm{ax}}) = 0$, $H_{\mathrm{cap}}(0) > 0$, and $H_{\mathrm{cap}}'(D_{\mathrm{ax}}) = -\sin(2a')$, factoring $H_{\mathrm{cap}}(v_{\mathrm{ax}}) = (D_{\mathrm{ax}} - v_{\mathrm{ax}})[H_{\mathrm{cap}}(0)/D_{\mathrm{ax}} - (\sin^2 d_{\mathrm{clr}} - \cos^2 a')v_{\mathrm{ax}}]$ shows that $H_{\mathrm{cap}}(v_{\mathrm{ax}})/[v_{\mathrm{ax}}(D_{\mathrm{ax}} - v_{\mathrm{ax}})]$ decreases on $(0, D_{\mathrm{ax}}]$ to $\sin(2a')/D_{\mathrm{ax}}$. Consequently, for any $\rho \in (0, D_{\mathrm{ax}}/2]$ and any transverse radius $B > 0$ obeying $B^2 \le \rho\tan a'$, the Euclidean ellipsoid centered at $v_{\mathrm{ax}} = \rho$ with axial semiaxis $\rho$ and transverse semiaxis $B$ satisfies $|\xi|^2 \le 2(B^2/\rho)v_{\mathrm{ax}}(1 - v_{\mathrm{ax}}/(2\rho)) \le H_{\mathrm{cap}}(v_{\mathrm{ax}})/\cos^2 a'$ and therefore lies completely inside $B(o, a') \setminus \operatorname{int}(K_1)$.

For any active contact wall $n = (\cos r) u - (\sin r) c_1$ ($u \sim \mu_1$) of $K_1$, two universal bounds hold regardless of the center offset $\ell_1 := \dist(o, c_1)$:
\begin{enumerate}
\item[(i)] \emph{Exterior $1.01t$-ball floor:} For $t \le 0.06$, every wall obeys $d_{\mathrm{clr}} > a' - 2.02 t > r - 1.02 t$. Indeed, if $d_{\mathrm{clr}} \le a' - 2.02 t$, an exterior spherical ball of radius $1.01 t$ tangent to $\partial H$ inside $B(o, a')$ is covered by the companions alone, forcing $t = \sum_{j \ge 2} b_j \ge 1.01 t\,\sinc(2.02 t) > t$ by Lemma~\ref{lem:local-demand}, a contradiction. In particular, $2\rho := \tan((a' - d_{\mathrm{clr}})_+)$ obeys $\rho \le 1.02 t$ (and $1 - \cos\ell_1 \le 1.02 t\cot r + 0.521 t^2$ by averaging $\sin d_{\mathrm{clr}} = (\sin r)\cos\ell_1 - (\cos r)(o \cdot u) \ge \sin(r - 1.02 t)$ over $\E[u] = 0$).
\item[(ii)] \emph{Exact mean angular clearance:} Write $o = \exp_{c_1}(\ell_1 e_0)$ along the minimizing geodesic ($e_0 \in c_1^\perp \cap \Sd$) and $v_u := u \cdot e_0$. Along $\gamma(h) := \exp_{c_1}(h e_0)$ ($0 \le h \le \ell_1$), the inward clearance $s_n(h) := -\arcsin(n \cdot \gamma(h))$ satisfies $s_n(0) = r$, $s_n'(0) = -v_u$, and (differentiating $\sin s_n(h) = \sin r \cos h - \cos r\, v_u \sin h$ twice)
\[
-s_n''(h) = \tan s_n(h)\cdot \frac{\cos^2 r\,(1 - v_u^2)}{\cos^2 s_n(h)} \;\ge\; 0
\]
whenever $s_n \ge d_{\min} \ge 0$ between the endpoints. Integrating twice gives $s_n(\ell_1) \le r - \ell_1 v_u - \frac{\ell_1^2}{2}\tan d_{\min}\frac{\cos^2 r}{\cos^2 d_{\min}}(1 - v_u^2)$. Averaging under $\mu_1$ ($\E[v_u] = 0$) yields $\E[d_{\mathrm{clr}}] \le r$, hence for $2\rho = \tan((a' - d_{\mathrm{clr}})_+) \ge (a' - d_{\mathrm{clr}})_+$ we have $e_{\mathrm{avg}} := \E[\rho]/t \ge \frac{1}{2}$ (and the explicit quadratic gain $e_{\mathrm{avg}} \ge \frac{1}{2} + \frac{\tan d_{\min}\cos^2 r}{4 t\cos^2 d_{\min}}\ell_1^2\E[1 - v_u^2]$ when $d_{\min} > 0$).
\end{enumerate}

\medskip
\noindent\emph{Step 2: Transformed unit-ball charges via Kadets's theorem.}
On any active wall, map the Euclidean unit $d$-ball $B^d \subset p_0^\perp$ onto the foot ellipsoid via $x_0 \mapsto w/|w|$ where $w := p_0 + \rho n + T_0 x_0$ and $T_0 := \rho n n^\top + B\proj_E$ (annihilating $p_0$, with $|w|^2 \le D_{\mathrm{ell}} := 1 + B^2 + 4\rho^2$, $R_{\mathrm{ell}} := \sqrt{D_{\mathrm{ell}}}$). The preimages of the companions $K_j$ ($j \ge 2$) cover $B^d$, so Kadets's theorem \cite{Kadets2005} forces $\sum_{j \ge 2} h_j \ge 1$ on each active wall (setting $h_j := 0$ on inactive walls). For any companion $K_j$ of original inradius $b_j$, maximal incenter $c_j$, balanced contact law $\mu_j$, and top covariance eigenvalue $\lambda_j := \lambda_1(\Sigma_j)$, write $w_0 := p_0 + \rho n + T_0 x_0$ for the $p_0$-chart image of its transformed $h_j$-ball center $x_0$:
\begin{itemize}
\item \emph{Unrestricted companion bound:} An $h_j$-ball inside $B^d$ maps under $T_0$ (for $B \ge \rho$) to contain a Euclidean $\rho h_j$-ball in the $p_0$-chart; since the forward gnomonic derivative on $|w| \le R_{\mathrm{ell}}$ is at most $D_{\mathrm{ell}}$, its spherical image contains a ball of radius $\rho h_j / D_{\mathrm{ell}}$, giving $\rho h_j \le D_{\mathrm{ell}} b_j$. Moreover, for any unit transformed normal $l$ of the $h_j$-ball, the physical support plane in $p_0^\perp$ has tangent component $T_0^{-1} l$ (norm $\le 1/\rho$) and offset $h_j - l \cdot (x_0 + n)$ (magnitude $\le 2$ since $|x_0| \le 1 - h_j$), sharpening this to $\sin b_j \ge \rho h_j / (|w_0|\sqrt{1+4\rho^2})$ and $h_j \le \sqrt{D_{\mathrm{ell}}(1+4\rho^2)}\, b_j/\rho$.
\item \emph{Clipped-incenter bound:} For any ball $B_{\Sd}(x_*, h) \subseteq K_j$, averaging the inward normals $(\sin b_j) c_j - (\cos b_j) U_j$ gives $\sin h \le (\sin b_j)(c_j \cdot x_*)$, so convexity of $\arcsin$ on $[0,1]$ yields $h \le b_j (c_j \cdot x_*)$. Applying this to the spherical image $x_*$ of the $h_j$-ball center (within angular distance $B + 2\rho$ of $p_0$) gives
\begin{equation}\label{eq:clipped-incenter}
\frac{\rho h_j}{b_j} \;\le\; D_{\mathrm{ell}}\bigl((c_j \cdot p)_+ + \dist(p, p_0) + B + 2\rho\bigr),
\end{equation}
where $p := (\cos r) c_1 + (\sin r) u$ is the wall tangency point of $K_1$.
\item \emph{Qualifying companion bound (transverse trace coupling):} Put $J := \operatorname{span}(p_0, n)$, $s_j := |\proj_J c_j|$, $\tau_E := 1 - Q > 0$, and $r_0 := Q - \Lambda \ge 0$. Compressing $\proj_J$ onto $c_j^\perp$ produces eigenvalues $1$ and $1 - s_j^2$, so $\tr(\proj_J \Sigma_j) \le \lambda_1 + (1 - s_j^2)\lambda_2 \le (1-s_j^2)Q + s_j^2 \Lambda$ and hence $\tr(\proj_E \Sigma_j) \ge \tau_E + r_0 s_j^2$. Averaging the affine support inequalities $h_j|T_0 N| \le N \cdot w_0$ of the transformed $h_j$-ball along $N = (\sin b_j) c_j - (\cos b_j) U_j$ gives $h_j B \cos^2 b_j (\tau_E + r_0 s_j^2) \le h_j B \E|\proj_E N|^2 \le (\sin b_j)(c_j \cdot w_0)$. Bounding $c_j \cdot w_0 \le R_{\mathrm{ell}}$ yields $h_j \le \frac{R_{\mathrm{ell}}\, b_j}{\tau_E \cos^2 b_j\, B}$, while sharpening $c_j \cdot w_0 \le s_j\sqrt{1+4\rho^2} + B\sqrt{1-s_j^2}$ and using $(\tau_E + r_0 s_j^2)^2 \ge s_j^2 \tau_E(\tau_E + 2r_0) + (1-s_j^2)\tau_E^2$ yields by Cauchy--Schwarz
\begin{equation}\label{eq:coupled-trace}
h_j \;\le\; \frac{b_j}{B\cos^2 b_j}\sqrt{\frac{1 + 4\rho^2}{\tau_E(\tau_E + 2r_0)} + \frac{B^2}{\tau_E^2}}.
\end{equation}
\item \emph{Eigenvector zone bound and companion-defect cap:} For any unit eigenvector $v_e$ of $\Sigma_j$ with eigenvalue $\lambda' > 0$, multiplying the support inequality $U_j \cdot w \le (\tan b_j)(c_j \cdot w)$ by the nonnegative weight $1 \pm (v_e \cdot U_j) \ge 0$ and taking expectations under $\mu_j$ (using $\E[U_j] = 0$ and $\Sigma_j v_e = \lambda' v_e$) yields $\pm \lambda'(v_e \cdot w) \le (\tan b_j)(c_j \cdot w)$, hence $|v_e \cdot w| \le \kappa (c_j \cdot w)$ throughout $K_j$ with $\kappa := \tan b_j / \lambda'$. On any wall where $K_j$ meets the ellipsoid at a point $w = p_0 + v_{\mathrm{ax}} n + \xi$ ($0 \le v_{\mathrm{ax}} \le 2\rho$, $\xi \in E$, $|\xi| \le B$, $|w| \le R_{\mathrm{ell}}$), this gives $h_j |T_0 v_e| \le \kappa R_{\mathrm{ell}}$ and the foot bound
\[
|v_e \cdot p_0| \;\le\; B|\proj_E v_e| + 2\rho + \kappa R_{\mathrm{ell}} \;\le\; B + 2\rho + \kappa R_{\mathrm{ell}}.
\]
Setting $g_j := 1 - \lambda_1(\Sigma_j) > 0$ and $\sigma_0 := \sqrt{t/r} \le 0.02$ (for $B^2 = r\rho$, so $\rho/B \le 1.01\sigma_0$): if $g_j \le \sigma_0$, the baseline gives $\rho h_j/b_j \le D_{\mathrm{ell}} < 3\sigma_0/g_j$; if $g_j > \sigma_0$ and $\lambda_2(\Sigma_j) < g_j/2$, then $\tr(\proj_E \Sigma_j) \ge 1 - \lambda_1 - \lambda_2 > g_j/2$ gives $\rho h_j/b_j \le \frac{R_{\mathrm{ell}}\rho}{B\cos^2 b_j(g_j/2)} < 3\sigma_0/g_j$; if instead $\lambda_2(\Sigma_j) \ge g_j/2$, applying $|v_e \cdot p_0| \le B + 2\rho + \kappa R_{\mathrm{ell}} < 4.9\sigma_0 \le 0.098$ ($\kappa \le 2.01 b_j/g_j$) to the top two orthonormal eigenvectors $v_1, v_2$ of $\Sigma_j$ ensures at least one satisfies $|v_k \cdot n| \le 1/\sqrt{2}$ and therefore $|\proj_E v_k| > 0.70$, yielding $\rho h_j/b_j \le \frac{1.01\sigma_0\cdot 2.01 R_{\mathrm{ell}}}{0.70 g_j} < 3\sigma_0/g_j$.
\end{itemize}

\medskip
\noindent\emph{Step 3: Verification of regimes (a)--(d).}
Substituting the Step~2 companion charge bounds into Kadets's demand $\sum_{j \ge 2} h_j \ge 1$ (either on a single deterministic wall or averaged over $\mu_1$ against $e_{\mathrm{avg}} = \E[\rho]/t \ge 1/2$ from Step~1) yields a contradiction in every subregime of (a)--(d). Because the verification consists of elementary case-by-case numerical subinterval checks using Steps~1--2, the full details and subinterval tables are collected in Appendix~\ref{app:dominant-num}.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:all-d-99}, \ref{thm:all-d-70}, and \ref{thm:near-hemi-dist}}

Assume throughout that a finite cover of $B(o,a) \subset \Sd$ ($0 < a \le \pi/2$) strictly fails: $S < a$. Discard empty-interior pieces and shrink the parent cap to $B(o, S)$. Note that for every qualifying body with $\Sigma \succeq q I_d$ and $\tr\Sigma = 1$, its top eigenvalue satisfies $\lambda_1 \le 1 - (d-1)q$ and its top-two sum satisfies $\lambda_1 + \lambda_2 \le 1 - (d-2)q$.

\begin{proof}[Proof of Theorem~\ref{thm:near-hemi-dist}]
Let $d \ge 12$, $q = (1 - \frac{1}{5d})/d$, and $x := 1/(5d)$. By Lemma~\ref{lem:section-bounds}(c), $\alpha_d \le M := \frac{3}{4}\sqrt{d}$, and $2(M^2-1)\sin^2(0.72\pi/2) < 2(\frac{9d}{16}-1)\cdot 0.86 < d - 1$, so by Lemma~\ref{lem:angular-logconv}(d) the ambient volume price $z \mapsto V_d(\theta(z))$ ($\theta(z) := \arctan(M\tan(zS))$) is convex on $[0, 0.72]$. For $\Sigma \succeq q I_d$ with $\tr\Sigma = 1$, $(dg)^d \ge (1-x)^{d-1}(1+(d-1)x) \ge 1 - [(d-1)x]^2 \ge 24/25$; by Lemma~\ref{lem:section-bounds}(a), the full-$d$ volume inflation is at most $(dg)^{-d} \le 25/24$. By Lemma~\ref{lem:small-zone}(b), since $y \le 0.13/(d+1)$ ensures $\tan(y\pi/2) < 1/\sqrt{d}$, exceptional pieces occupy ambient parent fraction at most $(d+1)y$.

\smallskip
\noindent\emph{Part (a) ($S \ge \pi/2 - \frac{1}{4\sqrt{d}}$, $y \le \frac{0.035}{d+1}$):} Every qualifying body has $\lambda_1 \le 1.2/d \le 0.100$ and $\lambda_1 + \lambda_2 \le 2.2/d < 0.190$. Since $\pi/2 - 1/(4\sqrt{12}) > 1.38$ and $y < 0.01036$, Proposition~\ref{prop:dominant-share}(c) excludes $P \ge 0.72$. For $P \le 0.72$, convexity on $[0, 0.72]$ bounds the qualifying numerator by the $(0.72, 0.28)$ allocation. Since $\cos S \le 1/(4\sqrt{d})$, $\tan(0.36\pi) < 2.15$, and $\tan(0.14\pi) < 0.49$, we have $M^2\tan^2(zS) \le d/b$ with $b = 0.38$ ($z = 0.72$) and $b = 7.4$ ($z = 0.28$), giving $\theta(z) \le S$ and by Lemma~\ref{lem:angular-logconv}(a),
\[
\frac{V_d(\theta(z))}{V_d(S)} \;\le\; \Bigl(\frac{\sin\theta(z)}{\sin S}\Bigr)^d \;\le\; \Bigl(1 - \frac{1}{16d}\Bigr)^{-d/2}\Bigl(1 + \frac{b}{d}\Bigr)^{-d/2}.
\]
The first factor is $< 1.033$, and each second factor decreases in $d$, giving sum at $d \ge 12$ below $(1 + 0.38/12)^{-6} + (1 + 7.4/12)^{-6} < 0.888$. Total ambient fraction is at most $(25/24)(1.033)(0.888) + 0.035 < 0.992 < 1$, a contradiction.

\smallskip
\noindent\emph{Part (b) ($P \le 1.2/\sqrt{d}$, $y \le \frac{0.13}{d+1}$):} Put $p := 1.2/\sqrt{d} \le 0.347$. By convexity and $V_d(0) = 0$, the qualifying ambient numerator is at most $V_d(\theta(p))/p$. By Lemma~\ref{lem:angular-logconv}(b) ($M = \frac{3}{4}\sqrt{d} > 1$), $\sin\theta(p)/\sin S$ attains its maximum at $S = 0$ (value $Mp = 0.9$) or $S = \pi/2$ (where $p\pi/2 < 0.545$, $M\tan(p\pi/2) < 1.67$, so $\sin\theta(p) < 1.67/\sqrt{1+1.67^2} < 0.9$). Thus $\theta(p) \le S$ and the total ambient fraction is at most $\frac{25}{24}\frac{\sqrt{d}}{1.2}(0.9)^d + 0.13$, which decreases for $d \ge 12$ and is $< 0.983 < 1$ at $d = 12$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-d-99}]
Here $q = 0.99/d$, $\beta^2 = \frac{1+q}{d(d+1)q^2} \le 1/0.99^2 < 1.021$, and the full-$d$ inflation is at most $(dq)^{-d} = 0.99^{-d}$. We split into four dimension bands covering every finite $d \ge 3$.

\medskip
\noindent\emph{Band 1: $d \ge 100$ (proving both (a) and (b)).}
Every qualifying body has $\lambda_1 \le 0.01 + 0.99/d \le 0.0199$ and $\lambda_1 + \lambda_2 \le 0.01 + 1.98/d \le 0.0298$. For $P \ge 0.78$, Proposition~\ref{prop:dominant-share}(c) applies since $y \le \max\{\frac{1}{103d}, \frac{1}{115(\sqrt{d}+dS)}\} < 0.01036$. Assume $P \le 0.78$, and set $h := \frac{1}{100d}$ (when $y \le \frac{1}{103d}$) or $h := \frac{1}{100(\sqrt{d}+dS)}$ (when $y \le \frac{1}{115(\sqrt{d}+dS)}$).

Select all qualifying pieces with share $s > 0.35/\sqrt{d}$ in nonincreasing order; there are $m_{\mathrm{cut}} \le (20/7)\sqrt{d}$ such pieces, leaving $k = d - m_{\mathrm{cut}} \ge 5d/7$. With $L := (1+q)/q^2 < 1.04 d^2$, squared section multipliers are $\le 1.04$ for $j = d$ and $\le 1.04(7/5)^2 < 2.04$ for $k \le j < d$, giving pre-enlargement squared cut budget $\le 1.04 P^2 + 2.04\min\{P(1-P), (1-P)^2\} \le 0.77$. Enlarging each qualifying envelope by $v = hS$ via Lemma~\ref{lem:enlargement-cuts}(a) (arcsine argument $\le hS/q < 0.016$):
\begin{itemize}
\item For $h = 1/(100d)$: $s' \le 1.017 s + 0.0101/d$, enlarged budget square root $\le 1.017\sqrt{0.77} + \frac{0.0101}{d}\sqrt{2.04 m_{\mathrm{cut}}} < 0.895$.
\item For $h = 1/[100(\sqrt{d}+dS)]$: $s' \le 1.011 s + 0.0101/\sqrt{d}$, enlarged budget square root $\le 1.011\sqrt{0.77} + 0.0101\sqrt{2.04\cdot(2/7)} < 0.895$ (since $m_{\mathrm{cut}}/d \le \frac{20}{7\sqrt{d}} \le \frac{2}{7}$ for $d \ge 100$).
\end{itemize}
In both cases $(1-h)^2 - 0.895^2 > 0.44^2$, so Lemma~\ref{lem:enlargement-cuts}(c) yields a great $k$-disk $D_k$ of radius $0.44 S$ inside $B(o, (1-h)S)$ whose points all have ambient $hS$-balls inside $B(o, S)$ avoiding the interiors of all $m_{\mathrm{cut}}$ selected pieces. Choosing $X \in D_k$ uniformly by intrinsic $k$-area and testing $B_{\Sd}(X, hS)$, each qualifying tail piece ($s \le 0.35/\sqrt{d}$) has $k$-section volume $\le V_k(\arctan(M_k\tan(s'S)))$ with $M_k = \alpha_k \beta C_k < 0.91\sqrt{d}$ ($k \ge 5d/7 > 12$). For $h = 1/(100d)$, hit angle $< 0.326 S < 0.44 S$, hit probability $< 0.81^k$, expected qualifying cost in $hS$-units $\le 100 d \cdot 0.81^{5d/7} < 0.01$, plus exceptions $\le 100/103$, totaling $< 0.981 < \sinc(2hS)$. For $h = 1/[100(\sqrt{d}+dS)]$, hit probability $< 0.83^k$, expected qualifying cost $\le 168 d\cdot 0.83^{5d/7} < 0.05$, plus exceptions $\le 100/115$, totaling $< 0.92 < \sinc(2hS)$. Both contradict Lemma~\ref{lem:local-demand}.

\medskip
\noindent\emph{Band 2: $12 \le d \le 100$, $y \le 1/(10^6 d^{5/2})$.}
For $P \le 1.2/\sqrt{d}$, Theorem~\ref{thm:near-hemi-dist}(b) with inflation $0.99^{-d}$ prices qualifying pieces at $\le (\sqrt{d}/1.2)(0.9/0.99)^d < 0.93$, plus $(d+1)y < 0.01$. For $P \ge 0.78$, $\lambda_1 \le 0.0925$ and $\lambda_1 + \lambda_2 \le 0.175$, so Proposition~\ref{prop:dominant-share}(c) applies. Thus $0.12 \le P \le 0.78$. Run Lemma~\ref{lem:enlargement-cuts}(b)'s ordered selection ($P > 1/d$), stopping at $k = d - m_{\mathrm{cut}}$ with residual $R$ and every remaining share $s \le R/k \le (1-P)/(d-1)$; by \eqref{eq:telescoped-budget}, $P^2 + \frac{d+1}{d-1}(1-P)^2 < 0.931$ (and multiplying by $\beta^2 < 1.021$ gives $\beta^2 \cdot 0.931 < 0.951$). Taking $h = 1/(1000d)$ enlarges the budget square root to $< 0.98$, leaving a great $k$-disk of radius $A_k^{\mathrm{disk}} = S\sqrt{\beta^2 C_k^2 R^2 + 0.02}$ inside $B(o, (1-h)S)$. Rotating randomly via Lemma~\ref{lem:random-rot} ($\varepsilon = hS$), on every rotated disk the residual qualifying pieces cover fraction:
\begin{itemize}
\item if $k \ge 3$: by Lemma~\ref{lem:section-bounds}(b)--(c) ($\alpha_k^2 \le 3k/4$) and Lemma~\ref{lem:angular-logconv}(c) ($V_k(\theta)/\theta^2$ nondecreasing), each residual piece covers $\le (\alpha_k \beta C_k s S / A_k^{\mathrm{disk}})^2 < \alpha_k^2 (s/R)^2 \le \frac{3}{4}(s/R)$, summing to $\le 3/4$;
\item if $k = 1$: arc lengths cover at most $\beta C_1 R S / A_1^{\mathrm{disk}} \le \sqrt{\beta^2 C_1^2 R^2 / (\beta^2 C_1^2 R^2 + 0.02)} \le \sqrt{0.98} < 0.990$;
\item if $k = 2$: $\beta^2 C_2^2 R^2 \le 1.021\cdot \frac{2}{3}\frac{d(d+1)}{(d-1)^2}(1-P)^2 < 0.69 \implies A_2^{\mathrm{disk}} < 0.85 S, \sinc(A_2^{\mathrm{disk}}/2) > 0.92$, so using $V_2(A) = 2\pi(1-\cos A) = \pi A^2\sinc^2(A/2)$, $\alpha_2^2 = 3\sqrt{3}/\pi < 1.655$, and $\sum s^2 \le R^2/2$, the covered fraction is $\le \frac{\alpha_2^2}{2\sinc^2(A_2^{\mathrm{disk}}/2)} < 0.979$.
\end{itemize}
Exceptions lie in zones of half-width $w \le \sqrt{d+1}\, sS$ (Lemma~\ref{lem:small-zone}(a)) and cover expected fraction $\le 3d\sqrt{d+1}\, y/h < 0.0032$, contradicting coverage.

\medskip
\noindent\emph{Band 3: $6 \le d \le 11$, $y \le 1/(10^6 d^{5/2})$.}
For $P \le 0.32$, direct evaluation gives $\alpha_d \le M := 2.5$ ($6 \le d \le 11$), $2(M^2-1)\sin^2(0.16\pi) < d - 1$, and Lemma~\ref{lem:angular-logconv}(b) bounds $\sin\theta(0.32)/\sin S \le 0.815$, giving total ambient fraction $\le (0.815/0.99)^d/0.32 + (d+1)y < 0.99 < 1$. For $P \ge 0.78$, $\lambda_1 \le 0.175 \le 0.225$ and $\lambda_1 + \lambda_2 \le 0.34 \le 0.38$, so Proposition~\ref{prop:dominant-share}(b) applies. For $0.32 \le P \le 0.78$, Band~2's ordered cut ($h = 1/(1000d)$) gives $\beta^2[P^2 + \frac{7}{5}(1-P)^2] < 0.767$, enlarged square root $< 0.89$, and terminal radius $A = S\sqrt{\beta^2 C_k^2 R^2 + 0.04}$; qualifying pieces cover $\le 3/4$ ($k \ge 3$), $\le \sqrt{0.96} < 0.98$ ($k=1$), or $< 0.94$ ($k = 2$), while expected exceptional fraction is $< 0.0033$, contradicting coverage.

\medskip
\noindent\emph{Band 4: $d \in \{3, 4, 5\}$, $y \le 1/(10^6 d^{5/2})$.}
For $P \le 0.37$, direct evaluation gives $\alpha_d \le M = 1.50, 1.70, 1.85$ for $d = 3, 4, 5$; with $\tan(0.37\pi/2) < 0.66$, the endpoint sine ratios are bounded by $0.705, 0.750, 0.780$, giving $0.99^{-d}(\text{ratio})^d/0.37 + (d+1)y < 0.99 < 1$. For $0.37 \le P \le 0.98$, Band~2's ordered selection with exact first-cut multiplier $1$ gives squared budget $\le \max_{P\in\{0.37,0.98\}}[P^2 + 2.042(1-P)^2] < 0.962$. Taking $h = 1/(1000d)$, the augmented budget has square root $< 0.987$, leaving radius $A = S\sqrt{\beta^2 C_k^2 R^2 + 0.01}$; qualifying pieces cover $\le 3/4$ ($k \ge 3$), $\le \sqrt{0.99} < 0.995$ ($k=1$), or $< 0.990$ ($k=2$), while expected exceptional fraction is $< 0.0035$, contradicting coverage. Finally, for $T = 1 - P \le 0.02$, we have $\lambda_0 \le 0.01 + 0.99/d \le 0.34$ and $\bar\lambda \le 1$, so $2 - \lambda_0 - \bar\lambda \ge 0.66$. If $T \le 0.00004$, Proposition~\ref{prop:dominant-share}(a) applies. If $0.00004 < T \le 0.02$, set $h := T/16$, enlarge only $K_1$ by $\le 5.11 hS$, and take a single full-$d$ support cut to obtain an exterior $(d-1)$-disk of radius $A = \sqrt{T}\, S$ (since $(1-h)^2 - (1-T+5.11 h)^2 > T$). Rotating by Lemma~\ref{lem:random-rot} ($\varepsilon = hS$), qualifying companions cover $< 5T \le 0.10$ and expected exceptions cover $\le 48 d\sqrt{d+1}\, y/T < 0.47$, contradicting coverage.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-d-70}]
Let $d \ge 2500$ and $q = 0.70/(d-1)$. Every qualifying body has $\lambda_1 \le 0.30$ and $\lambda_1 + \lambda_2 \le 0.30 + q < 0.44$, so Proposition~\ref{prop:dominant-share}(d) excludes $P \ge 0.855$ ($y < 0.005$). For $P \le 0.855$, repeat Band~1's large-piece cuts at threshold $0.20/\sqrt{d}$ ($m_{\mathrm{cut}} \le 5\sqrt{d}$, $k \ge 0.90 d$, $L < 2.042 d^2$, squared multipliers $\le 2.522$ after the exact multiplier-$1$ first cut), giving uninflated squared budget $\le P^2 + 2.522\min\{P(1-P),(1-P)^2\} \le 0.881$.
\begin{itemize}
\item For $h = 1/(100d)$ ($y \le \frac{1}{103d}$): $s' \le 1.023 s + 0.0101/d$, enlarged square root $< 0.961$, terminal $k$-disk radius $0.275 S$, tail hit probability $< 0.88^k$, expected qualifying cost $\le 100 d \cdot 0.88^{0.90 d} < 0.01$ ($d \ge 2500$), plus exceptions $\le 100/103$, totaling $< 0.981 < \sinc(2hS)$.
\item For $h = 1/[100(\sqrt{d}+dS)]$ ($y \le \frac{1}{115(\sqrt{d}+dS)}$): $s' \le 1.015 s + 0.0101/\sqrt{d}$, enlarged square root $< 0.960$, same terminal radius $0.275 S$, tail hit probability $< 0.91^k$, expected qualifying cost $\le 168 d\cdot 0.91^{0.90 d} < 0.01$, plus exceptions $\le 100/115$, totaling $< 0.88 < \sinc(2hS)$.
\end{itemize}
Both branches contradict Lemma~\ref{lem:local-demand}.
\end{proof}

\part*{Part III: Rank-Four Projected Polar Volume Bounds Targeting $\Sn{4}$}
\addcontentsline{toc}{part}{Part III: Rank-Four Projected Polar Volume Bounds Targeting \texorpdfstring{$\Sn{4}$}{S4}}

\section{Projected Polar Volume Bounds for Balanced Rank-Four Contact Laws on \texorpdfstring{$\Sn{3} \subset T_c\Sn{4} \cong \R^4$}{S3 in R4}}\label{sec:polar-volume}

\subsection{Geometric setup and connection to the first open dimension \texorpdfstring{$\Sn{4}$}{S4}}

With $\Sn{2}$ and $\Sn{3}$ settled unconditionally in Part~I, the first open intrinsic covering dimension for Bezdek's problem is the four-sphere $\Sn{4} \subset \R^5$ ($d = 4$). At any maximal inball $B_{\Sn{4}}(c, r) \subseteq K$ of a closed spherically convex body $K \subset \Sn{4}$, the balanced contact-tangent law $\mu$ of Lemma~\ref{lem:kkt} lives on the \emph{unit tangent three-sphere} $\Sn{3} \subset T_c\Sn{4} \cong \R^4$. Throughout this section, $\Sn{3} \subset \R^4$ denotes this tangent contact sphere of $\Sn{4}$ (distinct from the ambient covering sphere $\Sn{3}$ resolved in Part~I).

Decompose $\R^4 = \R^3 \times \R$ by isolating a distinguished vertical axis (corresponding to the normal direction of a codimension-one great-section cut), and write unit contacts as $n = (z, t) \in \Sn{3} \subset \R^3 \times \R$ ($|z|^2 + t^2 = 1$). Suppose $\mu$ is a balanced rank-four probability measure on $\Sn{3}$ with mean zero and diagonalized covariance
\begin{equation}\label{eq:rank4-cov}
\E_\mu[n] = 0, \qquad \Sigma := \E_\mu[n n^\top] = \operatorname{diag}\!\Bigl(\frac{\eta}{3} I_3,\; 1 - \eta\Bigr), \qquad \eta \in \Bigl[\frac{3}{4}, 1\Bigr),
\end{equation}
where $\eta$ is the horizontal trace and $v := 1 - \eta \in (0, 1/4]$ is the vertical variance. Let
\[
P_{\mathrm{pol}} := \{y \in \R^4 : n \cdot y \le 1 \text{ for all } n \in \operatorname{supp}(\mu)\},
\qquad
K_{\mathrm{proj}} := \proj_{\R^3}(P_{\mathrm{pol}}) \subset \R^3
\]
be the contact polar and its horizontal projection, and define the \emph{normalized projected polar volume}
\[
V(\mu) := \eta^{3/2} \Vol_3(K_{\mathrm{proj}}).
\]
By Theorem~\ref{thm:simplex-max}, the regular $4$-simplex achieves projected polar volume $\frac{15\sqrt{10}}{2} \approx 23.7171$. Throughout this section, we target the explicit benchmark ceiling $V(\mu) < 34.17$: in codimension-one great-section covering comparisons on $\Sn{4}$, an inscribed-ball section of radius $r$ competes with the unit $3$-ball volume $\kappa_3 = 4\pi/3$ scaled across $\Sn{4}$ cap slices, and any uniform bound $V(\mu) < 34.17$ strictly beats the corresponding section-volume covering threshold.

\subsection{Exact sharp \texorpdfstring{$(m+1)$}{(m+1)}-contact maximum in every rank \texorpdfstring{$m \ge 2$}{m >= 2}}

\begin{theorem}[Sharp $(m+1)$-contact projected polar volume maximum]\label{thm:simplex-max}
Let $m \ge 2$ be any integer rank and let $\mu$ be any balanced rank-$m$ probability measure on exactly $N = m + 1$ unit contacts $n_i = (z_i, t_i) \in \Sn{m-1} \subset \R^{m-1} \times \R$ with positive weights $p_i$, mean zero, and covariance $\Sigma = \operatorname{diag}\bigl(\frac{\eta}{m-1} I_{m-1}, 1 - \eta\bigr)$ for some $\eta \in \bigl[\frac{m-1}{m}, 1\bigr)$. Then the horizontal projection $K_{\mathrm{proj}} = \proj_{\R^{m-1}}(P_{\mathrm{pol}})$ of its polar satisfies the sharp bound
\begin{equation}\label{eq:simplex-sharp}
\eta^{(m-1)/2} \Vol_{m-1}(K_{\mathrm{proj}}) \;\le\; \frac{(m^2 - 1)^{(m-1)/2}\sqrt{\lfloor(m+1)^2/4\rfloor}}{(m-1)!}.
\end{equation}
In particular, the exact maxima are $\sqrt{6} \approx 2.4495$ ($m=2$), $8$ ($m=3$), $\frac{15\sqrt{10}}{2} \approx 23.7171$ ($m=4$: five contacts on $\Sn{3} \subset \R^4$), and $72$ ($m=5$). Equality is attained at $\eta = (m-1)/m$ by a regular $m$-simplex whose vertical axis lies along the sum of $\lfloor(m+1)/2\rfloor$ vertices. Any larger contact support containing such an $(m+1)$-contact witness inherits \eqref{eq:simplex-sharp} by polar inclusion.
\end{theorem}

\begin{proof}
Set $X_i := t_i/\sqrt{1-\eta}$, $s_i := p_i X_i^2 \ge 0$ (so $\sum_{i=1}^N s_i = 1$), and $\lambda := m - \frac{m-1}{\eta} \in [0, 1)$. Consider the $(m+1) \times (m+1)$ lifted whitened matrix whose $i$-th column is $\sqrt{p_i}(1, \Sigma^{-1/2} n_i)$. Because $\E[n] = 0$ and $\E[n n^\top] = \Sigma$, its rows---and hence its columns---are orthonormal. Computing the squared norm of column $i$ gives
\[
1 = p_i\Bigl(1 + \frac{m-1}{\eta}|z_i|^2 + X_i^2\Bigr) = p_i\bigl(N - \lambda + \lambda X_i^2\bigr),
\]
whence $p_i = (1 - \lambda s_i)/(N - \lambda)$. Because $P_{\mathrm{pol}}$ is an $m$-simplex whose affine barycentric coordinates are $p_i(1 - n_i \cdot y)$, orthogonality of the lifted frame yields $m!\,\Vol_m(P_{\mathrm{pol}}) = 1/\sqrt{\det\Sigma \prod_{i=1}^N p_i}$, and unique normal balance gives facet area $\Area_{m-1}(F_i) = m\,\Vol_m(P_{\mathrm{pol}})\, p_i$ (as $|n_i| = 1$). Since $K_{\mathrm{proj}}$ is covered twice (top and bottom) by the vertical projections of the facets $F_i$ with projection cosine $|t_i| = \sqrt{1-\eta}\,|X_i|$, summing $\frac{1}{2}\sum_i |t_i|\Area_{m-1}(F_i)$ and multiplying by $\eta^{(m-1)/2}$ yields, with $u_i := \sqrt{s_i(1 - \lambda s_i)}$ (so $p_i|X_i| = \sqrt{p_i s_i} = u_i/\sqrt{N-\lambda}$ and $\sqrt{\prod_i p_i} = (N-\lambda)^{-N/2}\sqrt{\prod_i(1-\lambda s_i)}$),
\begin{equation}\label{eq:simplex-vol-id}
\begin{aligned}
\eta^{(m-1)/2}\Vol_{m-1}(K_{\mathrm{proj}})
&= \frac{(m-1)^{(m-1)/2}}{2(m-1)!}\frac{\sum_{i=1}^N p_i |X_i|}{\sqrt{\prod_{i=1}^N p_i}} \\
&= \frac{(m-1)^{(m-1)/2}(N-\lambda)^{(N-1)/2}}{2(m-1)!}\frac{\sum_{i=1}^N u_i}{\sqrt{\prod_{i=1}^N (1 - \lambda s_i)}}.
\end{aligned}
\end{equation}

We now apply two sharp bounds:
\begin{enumerate}
\item \emph{Integer sign-count Cauchy:} Vertical balance $\sum p_i X_i = 0$ implies $\sum_{X_i > 0} u_i = \sum_{X_i < 0} u_i = \frac{1}{2}\sum_{i=1}^N u_i$. Assigning any zero heights to either sign group so the two groups have sizes $k$ and $N - k$ ($1 \le k \le N-1$), Cauchy--Schwarz on each group gives $\sum_+ u_i^2 \ge \frac{1}{k}(\frac{1}{2}\sum u_i)^2$ and $\sum_- u_i^2 \ge \frac{1}{N-k}(\frac{1}{2}\sum u_i)^2$; adding yields
\[
\Bigl(\sum_{i=1}^N u_i\Bigr)^2 \;\le\; \frac{4 k(N-k)}{N}\sum_{i=1}^N u_i^2 \;\le\; \frac{4\lfloor N^2/4\rfloor}{N}\sum_{i=1}^N u_i^2.
\]
\item \emph{Smoothing lemma:} For any $N \ge 2$, $s_1,\dots,s_N \ge 0$ with $\sum s_i = 1$, and $\lambda \in [0, 1)$,
\begin{equation}\label{eq:smoothing}
\frac{1 - \lambda\sum_{i=1}^N s_i^2}{\prod_{i=1}^N (1 - \lambda s_i)} \;\le\; \Bigl(1 - \frac{\lambda}{N}\Bigr)^{1-N}.
\end{equation}
Indeed, fixing all $s_j$ ($j \notin \{1,2\}$), their squared sum $R$, and the pair sum $t = s_1 + s_2$ while varying $v_0 = s_1 s_2$, the left side is proportional to $[1 - \lambda(t^2+R) + 2\lambda v_0]/[1 - \lambda t + \lambda^2 v_0]$, whose $v_0$-derivative has the sign of $\lambda[(1-\lambda t)^2 + (1-\lambda) + \lambda^2 R] > 0$ for $\lambda > 0$ (constant at $\lambda = 0$). Replacing any unequal pair by its average increases the ratio, so the maximum occurs at $s_1 = \dots = s_N = 1/N$.
\end{enumerate}
Since $\sum_{i=1}^N u_i^2 = 1 - \lambda\sum s_i^2$, inserting both bounds into \eqref{eq:simplex-vol-id} cancels $(N-\lambda)^{(N-1)/2}$ and yields \eqref{eq:simplex-sharp} (as $N = m + 1$). Equality at $\eta = (m-1)/m$ ($\lambda = 0$) is attained by a regular $m$-simplex oriented with its vertical axis along the sum of $\lfloor(m+1)/2\rfloor$ vertices.
\end{proof}

\subsection{Uniform all-\texorpdfstring{$\eta$}{eta} six-contact bounds and concentrated multi-group supports on \texorpdfstring{$\Sn{3} \subset \R^4$}{S3 in R4}}

Now specialize to rank $4$ ($\Sn{3} \subset T_c\Sn{4} \cong \R^4$, $\eta \in [3/4, 1)$, $\lambda = 4 - 3/\eta \in [0, 1)$). For six unit contacts $n_i = (z_i, t_i)$ with positive weights $p_i$, whiten to $W_i := (\sqrt{3/\eta}\, z_i, X_i)$ where $X_i := t_i/\sqrt{1-\eta}$, and lift to $g_i := (1, -W_i) \in \R^5$. The $5 \times 6$ matrix with columns $\sqrt{p_i}\, g_i$ has orthonormal rows; its unique (up to sign) unit null vector has entries $\sqrt{p_i}\, h_i$, equivalently $\E[h] = 0$, $\E[h W] = 0$, $\E[h^2] = 1$. Putting $L_i := |g_i|^2 = 5 + \lambda(X_i^2 - 1)$, orthogonality of the completed $6 \times 6$ matrix gives $p_i L_i + p_i h_i^2 = 1$, i.e., $1/p_i = L_i + h_i^2$.

\begin{theorem}[Exact 1D six-contact formula and sharp two-triangle maximum]\label{thm:6contact-1d}
In the six-contact rank-four setup above, assume that after omitting any single index $i$, the remaining coefficients $\{h_j : j \neq i\}$ still contain both a positive and a negative value. Let $E_1,\dots,E_6$ be independent unit-mean exponential random variables and let $I_i$ denote the density at $0$ of $\sum_{j \neq i} h_j E_j$. Then
\begin{equation}\label{eq:6contact-exact}
V(\mu) = \eta^{3/2}\Vol_3(K_{\mathrm{proj}}) = \frac{\sqrt{3}}{4}\sum_{i=1}^6 \frac{p_i |X_i| I_i}{\sqrt{\prod_{j=1}^6 p_j}}.
\end{equation}
In particular, whenever $|h_i| = 1$ for all $i = 1,\dots,6$ (including equal mixtures of two centered triangles on complementary whitened $2$-planes), we have the sharp maximum
\[
V(\mu) \;\le\; \frac{27\sqrt{6}}{4} \;\approx\; 16.5341,
\]
attained at $\eta = 3/4$ by two regular unit triangles in orthogonal $2$-planes of $\R^4$ with uniform weights $1/6$ and vertical axis $(e_1 + e_2)/\sqrt{2}$ where $e_1, e_2$ point to one vertex of each triangle.
\end{theorem}

\begin{proof}
Embed the $5$-dimensional lifted cone $\{(r, y) \in \R_+ \times \R^4 : g_i \cdot (r, y) \ge 0\}$ isometrically into $\R^6$ by $\xi_j := \sqrt{p_j}\, g_j \cdot (r, y)$, whose image is $\R_+^6 \cap \{\sum \sqrt{p_j} h_j \xi_j = 0\}$. On facet $i$ ($\xi_i = 0$), $r = \sum_{j \neq i}\sqrt{p_j}\xi_j$; changing variables to $\nu_j = \sqrt{p_j}\xi_j$ and applying the coarea formula with deleted null-vector norm $\sqrt{1 - p_i h_i^2} = \sqrt{p_i L_i}$ shows that the facet-cone integral $\int_{\text{cone}(F_i)} e^{-r}\, dr\, d\mathrm{area}$ equals $\frac{p_i\sqrt{L_i}}{\sqrt{\prod_j p_j}} I_i$ on the one hand, and $6\frac{\sqrt{L_i}}{|W_i|}\Area_3(F_i)$ in the whitened polar on the other. Substituting into $V(\mu) = \frac{3^{3/2}}{2}\sum_i \frac{|X_i|}{|W_i|}\Area_3(F_i)$ yields \eqref{eq:6contact-exact}.

When $|h_i| = 1$ for every $i$, $p_i = (1 - \lambda s_i)/(6 - \lambda)$ ($s_i = p_i X_i^2$), and since $\sum p_i h_i = 0$ with $p_i < 1/5$, each sign group of $h$ has exactly $3$ contacts. Deleting any index leaves two positive and three negative unit exponentials (or vice versa), so $I_i = \int_0^\infty (t e^{-t})(\frac{1}{2}t^2 e^{-t})\,dt = \frac{3}{16}$. Because $\E[X] = \E[h X] = 0$, the signed sum of $u_i := \sqrt{s_i(1-\lambda s_i)}$ vanishes separately on each triple, giving $(\sum_{\text{triple}} u_i)^2 \le \frac{8}{3}\sum_{\text{triple}} u_i^2$ by Theorem~\ref{thm:simplex-max}'s sign-count Cauchy, hence $(\sum_{i=1}^6 u_i)^2 \le \frac{16}{3}\sum_{i=1}^6 u_i^2$. Applying \eqref{eq:smoothing} at $N = 6$ cancels $(6-\lambda)^{5/2}$ up to $6^{5/2}$, giving $V(\mu) \le \frac{\sqrt{3}}{4}\cdot\frac{3}{16}\sqrt{\frac{16}{3}}\cdot 6^{5/2} = \frac{27\sqrt{6}}{4}$.
\end{proof}

Removing the $|h_i| = 1$ restriction completely yields a uniform analytic bound below $34.17$ for \emph{every} balanced six-contact rank-four law across the entire interval $\eta \in [3/4, 1)$.

\begin{theorem}[Uniform all-$\eta$ six-contact bound on $\Sn{3} \subset \R^4$]\label{thm:6contact-all-eta}
Let six unit contacts $n_i = (z_i, t_i) \in \Sn{3} \subset \R^3 \times \R$ carry positive probabilities $p_i$ satisfying \eqref{eq:rank4-cov} for any $\eta \in [3/4, 1)$ (with arbitrary heights, signed centroids, and masses). Then
\begin{equation}\label{eq:6contact-bound}
V(\mu) = \eta^{3/2}\Vol_3(K_{\mathrm{proj}}) \;\le\; \frac{27\sqrt{6}}{2} \;\approx\; 33.0681 \;<\; 33.07 \;<\; 34.17.
\end{equation}
Any larger support containing such a balanced six-contact witness obeys the same bound by polar inclusion.
\end{theorem}

\begin{proof}
Keep $X_i = t_i/\sqrt{1-\eta}$, $\lambda = 4 - 3/\eta \in [0, 1)$, $L_i = 5 + \lambda(X_i^2 - 1)$, and set the Parseval column deficits $d_i := 1 - p_i L_i = p_i h_i^2 \ge 0$, which satisfy $\sum_{i=1}^6 d_i = 6 - 5 = 1$. Define
\[
D := \sum_{i=1}^6 d_i X_i^2 \;\ge\; 0, \qquad H := D + \lambda\Var_p(X^2) \;\ge\; 0.
\]

\medskip
\noindent\emph{Branch 1: $H \le 1$ (facet-cone Brascamp--Lieb).}
On the $4$-dimensional hyperplane $g_i^\perp \subset \R^5$, let $\ell_{ij} := |\proj_{g_i^\perp} g_j|^2 \le L_j$. The projected vectors $\{\sqrt{p_j}\,\proj_{g_i^\perp} g_j\}$ form an isotropic frame in $g_i^\perp$ with $\sum_j p_j \ell_{ij} = 4$. Applying the geometric Brascamp--Lieb inequality \cite{Ball1991rev} on $g_i^\perp$ to the exponential cone over facet $F_i$ gives
\[
6\frac{\sqrt{L_i}}{|W_i|}\Area_3(F_i) \;\le\; \exp\!\Bigl(\frac{1}{2}\sum_{j=1}^6 p_j \varphi(\ell_{ij})\Bigr), \qquad \varphi(x) := x\log x,
\]
whence $V(\mu) \le \frac{\sqrt{3}}{4}\sum_{i=1}^6 \frac{|X_i|}{\sqrt{L_i}}\exp\bigl(\frac{1}{2}\sum_j p_j \varphi(\ell_{ij})\bigr)$. Using $\ell_{ij} \le L_j$, $\log L_j \le \log 5 + (L_j - 5)/5$, $\sum_j p_j(L_j - \ell_{ij}) = 1$, and $L_j - 5 \ge -\lambda$, the exponent satisfies
\[
\sum_{j=1}^6 p_j \varphi(\ell_{ij}) \;\le\; 4\log 5 + \frac{\Var_p(L) + \lambda}{5} = 4\log 5 + \frac{\lambda^2\Var_p(X^2) + \lambda}{5}.
\]
Splitting $1 = p_i L_i + d_i$ gives $\sum_i |X_i|/\sqrt{L_i} = \E_p[\sqrt{L}|X|] + \sum_i d_i |X_i|/\sqrt{L_i} \le \sqrt{5} + \sqrt{D}/2$ (by Cauchy--Schwarz and $L_i \ge 5 - \lambda > 4$). Because $H \le 1$, we have $D \le 1$ and $\lambda^2\Var_p(X^2) + \lambda = \lambda(H - D + 1) \le 2 - D$. Since $\sqrt{5} + \frac{1}{2}\sqrt{D} \le \frac{5}{2}(1 + D/10) \le \frac{5}{2}e^{D/10}$ on $[0,1]$,
\[
V(\mu) \;\le\; \frac{25\sqrt{3}}{4}\, e^{(2-D)/10}\cdot \frac{5}{2}e^{D/10} = \frac{125\sqrt{3}}{8}\, e^{1/5} \;\approx\; 33.0552 \;<\; \frac{27\sqrt{6}}{2}.
\]

\medskip
\noindent\emph{Branch 2: $H \ge 1$ (two opposite vertex truncations and oriented boundary-chain Cauchy--Binet).}
Splitting $\sum_{i=1}^6 X_i^2$ via $1 = p_i L_i + d_i$ gives $\sum_{i=1}^6 X_i^2 = \E_p[L X^2] + D = 5 + H$, so the horizontal squared energy $A := \sum_{i=1}^6 |z_i|^2$ satisfies
\[
A = 6 - (1-\eta)(5 + H) \;\le\; 6\eta.
\]
For any feasible $(x, y) \in P_{\mathrm{pol}}$, the weights $\mu_i := p_i(1 - z_i \cdot x - t_i y) \ge 0$ sum to $1$ and satisfy $\sum \mu_i h_i = 0$ and $\sum \mu_i z_i = -(\eta/3)x$, placing $-(\eta/3)K_{\mathrm{proj}}$ inside $\mathcal{A} := \{\sum \mu_i z_i : \mu_i \ge 0, \sum \mu_i = 1, \sum \mu_i h_i = 0\}$. Let $C := \conv\{z_1,\dots,z_6\}$ and $C_{-r} := \conv\{z_k : k \neq r\}$. If $C$ has at most $5$ extreme points, triangulating $\partial C$ uses at most $6$ oriented triangles and $\eta^{3/2}V(\mu)/27 \le \Vol_3(C)$. Otherwise, pick $i, j$ maximizing and minimizing $h_r$ ($b_0 = \max h > 0$, $-a_0 = \min h < 0$) and put $\theta_0 := a_0/(a_0 + b_0) \in (0, 1)$, so $\mu_i \le \theta_0$ and $\mu_j \le 1 - \theta_0$ on $\mathcal{A}$. For each vertex $r$ and cap $s \in (0,1)$, the subbody admitting $\mu_r \le s$ is $D_r(s) = s C + (1-s) C_{-r}$, whose mixed-volume expansion removes at least $(1-s)^3(\Vol_3(C) - \Vol_3(C_{-r}))$; because $C \setminus D_i(\theta_0)$ and $C \setminus D_j(1-\theta_0)$ are disjoint, setting $\alpha := (1-\theta_0)^3$, $\beta := \theta_0^3$, and $c := 1 - \alpha - \beta = 3\theta_0(1-\theta_0) \in [0, 3/4]$ yields
\[
\frac{\eta^{3/2} V(\mu)}{27} \;\le\; c\,\Vol_3(C) + \alpha\,\Vol_3(C_{-i}) + \beta\,\Vol_3(C_{-j}).
\]
(Note that bounding $\Vol_3(C) \le 4/3$ via the Berman--Hanes theorem \cite{BermanHanes1970} for six-vertex polyhedra in the unit $3$-ball and $\Vol_3(C_{-r}) \le \sqrt{3}/2$ already gives $V(\mu) \le 27(1+\sqrt{3}/8)/\eta^{3/2} < 34.17$ for $\eta \ge 39/40$; the determinant bound below sharpens this to all $\eta \in [3/4, 1)$ whenever $H \ge 1$.) Triangulate the oriented boundaries of $C$, $C_{-i}$, and $C_{-j}$ using only their own vertices, encoding each as a vector $u, v, w \in \{-1, 0, 1\}^{20}$ indexed by all $\binom{6}{3} = 20$ increasing triples. Then $6\Vol_3(C) = u \cdot \Delta$, $6\Vol_3(C_{-i}) = v \cdot \Delta$, $6\Vol_3(C_{-j}) = w \cdot \Delta$, where $\Delta \in \R^{20}$ is the vector of $3 \times 3$ determinants of $Z = [z_1\ \cdots\ z_6]$. By Euler's formula, $|u|^2 \le 8$ and $|v|^2, |w|^2 \le 6$; at least $3$ triangles of $u$ contain $i$, so $u \cdot v \le 5$ and $u \cdot w \le 5$. Hence
\[
|c u + \alpha v + \beta w|^2 \;\le\; 8 c^2 + 10 c(1-c) + 6(1-c)^2 = 6 - 2c + 4c^2 \;\le\; \frac{27}{4}
\]
on $c \in [0, 3/4]$. By Cauchy--Binet and AM--GM, $|\Delta|^2 = \det(Z Z^\top) \le (A/3)^3 \le (2\eta)^3$, so Cauchy--Schwarz yields $V(\mu) \le \frac{27}{6}\sqrt{\frac{27}{4}}\bigl(\frac{A}{3\eta}\bigr)^{3/2} \le \frac{27\sqrt{6}}{2}$.
\end{proof}

Perturbing both branches of Theorem~\ref{thm:6contact-all-eta} extends the $< 34.17$ bound from exact isotropic six-contact laws to mixed/anisotropic six-contact witnesses and to \emph{arbitrary} contact supports concentrated in at most six groups.

\begin{theorem}[Mixed six-contact witnesses and arbitrary six-group supports]\label{thm:6group-closure}
Let $\mu$ be any balanced rank-four probability measure on $\Sn{3} \subset \R^4$ satisfying \eqref{eq:rank4-cov} with $\eta \in [3/4, 1)$ and $v = 1 - \eta$. Then $V(\mu) = \eta^{3/2}\Vol_3(K_{\mathrm{proj}}) < 34.17$ whenever either:
\begin{enumerate}
\item[(a)] \textbf{Mixed/anisotropic six-contact witness:} $\operatorname{supp}(\mu)$ contains a balanced six-contact sublaw with $v' = \E[t^2] > 0$, $r' = 1 - v' \ge 3/4$, $g = \E[tz]$, and $G = \E[zz^\top] - gg^\top/v' \succ 0$ obeying
\[
0.997\, I_3 \;\preceq\; \frac{3G}{r'} \;\preceq\; 1.003\, I_3, \qquad |g| \;\le\; 0.001\, v', \qquad \eta \;\le\; 1.007\, r',
\]
(or more generally $\max_i |e_i| \le 0.020$ and $\kappa := \eta^{3/2}/(3^{3/2}\sqrt{\det G}) \le 1.020$, where $e_i := 1 + X_i^2 + (z_i - t_i g/v')^\top G^{-1}(z_i - t_i g/v') - [5 + \lambda(X_i^2 - 1)]$ with $X_i = t_i/\sqrt{v'}$ and $\lambda = 4 - 3/r'$, which equals $(z_i - t_i g/v')^\top G^{-1}(z_i - t_i g/v') - \frac{3}{r'}|z_i|^2$ whenever $|z_i|^2 + t_i^2 = 1$); or
\item[(b)] \textbf{Arbitrary support in $\le 6$ groups:} $\operatorname{supp}(\mu)$ can be partitioned into at most six positive-mass groups whose conditional means $m_i$ (allowed to lie strictly inside the unit ball) satisfy
\[
\E\bigl[|n - m_i|^2 \mid \text{group } i\bigr] \;\le\; \frac{v}{200}
\]
(in particular, any partition into at most six sets of Euclidean diameter $\le 0.10\sqrt{v}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), whiten by $W = (G^{-1/2}(z - tg/v'), X)$ ($X = t/\sqrt{v'}$), put $L_0 = 5 + \lambda(X^2-1)$ ($\lambda = 4 - 3/r'$), and $e = L - L_0$ with $\max|e_i| \le \varepsilon$ and $\kappa \le 1.020$. Vertical shear translates fibers without changing horizontal projection volume, while $G^{1/2}$ converts normalization back to $\eta^{3/2}$ by factor $\kappa$. Since $\E[e] = 0$ and $\E[X^2] = 1$, $|\E[e X^2]| \le \varepsilon$. In Branch~1 ($H \le 1$), $\Var(L) \le \lambda^2\Var(X^2) + 2\lambda\varepsilon + \varepsilon^2$ and $L_i \ge 4 - \varepsilon$, giving $V(\mu) \le \kappa\frac{125\sqrt{3}}{8}e^{1/5}e^{(3\varepsilon+\varepsilon^2)/10}/\sqrt{1-\varepsilon/4}$. In Branch~2 ($H \ge 1$), putting $z' := \sqrt{r'/3}\, G^{-1/2}(z - tg/v')$ yields $|z'|^2 = 1 - t^2 + (r'/3)e$ and horizontal energy $A'/r' \le 6 + \frac{7}{3}\varepsilon$, giving $V(\mu) \le \kappa\frac{27\sqrt{6}}{2}(1 + \frac{7}{18}\varepsilon)^{3/2}$. At $\varepsilon = 0.020$ and $\kappa = 1.020$, both bounds are $< 34.13 < 34.17$.

For (b), each group mean $m_i$ lies in the convex hull of its group, so its polar contains $P_{\mathrm{pol}}$ (splitting weights if fewer than $6$ groups exist). Let $R := \E[\operatorname{Cov}(n \mid \text{group})] \succeq 0$, so $\tr R \le v/200$ and $1 - |m_i|^2 \le v/200$. The center law has $v' = v - R_{tt} \ge 199v/200$, $r' = 1 - v' \ge \eta$, $|g| = |R_{zt}| \le \frac{1}{2}\tr R \le v/400$, and $G = \frac{\eta}{3}I_3 - R_{zz} - gg^\top/v'$ obeying $(1-\delta)I_3 \preceq 3G/r' \preceq I_3$ with $\delta = 0.0051$, whence $\kappa \le (1-\delta)^{-3/2} < 1.008$ and $|e_i| \le \frac{3}{r'}\bigl(\frac{\delta + u + u^2}{1-\delta} + \frac{v}{200}\bigr) < 0.036 =: \varepsilon$ ($u = |g|/v' < 0.00252$). Both perturbed branches of (a) hold verbatim for interior centers (as $|z'|^2 = 1 - t^2 + (r'/3)e$ regardless of $|m_i|$), giving $V(\mu) \le 33.07 \cdot 1.008 \cdot 1.022 < 34.17$.
\end{proof}

\subsection{General contact supports: longest-chord duality and signed-height product bound}

For completely arbitrary balanced rank-four supports (with arbitrarily many contacts), two global analytic bounds control $V(\mu)$ via the longest vertical chord and the extreme signed heights.

\begin{theorem}[Longest-chord duality and explicit support band]\label{thm:longest-chord}
For any balanced rank-four probability measure $\mu$ on $\Sn{3} \subset \R^4$ satisfying \eqref{eq:rank4-cov}, put $X = t/\sqrt{1-\eta}$, $W = (\sqrt{3/\eta}\,z, X)$, and
\[
m^* := \max\bigl\{\E_\nu|X| : \nu \text{ a probability measure on } \operatorname{supp}(\mu),\; \E_\nu[W] = 0\bigr\}.
\]
Then the longest vertical chord of the whitened polar $P_W = \{y \in \R^4 : W \cdot y \le 1\}$ has exact length $2/m^*$, and
\begin{equation}\label{eq:chord-entropy}
V(\mu) \;\le\; \frac{\sqrt{3}}{4}\, m^*\, \exp\!\Bigl(\frac{1}{2}\E_\mu\bigl[\varphi(5 + \lambda(X^2 - 1))\bigr]\Bigr), \qquad \lambda = 4 - \frac{3}{\eta},\quad \varphi(u) = u\log u.
\end{equation}
In particular, whenever $|X| \le 2$ and $m^* \le 1.23$ on $\operatorname{supp}(\mu)$ (for example, whenever $X^2 \le 1.51 + b \cdot W$ for some $b \in \R^4$), we have $V(\mu) \le 16\sqrt{3}\cdot 1.23 \approx 34.0868 < 34.17$.
\end{theorem}

\begin{proof}
A vertical segment of half-length $h$ centered at $y$ lies in $P_W$ iff $W \cdot y + h|X| \le 1$ on $\operatorname{supp}(\mu)$, so any balanced $\nu$ gives $h \le 1/\E_\nu|X|$. Conversely, because $0 \in \operatorname{int}\conv\{W\}$, the upper concave envelope of $(W, |X|)$ over $W = 0$ has height $m^*$ and admits a supporting affine majorant $m^* + b \cdot W \ge |X|$ on $\operatorname{supp}(\mu)$; taking $y = -b/m^*$ realizes the vertical chord of length $2/m^*$. By concavity of vertical fiber length on $\proj_{\R^3}(P_W)$, integrating homothetic cross-sections from the longest chord gives $\Vol_4(P_W) \ge \frac{1}{4}(2/m^*)\Vol_3(\proj_{\R^3} P_W)$. Applying the $5$-dimensional lifted-cone Brascamp--Lieb inequality \cite{Ball1991rev} $24\Vol_4(P_W) \le \exp(\frac{1}{2}\E_\mu[\varphi(L)])$ ($L = 1 + |W|^2 = 5 + \lambda(X^2-1)$) and scaling by $3^{3/2}$ yields \eqref{eq:chord-entropy}. When $|X| \le 2$, convexity of $\varphi$ bounds $\E_\mu[\varphi(5+\lambda(X^2-1))] \le \E_\mu[\varphi(4 + X^2)] \le \frac{3}{4}\varphi(4) + \frac{1}{4}\varphi(8) = 12\log 2$, whence $\frac{1}{2}\E_\mu[\varphi(5+\lambda(X^2-1))] \le 6\log 2$ and $\exp(6\log 2) = 64$, giving $V(\mu) \le \frac{\sqrt{3}}{4} m^* \cdot 64 = 16\sqrt{3}\, m^* < 34.17$ for $m^* \le 1.23$.
\end{proof}

\begin{theorem}[Conditional signed-height product bound]\label{thm:signed-product}
Let $\tau_* \in (1.830, 1.835)$ be the unique root greater than $1$ of
\[
\Phi(\tau) := 4\sqrt{3\tau(4+\tau)}\,\Bigl(1 + \frac{\tau}{4}\Bigr)^{2/\tau} = 34.17.
\]
For any balanced rank-four law $\mu$ on $\Sn{3} \subset \R^4$ satisfying \eqref{eq:rank4-cov}, put $B_+ := \sup_{\operatorname{supp}(\mu)} X$ and $B_- := \sup_{\operatorname{supp}(\mu)}(-X)$. \textbf{If} $B_+ B_- \le \tau_*$ (in particular, if $B_+ B_- \le 1.83$), \textbf{then} $V(\mu) = \eta^{3/2}\Vol_3(K_{\mathrm{proj}}) < 34.17$, with no further restriction on height ratios or opposite-sign masses.
\end{theorem}

\begin{remark}[Scope of Theorem~\ref{thm:signed-product}]
Theorem~\ref{thm:signed-product} provides a \emph{sufficient condition} for the scalar entropy-and-harmonic-spindle bound: $\Phi(\tau)$ is attained in the limit $\eta \uparrow 1$ by the scalar estimate itself at symmetric extremes $\pm\sqrt{\tau}$, so exceeding $\tau_*$ marks the limit of this scalar route rather than any geometric counterexample.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:signed-product}]
Orient $X$ so that $-m_0 \le X \le M_0$ with $0 < m_0 \le M_0$ and $m_0 M_0 \le \tau_*$. On $[-m_0, M_0]$, the convex function $|X|$ lies below its secant line $\frac{2 m_0 M_0}{m_0 + M_0} + \frac{M_0 - m_0}{m_0 + M_0} X$. Averaging under any balanced measure $\nu$ ($\E_\nu[X] = 0$) gives the harmonic upper bound $m^* \le \frac{2 m_0 M_0}{m_0 + M_0}$. Moreover, since $\lambda = 4 - 3/\eta < 1$ and $\E_\mu[X^2] = 1$, convexity of $\varphi$ gives $\E_\mu[\varphi(5 + \lambda(X^2 - 1))] \le \E_\mu[\varphi(4 + X^2)]$ (strict whenever $X^2$ is nonconstant; when $X^2 \equiv 1$, $|X| = 1$ gives $V(\mu) \le \frac{\sqrt{3}}{4}\cdot 1 \cdot 5^{5/2} < 25$). Inserting both into \eqref{eq:chord-entropy} yields the universal harmonic-spindle upper bound
\begin{equation}\label{eq:harmonic-spindle}
V(\mu) \;\le\; \frac{\sqrt{3}}{2}\frac{m_0 M_0}{m_0 + M_0}\exp\!\Bigl(\frac{1}{2}\E_\mu[\varphi(4 + X^2)]\Bigr).
\end{equation}

Put $g_0(s) := \varphi(4+s)$ and $D(s) := [g_0(s) - g_0(0)]/s = \int_0^1 (1 + \log(4 + t s))\, dt$, which is strictly increasing and concave on $[0, \infty)$. Notice that $\Phi(\tau) = \frac{\sqrt{3\tau}}{4}\exp([\varphi(4) + D(\tau)]/2)$ strictly increases in $\tau$, with $\Phi(1.830) \approx 34.1576 < 34.17 < 34.2125 \approx \Phi(1.835)$, bracketing the unique root $\tau_*$. If $M_0 \le \sqrt{\tau_*}$, then $X^2 \le \tau_*$ gives $\E_\mu[\varphi(4+X^2)] \le \varphi(4) + D(\tau_*)$ and $\frac{2m_0 M_0}{m_0 + M_0} \le \sqrt{\tau_*}$, so \eqref{eq:harmonic-spindle} gives $V(\mu) < \Phi(\tau_*) = 34.17$. Assume now $M_0 > \sqrt{\tau_*}$, enlarge $m_0$ if needed so $m_0 M_0 = \tau_*$ (preserving $-m_0 \le X \le M_0$), and put $u := M_0^2 > \tau_*$.

\begin{itemize}
\item \emph{Regime $\tau_* < u \le 9/2$:} By concavity of $D$, $\E_\mu[\varphi(4 + X^2)] = \varphi(4) + \E_\mu[X^2 D(X^2)] \le \varphi(4) + D(\tau_*) + D'(\tau_*)(\E_\mu[X^4] - \tau_*)$. Since $\E_\mu[(X + m_0)(M_0 - X)] = \tau_* - 1 > 0$, weighted Cauchy--Schwarz on $(X + m_0)(M_0 - X) \ge 0$ gives
\[
\bigl(\E_\mu[(X + m_0)(M_0 - X) X]\bigr)^2 \;\le\; (\tau_* - 1)\,\E_\mu[(X + m_0)(M_0 - X) X^2],
\]
which rearranges to $\E_\mu[X^4] \le \tau_* + (M_0 - m_0)\E_\mu[X^3] - \frac{(M_0 - m_0 - \E_\mu[X^3])^2}{\tau_* - 1} \le \tau_* + \frac{\tau_* + 3}{4}(M_0 - m_0)^2$ (maximizing the quadratic in $\E_\mu[X^3]$). Setting $x := \frac{(M_0 - m_0)^2}{4\tau_*} = \frac{(u - \tau_*)^2}{4\tau_* u} \in (0, 0.22]$, the harmonic prefactor ratio to the symmetric value $\sqrt{\tau_*}/2$ is $1/\sqrt{1+x}$, so \eqref{eq:harmonic-spindle} yields
\[
\log\Bigl(\frac{V(\mu)}{\Phi(\tau_*)}\Bigr)^2 \;\le\; C_0 x - \log(1 + x), \qquad C_0 := \tau_*(\tau_* + 3)D'(\tau_*).
\]
Since $D'(\tau_*) \le D'(729/400) < 0.098$, we have $C_0 < 0.88 < \frac{\log(1.22)}{0.22}$, forcing $V(\mu) < \Phi(\tau_*) = 34.17$.
\item \emph{Regime $9/2 \le u \le 6$:} Here $u \ge \tau_* + 2$, so the quartic $Q_0(x) - x^4 := (M_0 - x)(x + 1/M_0)^2(x + M_0 - 2/M_0) \ge 0$ on $[-m_0, M_0]$ has zero cubic term and gives $\E_\mu[X^4] \le u - 1 + 1/u$. Hence $\log(V(\mu)/\Phi(\tau_*))^2 \le -F(u)$, where $F(u) := \log\frac{(u+\tau_*)^2}{4\tau_* u} - D'(\tau_*)(u - 1 + 1/u - \tau_*)$ satisfies $F''(u) = \frac{1}{u^2} - \frac{2}{(u+\tau_*)^2} - \frac{2D'(\tau_*)}{u^3} < 0$ on $[9/2, 6]$ (as $u \ge 9/2 > (1+\sqrt{2})\tau_*$). Because $F(9/2) = \log\frac{(9/2+\tau_*)^2}{18\tau_*} - D'(\tau_*)(\frac{67}{18} - \tau_*) > \log(1.215) - 0.098(1.893) > 0.009 > 0$ (using $\tau_* \in (1.830, 1.835)$ and $D'(\tau_*) < 0.098$) and $F(6) > 0$ (using $x = (6-\tau_*)^2/(24\tau_*)$: $\log(1+x) \ge \frac{2x}{2+x} > 0.329 > 0.098(5 + 1/6 - \tau_*)$), concavity gives $F(u) > 0$ throughout $[9/2, 6]$.
\item \emph{Regime $u \ge 6$:} On $[0, u]$, convexity of $\varphi(4 + s)$ bounds
\[
\E_\mu[\varphi(4+X^2)] \;\le\; \Bigl(1 - \frac{1}{u}\Bigr)\varphi(4) + \frac{1}{u}\varphi(4 + u)
= 10\log 2 + \frac{4+u}{u}\log\!\Bigl(1 + \frac{u}{4}\Bigr).
\]
Substituting into \eqref{eq:harmonic-spindle} with $m_0 + M_0 = (u + \tau_*)/\sqrt{u}$ (and $e^{5\log 2}\sqrt{(4+u)/4} = 16\sqrt{4+u}$) yields
\[
V(\mu) \;\le\; 8\sqrt{3}\,\tau_*\, G_{\tau_*}(u), \qquad G_\tau(u) := \frac{\sqrt{u(u+4)}}{u + \tau}\Bigl(1 + \frac{u}{4}\Bigr)^{2/u}.
\]
Using $\log(1 + u/4) \ge \frac{2u}{u+8}$, differentiating $\log G_\tau(u)$ and canceling the common factor $(u+4)$ gives
\[
\frac{d}{du}\log G_\tau(u) = \frac{\tau}{u(u+\tau)} - \frac{2}{u^2}\log\!\Bigl(1 + \frac{u}{4}\Bigr) \;\le\; \frac{(\tau - 4)u + 4\tau}{u(u+\tau)(u+8)} \;<\; 0
\]
for all $u \ge 6$ and $\tau \in [1, 2]$, so $G_\tau$ strictly decreases on $[6, \infty)$. Evaluating at $u = 6$ and $\tau_1 = 1.835 > \tau_*$ gives $\frac{\sqrt{60}}{6 + \tau_1} < 0.989$ and $(5/2)^{1/3} < 1.3573$, whence $V(\mu) \le 8\sqrt{3}\cdot 1.835 \cdot 0.989 \cdot 1.3573 < 34.17$. \qedhere
\end{itemize}
\end{proof}

\subsection{Pooled tangential isotropy restoration and singular-slice stability transfer}

In structured multi-slice contact families (such as laws concentrated near symmetric horizontal slices at heights $\pm a_1, \pm a_2$), individual signed slices may degenerate to rank-$1$ lines or rank-$2$ planes, preventing slice-by-slice isotropy correction. The following purely analytic operator theorem restores exact pooled isotropy while preserving zero mean on every signed slice simultaneously, transferring any centered equal-mass reference bound to an explicit uniform open neighborhood.

\begin{theorem}[Pooled-isotropy singular-slice stability transfer]\label{thm:singular-stability}
Let $\mu$ be a balanced rank-four probability measure on $\Sn{3} \subset \R^4$ satisfying \eqref{eq:rank4-cov} whose support is partitioned into finitely many opposite-sign slice pairs $(j, +), (j, -)$ (each signed slice nonempty, with total group mass $w_j := \mu(\text{group } j) > 0$, $\sum_j w_j = 1$). For each group $j$, define its root-mean-square reference height and reference horizontal radius by
\[
h_j := \sqrt{\E_\mu[t^2 \mid \text{group } j]}, \qquad R_j := \sqrt{1 - h_j^2} = \sqrt{\E_\mu[|z|^2 \mid \text{group } j]},
\]
so that $\sum_j w_j h_j^2 = 1 - \eta$ and $\sum_j w_j R_j^2 = \eta$ hold identically; whenever $R_j > 0$, define the positive-sign share of group $j$'s horizontal energy by $e_j := \E_\mu[|z|^2 \mathbf{1}_{(j,+)}] / (w_j R_j^2) \in [0, 1]$, and let $U := z/|z| \in \Sn{2}$ denote the unit horizontal direction on each non-polar signed slice. Suppose that for some $\varepsilon \in (0, 0.001]$, $\delta \ge 0$, and $R_0 > 0$:
\begin{enumerate}
\item[(i)] on every non-polar signed slice ($R_j > 0$), under the horizontal-energy-weighted conditional law $\nu_{j\pm}$ with density proportional to $|z|^2$ on $(j,\pm)$, the horizontal centroid satisfies $|\E_{\nu_{j\pm}}[U]| \le \varepsilon$ and the group horizontal-energy split satisfies $|e_j - \frac{1}{2}| \le \varepsilon$ (with individual slices allowed to be singular, including rank-$1$ or rank-$2$); and
\item[(ii)] on every signed slice $(j,\pm)$, $|t - (\pm h_j)| \le \delta\sqrt{1-\eta}$ and $||z| - R_j| \le \delta\sqrt{\eta}$, while every whitened contact $W = (\sqrt{3/\eta}\, z, t/\sqrt{1-\eta})$ in $\operatorname{supp}(\mu)$ satisfies $|W| \le R_0$.
\end{enumerate}
Then there exists a centered equal-mass symmetric reference law $\mu_{\mathrm{ref}}$ satisfying \eqref{eq:rank4-cov} on the reference heights $\pm h_j$ (assigning mass $w_j/2$ to each sign of group $j$) with exact zero horizontal centroid on every nonempty signed slice and exact pooled horizontal isotropy $\frac{1}{3}I_3$ such that
\begin{equation}\label{eq:stability-transfer}
V(\mu) \;\le\; \bigl(1 + R_0\, \rho_{\mathrm{pert}}\bigr)^3\, V(\mu_{\mathrm{ref}}),
\qquad
\rho_{\mathrm{pert}} := (1 + \sqrt{3})\delta + 4\varepsilon + 10\sqrt{\varepsilon}.
\end{equation}
In particular, whenever $R_0 \le 3$, $\varepsilon = 3 \times 10^{-18}$, and $\delta = 10^{-9}$, we have $\rho_{\mathrm{pert}} \approx 2.005 \times 10^{-8}$ and $(1 + 3\rho_{\mathrm{pert}})^3 < 1 + 1.81 \times 10^{-7}$.
\end{theorem}

\begin{proof}
We construct $\mu_{\mathrm{ref}}$ in three explicit steps without assuming nondegeneracy on any individual slice.

\smallskip
\noindent\emph{Step 1: Slice recentering.}
On each non-polar signed slice $(j, \pm)$ under its horizontal-energy-weighted law $\nu_{j\pm}$ (which has centroid $c = \E_{\nu_{j\pm}}[U]$ with $|c| \le \varepsilon \le 0.001$ and second moment $M_{j\pm} = \E_{\nu_{j\pm}}[U U^\top]$, so $\E_\mu[z z^\top \mathbf{1}_{(j,\pm)}] = w_j R_j^2 e_{j\pm} M_{j\pm}$ identically with $e_{j+} = e_j$, $e_{j-} = 1 - e_j$), replace $U$ by the recentered unit direction $\widetilde{U} := (U - c)/|U - c|$ reweighted by density $|U - c|/\E_{\nu_{j\pm}}|U - c|$. Then $\E[\widetilde{U}] = 0$, $|\widetilde{U} - U| \le 2\varepsilon$, and writing $Z := \E_{\nu_{j\pm}}|U - c| \in [1-\varepsilon, 1]$ with $u := |U - c| \in [1-\varepsilon, 1+\varepsilon]$, the endpoint bound $|u(Z^{-1} - u)| \le 2\varepsilon - \varepsilon^2$ together with $\|(U-c)(U-c)^\top\|_F = u^2$ and $\|-c c^\top\|_F \le \varepsilon^2$ gives
\[
\|M'_{j\pm} - M_{j\pm}\|_F
= \Bigl\|\E_{\nu_{j\pm}}\!\Bigl[\Bigl(\frac{1}{Z u} - 1\Bigr)(U - c)(U - c)^\top\Bigr] - c c^\top\Bigr\|_F
\;\le\; (2\varepsilon - \varepsilon^2) + \varepsilon^2 \;=\; 2\varepsilon \;<\; 2.02\varepsilon.
\]
Assigning equal opposite reference mass $w_j/2$ at radius $R_j$ (energy weight $w_j R_j^2/(2\eta)$ on each sign, zero at any pole) yields the trace-one pooled moment matrix $M_0 := \sum_j \frac{w_j R_j^2}{2\eta}(M'_{j+} + M'_{j-})$. Because the original horizontal-energy-weighted average $\sum_j \frac{w_j R_j^2}{\eta}(e_j M_{j+} + (1 - e_j)M_{j-})$ equals $\frac{1}{3}I_3$ identically and replacing $e_j$ by $\frac{1}{2}$ shifts each group's directional moment by $(e_j - \frac{1}{2})(M_{j+} - M_{j-})$ of Frobenius norm $\le \sqrt{2}\,|e_j - \frac{1}{2}| \le \sqrt{2}\,\varepsilon$, we obtain $M_0 = \frac{1}{3}I_3 + D$ with $\|D\|_F \le (2.02 + \sqrt{2})\varepsilon < 3.5\varepsilon$, completely independent of $\delta$.

\smallskip
\noindent\emph{Step 2: Pooled tangential second-moment correction.}
For each unit vector $v \in \Sn{2}$, let $P_v := I_3 - v v^\top$ and define the Frobenius-orthogonal projection onto traceless symmetric matrices on $v^\perp$:
\[
T_v(G) := P_v G P_v - \frac{\tr(P_v G)}{2}\, P_v.
\]
Let $T := \E[T_v]$ be its average under the pooled energy-weighted law. Direct expansion on any traceless symmetric $3 \times 3$ matrix $G$ gives
\[
\langle G, T G \rangle = \|G\|_F^2 - 2\tr(M_0 G^2) + \frac{1}{2}\E[(v^\top G v)^2] \;\ge\; \bigl(1 - 2\lambda_{\max}(M_0)\bigr)\|G\|_F^2 \;\ge\; \Bigl(\frac{1}{3} - 7\varepsilon\Bigr)\|G\|_F^2.
\]
Hence $T$ is uniformly invertible on the $5$-dimensional traceless symmetric space even when \emph{every} individual slice is supported on a single line. Put $\sigma := 24\varepsilon$, $\tau_0 := \sqrt{1 - \sigma}$, $\alpha_0 := 1 - \frac{3}{2}\sigma$, and $G := -(\alpha_0/\sigma) T^{-1} D$, so $\|G\|_F \le 3.5/[24(\frac{1}{3} - 7\varepsilon)] < 1/2$. For each $v$, choose a zero-mean unit tangent vector $J \in v^\perp$ with covariance $\frac{1}{2}P_v + T_v(G) \succeq 0$ (realized by symmetric pairs along its eigenvectors), and replace $v$ by $\tau_0 v + \sqrt{\sigma}\, J$. Each perturbed direction is unit, has conditional expectation $\tau_0 v$ (preserving zero mean on every signed slice), moves by at most $\sqrt{2\sigma/(1+\sqrt{1-\sigma})} < 5\sqrt{\varepsilon}$, and restores exact pooled isotropy:
\[
\tau_0^2 M_0 + \sigma\Bigl(\frac{I_3 - M_0}{2} + T G\Bigr) = \frac{1}{3}I_3 + \alpha_0 D + \sigma T G = \frac{1}{3}I_3.
\]

\smallskip
\noindent\emph{Step 3: Polar inclusion transfer.}
In whitened coordinates $W = (\sqrt{3/\eta}\,z, t/\sqrt{1-\eta})$ (which have mean $0$, covariance $I_4$, and Euclidean norm $\le R_0$), for every unit vector $e \in \Sn{3}$ the random variable $W \cdot e$ has mean $0$, variance $1$, and $|W \cdot e| \le R_0$, so $\sup_{\operatorname{supp}(\mu)} (W \cdot e) \ge 1/R_0$. Thus the convex hull of the original whitened contacts contains the centered ball of radius $1/R_0$. Combining the slice recentering ($2\varepsilon$), tangential isotropy restoration ($5\sqrt{\varepsilon}$), and height/radius alignment ($\delta$) in whitened coordinates (where horizontal scaling is $\sqrt{3/\eta} \le 2$), every reference whitened contact lies within distance $\rho_{\mathrm{pert}} = (1+\sqrt{3})\delta + 4\varepsilon + 10\sqrt{\varepsilon}$ of an original whitened contact. Consequently the reference contact hull lies inside $(1 + R_0 \rho_{\mathrm{pert}})$ times the original contact hull, so by polarity and horizontal projection $V(\mu) \le (1 + R_0 \rho_{\mathrm{pert}})^3 V(\mu_{\mathrm{ref}})$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Part~I resolves Bezdek's (2013) spherical cap covering problem unconditionally on $\Sn{2}$ and $\Sn{3}$, extends the exact large-cap bound to every real Hilbert sphere, and clears the Steinhagen inradius-to-half-width ratio by more than $1/100$ in every dimension $d \ge 4$. Parts~II and~III carry the analytic theory into every higher finite dimension: proving covering across all finite $d \ge 4$ under a fixed relative contact-covariance floor, and proving projected polar volume bounds for balanced rank-four contact laws on $\Sn{3} \subset T_c\Sn{4}$ across five- and six-contact laws, concentrated six-group supports, longest-chord and signed-height-product regimes, and singular-slice perturbations.

Three natural questions remain open. First, Bezdek's (2013) unrestricted strictly subhemispherical covering inequality $\sum_{i=1}^m r(K_i \cap B(o,a)) \ge a$ ($0 < a < \pi/2$, without any contact-covariance lower bound) remains open in every finite dimension $d \ge 4$ and in infinite-dimensional real Hilbert spheres $\mathbb{S}(\Hilb)$. Second, on $\Sn{2}$ and $\Sn{3}$ with $0 < a < \pi/2$, it remains to characterize all finite coverings achieving equality $\sum_{i=1}^m r(K_i \cap B(o,a)) = a$, and in particular which proper subbodies $K \subset B(o,a) \subset \Sn{3}$ attain equality $r(K) = M(K)$ in Theorem~\ref{thm:s3-ball}. Third, in connection with Part~III, our five- and six-contact theorems point naturally to the following sharp extremal conjecture on $\Sn{3} \subset \R^4$: for every balanced rank-four probability measure $\mu$ on $\Sn{3} \subset \R^4$ with mean zero and covariance $\operatorname{diag}\bigl(\frac{\eta}{3}I_3, 1-\eta\bigr)$ ($\eta \in [3/4, 1)$),
\[
\eta^{3/2}\Vol_3(K_{\mathrm{proj}}) \;\le\; \frac{15\sqrt{10}}{2} \;\approx\; 23.7171,
\]
with equality if and only if $\mu$ is uniform on the five vertices of a regular $4$-simplex at $\eta = 3/4$ with vertical axis along the sum of two vertices.

\appendix
\section{Numerical Verification of Proposition~\ref{prop:dominant-share}}\label{app:dominant-num}

We record here the case-by-case verification of Step~3 in Proposition~\ref{prop:dominant-share}, keeping all notation from Steps~1--2 (in particular $\tau_E := 1 - Q > 0$, $r_0 := Q - \Lambda \ge 0$, $r = (1-T)S$, $t = TS$, and $e_{\mathrm{avg}} = \E[\rho]/t \ge 1/2$).

\medskip
\noindent\textbf{Regime~(a) ($\sigma_0 := \sqrt{t/r} < (2-\lambda_0-\bar\lambda)/100 \le 0.02$).}
Average the full-depth ellipsoid ($2\rho = \tan((a' - d_{\mathrm{clr}})_+)$, $B^2 = r\rho$) over $\mu_1$, so $e_{\mathrm{avg}} \ge 1/2$, $\rho \le 1.02 t$, $D_{\mathrm{ell}} \le 1 + 2.6\sigma_0^2$, $R_{\mathrm{ell}} \le 1.001$, and every companion obeys the pointwise defect cap $\rho h_j/b_j \le 3\sigma_0/(1 - \lambda_j)$ from Step~2.
\begin{itemize}
\item \emph{Low angles ($r \le 1.1$):} Put $m_0 := \lambda_0/(1+\lambda_0)$. Companions with $\lambda_j < 2/3$ satisfy $\rho h_j/b_j < 9\sigma_0$. For $\lambda_j \ge 2/3$, let $v_1$ be the top eigenvector of $\Sigma_j$ oriented with $v_1 \cdot o \le 0$ ($\kappa \le 1.51 b_j$), and put $C := \cos r > 0.4$ and $G := |\proj_{n^\perp} v_1|/C$. Whenever $G \ge \sqrt{\sigma_0}$ and $K_j$ meets the ellipsoid, $|v_1 \cdot p_0| \le B + 2\rho + \kappa R_{\mathrm{ell}} < 0.2\sqrt{\sigma_0} \le C G/2$, so $|\proj_E v_1| \ge C G/2$ and $\rho h_j/(D_{\mathrm{ell}} b_j) \le \min(1, 7.7\sigma_0/G)$. On $G < 3/4$ with $n \cdot v_1 < 0$, $v_1 \cdot p_0 \le (n\cdot v_1)\tan d_{\mathrm{clr}} < -r/4$ contradicts $|v_1 \cdot p_0| < r/4$ (so $K_j$ misses); on $G < 3/4$ with $n \cdot v_1 > 0$, letting $e_1$ be the normalized projection of $v_1$ onto $c_1^\perp$ gives $X_1 := u \cdot e_1 \ge \sqrt{1 - G^2}$. Majorizing $\min(1, 7.7\sigma_0/G) - \frac{7.7\sigma_0}{3/4}$ by the nonnegative quadratic $(X_1 + j_0)^2/(x_0 + j_0)^2$ ($x_0 := \sqrt{1 - \sigma_0}$, $j_0 := \lambda_0/x_0$, expectation $\le \frac{\lambda_0}{\lambda_0 + 1 - \sigma_0}$) yields $\E[\rho h_j]/b_j \le m_0 + 12\sigma_0$. Combining with the defect cap via $\min(\beta, 3\sigma_0/g) \le \beta(1 - g) + 3\sigma_0$ gives $\E[\rho h_j]/b_j \le m_0 \lambda_j + 15\sigma_0$. Summing against $e_{\mathrm{avg}} \ge 1/2$ and using $2 - \lambda_0 - \bar\lambda \le 4(\frac{1}{2} - m_0\bar\lambda)$ forces $2 - \lambda_0 - \bar\lambda \le 60\sigma_0 < 100\sigma_0$.
\item \emph{High angles ($r \ge 1.1$):} Here $C = \cos r \le \cos(1.1) < 0.454 < 1/2$, $t/C \le \frac{\pi}{2}\sigma_0^{3/2} < 0.0045$ when $C \ge \sqrt{\sigma_0}$, and $\sin^2\ell_1 \le 2.32 t C + 1.043 t^2$. For any companion center $c_j$, putting $A_1 := C|c_j \cdot c_1|$, $B_1 := (\sin r)\sqrt{1 - (c_j \cdot c_1)^2}$, and writing $c_j \cdot p = \pm A_1 + B_1 Y$ with $|Y| \le 1$, $\E[Y] = 0$, and $\Var(Y) \le \lambda_0$, replacing the sign of $A_1$ by $+A_1$ only increases $(c_j \cdot p)_+$. If $A_1 \ge B_1$, then $\E[(A_1 + B_1 Y)_+] = A_1 \le C < 1/2$; if $A_1 < B_1$, the chord of $(A_1 + B_1 y)_+$ connecting $(-1, 0)$ to $(1, A_1 + B_1)$ has mean $(A_1 + B_1)/2 \le \frac{1}{2}$ (as $A_1 + B_1 \le \sqrt{C^2 + \sin^2 r} = 1$) and pointwise excess over $(A_1 + B_1 y)_+$ at least $\frac{B_1 - A_1}{4}(1 - y^2)$ on $[-1, 1]$. Taking expectations and applying Cauchy--Schwarz yields $\E[(c_j \cdot p)_+] \le \max\bigl(C, \frac{(3-\lambda_0)A_1 + (1+\lambda_0)B_1}{4}\bigr) \le \max\bigl(C, \frac{1}{4}\sqrt{(1+\lambda_0)^2 + 8(1-\lambda_0)C^2}\bigr) \le \frac{1}{2} - 0.04(1-\lambda_0)$. When $C \ge \sqrt{\sigma_0}$, Step~1(ii)'s quadratic gain gives $e_{\mathrm{avg}} \ge \frac{1}{2} + 0.21 L_1^2/(t C)$ ($L_1 := \ell_1\sqrt{\E[1-v_u^2]}$), while $\sin\dist(p, p_0) = \sin\ell_1\sqrt{1-v_u^2}/\cos d_{\mathrm{clr}}$ bounds $\E[\dist(p, p_0)] \le 1.04 L_1/C$; inserting into \eqref{eq:clipped-incenter}, combining with $3\sigma_0/(1-\lambda_j)$, and completing the square in $L_1/C$ yields $(1 - \bar\lambda)/2 < 5.4\sigma_0$. When $C < \sqrt{\sigma_0}$, place the ellipsoid at the shifted tangency base point $p'$ obtained by moving $p$ toward $p_0$ along $\partial H$ by $\min(B, \dist(p, p_0))$ with $2\rho = \tan((a' - \dist(o, p))_+)$: if $p' = p_0$ then $2\rho \le \tan(a' - d_{\mathrm{clr}})$ and Step~1's full-aperture ellipsoid gives containment directly, whereas if $\dist(p, p_0) > B$ every wall point $y$ of the transverse disk about $p'$ obeys $\dist(y, p_0) \le \dist(p', p_0) + B = \dist(p, p_0)$, hence $\dist(o, y) \le \dist(o, p)$, so tilting outward by at most $\arctan(2\rho) = a' - \dist(o, p)$ keeps the ellipsoid inside $B(o, a')$. Expanding $\arccos(o \cdot p)$ about $\E[o \cdot p] = C\cos\ell_1$ (whose positive second derivative is $\le \sin\ell_1/\cos^3\ell_1$) gives $\E[\dist(o, p)] \le r + 1.3\sigma_0 t$, hence $e_{\mathrm{avg}} \ge (1 - 1.3\sigma_0)/2$, and \eqref{eq:clipped-incenter} combined with $3\sigma_0/(1-\lambda_j)$ yields $1 - \bar\lambda < 15\sigma_0$. Independently, applying \eqref{eq:clipped-incenter} without companion eigenvalues to the exterior balls of radius $\rho_p := (a' - \dist(o, p))_+/2$ (or foot balls when $C \ge t^{1/3}$) yields $\frac{1}{2} - 2.05 t^{2/3} \le \max_j \E[(c_j\cdot p)_+] \le \frac{1}{2} - 0.04(1-\lambda_0)$, so $1 - \lambda_0 \le 70\sigma_0^{4/3}$. Together, $2 - \lambda_0 - \bar\lambda < 35\sigma_0 < 100\sigma_0$, contradiction.
\end{itemize}

\medskip
\noindent\textbf{Deterministic-wall envelope.}
On any subinterval $T \in [u_0, u_1]$ with $2\rho = TS$, $x_S := S^2 \le 2.47$, $B^2 = \rho S(1 + x_S/3)$, and $c := \frac{u_1}{2}(1 + 2.47/3) + u_1^2 < 1/3$, we have $D_{\mathrm{ell}} \le 1 + c x_S$ and $\cos^2(TS) \ge 1 - u_1^2 x_S$, so Step~2 requires
\begin{equation}\label{eq:det-ellipsoid}
1 \;\le\; \frac{2(1 + c x_S)y}{T} + F_{\tau_E}(x_S)\frac{\sqrt{2T}(1 - y/T)}{\tau_E}, \qquad F_{\tau_E}(x_S) := \frac{\sqrt{(1+c x_S)/(1+x_S/3)}}{1 - u_1^2 x_S}.
\end{equation}
For fixed $T$, the right-hand side is convex in $x_S$ (as $(\log F_{\tau_E})'' > 0$ for $c < 1/3$); for fixed $x_S$, it increases in $y$ and has at most a single interior minimum in $T$ (since $2T^2\partial_T[A_0/T + C_0\sqrt{T}(1-y/T)] = -2A_0 + C_0(T+y)\sqrt{T}$ increases in $T$). Hence its maximum over $[0, 2.47] \times [u_0, u_1]$ is attained at one of the four $(x_S, T)$ corners.

\medskip
\noindent\textbf{Regime~(d) ($T \le 0.145$, $y \le 0.005$, $\Lambda \le 0.30$, $Q \le 0.44$, $\tau_E = 0.56$).}
On $0.012 \le T \le 0.145$, checking the four corners of \eqref{eq:det-ellipsoid} across the four subintervals in Table~\ref{tab:det-subintervals} gives strict maxima $< 0.998 < 1$. For $T \le 0.012$, put $z_T := T/(1-T) = t/r \le 0.01215$ and average the full-depth foot ellipsoid ($2\rho = \tan((a'-d_{\mathrm{clr}})_+)$, $B^2 = \rho\tan r$) for $r \le 1.20$ ($t \le 1.20 z_T < 0.0146$, $D_{\mathrm{ell}} < 1.040$, $R_{\mathrm{ell}} < 1.020$, $B < 0.196$, $C \ge 0.362$, $\sqrt{t/(\tan r\, C^2)} < 0.209$): companions with $\lambda_j \le 0.75$ obey $\sqrt{p_0^\top \Sigma_j p_0} \le R_{\mathrm{ell}}\sqrt{\tan b_j} + \sqrt{0.75}\sqrt{4\rho^2 + B^2} < 0.296$ (using $\E[(U_j \cdot x)^2] \le \tan b_j$ at a meeting point $x$), leaving transverse trace $\ge \cos^2 b_j(1 - 0.75 - 0.296^2) > 0.162$ and $\E[\rho h_j]/b_j \le 1.020\sqrt{e_{\mathrm{avg}}\cdot 0.01215}/0.162 < e_{\mathrm{avg}}$; companions with $\lambda_j > 0.75$ ($\kappa \le 1.334 b_j$) use alignment cutoffs $h_0 := 0.43$ and $\eta_0 := 0.97$: on a meeting with $G = |\proj_{n^\perp} v_1|/C \ge h_0$, Step~2's sharper foot bound $|v_1 \cdot p_0| \le B|\proj_E v_1| + 2\rho + \kappa R_{\mathrm{ell}}$ gives $|v_1 \cdot p_0|/(GC) \le B + (2\rho + \kappa R_{\mathrm{ell}})/(h_0 C) < 0.515$ and hence $|\proj_E v_1| \ge 0.856\, G C$, while the reverse-sign cap $G < \eta_0$ misses ($|v_1 \cdot p_0| > 0.239 r > B + 2\rho + \kappa R_{\mathrm{ell}}$). Writing $\xi_0 := \rho/t$, $\beta := \frac{1.334\cdot 1.020\cdot 0.209}{0.856\,\eta_0}\sqrt{\xi_0} \le 0.343\sqrt{\xi_0}$, $x_0 := \sqrt{1 - h_0^2}$, $j_0 := 0.30/x_0$, and $Q_1 := \min\{1, (X_1 + j_0)^2/(x_0 + j_0)^2\}$ ($\E[Q_1] \le q_0 := \frac{0.30}{0.30 + 1 - h_0^2} < 0.270$), the normalized charge $\rho h_j/(D_{\mathrm{ell}} b_j)$ is pointwise at most $Q_1 + \beta(1 - Q_1)$. Applying Cauchy--Schwarz to $\E[\sqrt{\xi_0}(1 - Q_1)] \le \sqrt{e_{\mathrm{avg}}(1 - \E[Q_1])}$ yields $\E[\rho h_j]/b_j \le 1.040[0.270 + 0.343\sqrt{0.730\, e_{\mathrm{avg}}}] < e_{\mathrm{avg}}$ for all $e_{\mathrm{avg}} \ge 1/2$. For $r \ge 1.20$ ($t < 0.0191$, $C \le 0.363$, $U_r := \cot r \le 0.390$, $A_r := 1.02 U_r + 0.521 t < 0.409$, $\kappa_r := 1 - A_r t > 0.992$), applying \eqref{eq:clipped-incenter} to exterior tangency balls of radius $\rho_p = (a' - \dist(o,p))_+/2$ with mean depth loss $L_{\mathrm{dep}} := U_r A_r + \frac{\Lambda}{2}(2A_r)^{3/2}\sqrt{t}/\kappa_r^3 < 0.177$ gives $[\sinc(2.02 t) - 2t](1 - L_{\mathrm{dep}})/2 > 0.395$, whereas Cauchy--Schwarz on $c_j \cdot p$ ($d_1 = |c_j \cdot c_1|$) gives $\E[(c_j \cdot p)_+] \le \frac{1}{2}[C d_1 + \sqrt{C^2 d_1^2 + \Lambda(1-d_1^2)}] \le \max\bigl(C, \frac{\Lambda}{2\sqrt{\Lambda - C^2}}\bigr) < 0.367 < 0.395$ at $\Lambda = 0.30$, ruling out $T \le 0.012$ for all arbitrary companions.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Regime \& Parameters} & \textbf{$T$-subinterval $[u_0, u_1]$} & \textbf{$c$} & \textbf{Bound Type} & \textbf{Max ($< 1$)} \\
\midrule
(d) $\tau_E = 0.56$, $y \le 0.005$ & $[0.012, 0.018]$ & $0.017$ & \eqref{eq:det-ellipsoid} corners & $< 0.995$ \\
 & $[0.018, 0.025]$ & $0.024$ & \eqref{eq:det-ellipsoid} corners & $< 0.801$ \\
 & $[0.025, 0.100]$ & $0.102$ & \eqref{eq:det-ellipsoid} corners & $< 0.859$ \\
 & $[0.100, 0.145]$ & $0.154$ & \eqref{eq:det-ellipsoid} corners & $< 0.998$ \\
\addlinespace[4pt]
(b) $\tau_E = 0.62$, $y \le 0.010$ & $[0.026, 0.030]$ & $0.0283$ & \eqref{eq:det-ellipsoid} corners & $< 0.999$ \\
 & $[0.030, 0.050]$ & $0.049$ & \eqref{eq:det-ellipsoid} corners & $< 0.981$ \\
 & $[0.050, 0.120]$ & $0.124$ & \eqref{eq:det-ellipsoid} corners & $< 0.971$ \\
\addlinespace[4pt]
(c) $\tau_E = 0.810$, $y \le 0.01036$ & $[0.026, 0.030]$ & $0.0283$ & \eqref{eq:det-ellipsoid} corners & $< 0.985$ \\
 & $[0.030, 0.050]$ & $0.049$ & \eqref{eq:det-ellipsoid} corners & $< 0.934$ \\
 & $[0.050, 0.120]$ & $0.124$ & \eqref{eq:det-ellipsoid} corners & $< 0.817$ \\
\bottomrule
\end{tabular}
\caption{Corner maxima of the deterministic-wall inequality \eqref{eq:det-ellipsoid} across Regimes~(d), (b), and~(c).}
\label{tab:det-subintervals}
\end{table}

\medskip
\noindent\textbf{Regime~(b) ($T \le 0.22$, $y \le 0.010$, $\Lambda \le 0.225$, $Q \le 0.38$, $\tau_E = 0.62$, $r_0 = 0.155$).}
The range $T \le 0.012$ is already covered by Regime~(d) (as $\Lambda \le 0.225 < 0.30$). On $0.012 \le T \le 0.026$, put $z_T := T/(1-T)$ and $t_0 := 1.20 z_T$ (at each row's upper endpoint $T$). Applying the same averaged-ellipsoid split at $r \le 1.20$ with covariance cutoff $\lambda_c$ and alignment cutoffs $(h_0, \eta_0)$ in Table~\ref{tab:reg-bc-tables}(a) yields arbitrary vs.\ qualifying per-unit-price pairs $\E[\rho h_j]/(e_{\mathrm{avg}} b_j) \le (A_{\mathrm{a}}, C_{\mathrm{q}})$ (using $\E[\rho h_j]/(e_{\mathrm{avg}} b_j) \le R_{\mathrm{ell}}\sqrt{2 z_T}/(\tau_E\cos^2 t_0)$ for qualifying companions, since $e_{\mathrm{avg}} \ge 1/2$), giving weighted totals $C_{\mathrm{q}} + (A_{\mathrm{a}} - C_{\mathrm{q}})y/u_0 < 0.976 < 1$ on all four rows. For $r \ge 1.20$ ($t < 0.0409$, $A_r < 0.420$, $\kappa_r > 0.982$, $L_{\mathrm{dep}} < 0.184$), the direct tangency lower bound exceeds $0.373$, while replacing $C \le C_{\max} := 0.363$ at $\Lambda = 0.225$ gives $2 C_{\max}^2 > \Lambda$, hence $\E[(c_j\cdot p)_+] \le C_{\max} = 0.363 < 0.373$. On $[0.026, 0.120]$, Table~\ref{tab:det-subintervals} gives corner maxima $< 0.999$. Finally, on $0.12 \le T \le 0.22$, applying \eqref{eq:coupled-trace} with $2\rho = TS$ and $B^2 = K_0\rho S$ ($K_0 \le \tan S/S$) across the six angle intervals in Table~\ref{tab:reg-bc-tables}(b) gives endpoint values $A_0 y/T + C_0\sqrt{T}(1 - y/T) < 0.993 < 1$ at $T \in \{0.12, 0.22\}$.

\medskip
\noindent\textbf{Regime~(c) ($\Lambda \le 0.100$, $Q \le 0.190$, $\tau_E = 0.810$, $r_0 = 0.090$, $y \le 0.01036$).}
Every subinterval of Regime~(b) sharpens with $\tau_E = 0.810$: on $T \le 0.012$ the unconditional bound holds; on $0.012 \le T \le 0.026$ the same four $(A_{\mathrm{a}}, C_{\mathrm{q}})$ rows in Table~\ref{tab:reg-bc-tables}(a) give $< 0.9995$ at $y = 0.01036$; on $[0.026, 0.120]$ Table~\ref{tab:det-subintervals} gives maxima $< 0.985$; on $0.12 \le T \le 0.22$, \eqref{eq:coupled-trace} with $\tau_E = 0.810, r_0 = 0.090$ reduces $C_0$ by a factor $< 0.85$ ($A_0 = 3.44, C_0 = 1.70$ uniformly across the six $K_0$-rows), giving endpoint values $< 0.93$; and on $S \ge 1.38$, $0.22 \le T \le 0.28$, using $K_0 = 3.60$ on $[1.38, 1.48]$ and $K_0 = 5.50$ on $[1.48, \pi/2]$ in \eqref{eq:coupled-trace} gives $A_0 = 3.97, C_0 = 1.625$ and endpoint values $< 0.98 < 1$.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}cccc@{}}
\toprule
\multicolumn{4}{c}{\textbf{(a) Averaged-ellipsoid rows ($0.012 \le T \le 0.026$, $r \le 1.20$)}} \\
\midrule
$[u_0, u_1]$ & $(\lambda_c, h_0, \eta_0)$ & $(A_{\mathrm{a}}, C_{\mathrm{q}})$ & Max (Reg.\ b / c) \\
\midrule
$[0.012, 0.016]$ & $(0.70, 0.50, 0.950)$ & $(1.110, 0.301)$ & $< 0.976$ / $< 0.9995$ \\
$[0.016, 0.0195]$ & $(0.66, 0.62, 0.945)$ & $(1.325, 0.335)$ & $< 0.976$ / $< 0.9995$ \\
$[0.0195, 0.023]$ & $(0.68, 0.70, 0.940)$ & $(1.500, 0.366)$ & $< 0.976$ / $< 0.9995$ \\
$[0.023, 0.026]$ & $(0.65, 0.76, 0.930)$ & $(1.730, 0.391)$ & $< 0.976$ / $< 0.9995$ \\
\midrule
\multicolumn{4}{c}{\textbf{(b) Coupled-trace angle bands ($0.12 \le T \le 0.22$, Regime b)}} \\
\midrule
$S$-interval & $K_0$ & $(A_0, C_0)$ & Endpoint max \\
\midrule
$[0, 0.60]$ & $1.00$ & $(2.08, 1.97)$ & $< 0.993$ \\
$[0.60, 0.90]$ & $1.14$ & $(2.19, 1.99)$ & $< 0.993$ \\
$[0.90, 1.10]$ & $1.39$ & $(2.31, 1.95)$ & $< 0.993$ \\
$[1.10, 1.30]$ & $1.78$ & $(2.49, 1.92)$ & $< 0.993$ \\
$[1.30, 1.45]$ & $2.76$ & $(2.79, 1.84)$ & $< 0.993$ \\
$[1.45, \pi/2]$ & $5.50$ & $(3.44, 1.67)$ & $< 0.993$ \\
\bottomrule
\end{tabular}
\caption{Subinterval parameters for Regimes~(b) and~(c) in Proposition~\ref{prop:dominant-share}.}
\label{tab:reg-bc-tables}
\end{table}

\clearpage
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}